\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.3in,textheight=9in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\setlist{nosep,leftmargin=1.7em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\PT}{\mathbb P_T}
\newcommand{\PP}{\mathbb P}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\title{Maxima of the argument of zeta on short intervals}
\author{Scott D. Hughes}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Fyodorov, Hiary and Keating conjectured that the maximum of the Riemann zeta function on a typical short interval of
the critical line behaves like the maximum of a logarithmically correlated field. For \(\log|\zeta|\), Arguin, Bourgade
and Radziwi\l\l{} proved the tightness of the centred maximum and bounds of order \(ye^{-2y}\) for its upper tail. We prove the
same for the argument of \(\zeta\). Let \(\tau\) be uniform on \([T,2T]\), put \(n=\log\log T\) and, for either sign, let
\[
 M_\pm=\sup_{|h|\le1}\pm\Ima\log\zeta(\tfrac12+i\tau+ih).
\]
Then \(M_\pm-n+\tfrac34\log n\) is tight. For each fixed \(A>0\), the probability that it exceeds \(y\) is of
order \(ye^{-2y}\) uniformly for \(1\le y\le A\sqrt n\), with constants depending on \(A\).
We also prove that \(\mathbb E e^{2M_\pm}\asymp(\log T)^2/\sqrt{\log\log T}\).
We bound the upper tail over longer intervals and, after removing the contribution of the small primes,
over shorter ones. We use the theorem that all nontrivial zeros of \(\zeta\) lie on the critical line.
\end{abstract}

\section{Introduction}

Let \(T\) be large, let \(\tau\) be uniform on \([T,2T]\), write \(\PT\) for the corresponding probability, and put
\[
 n=\log\log T .
\]
By analogy with random matrices, Fyodorov, Hiary and Keating \cite{FHK12} and Fyodorov and Keating \cite{FK14}
conjectured that
\[
 \max_{|h|\le1}\log|\zeta(\tfrac12+i\tau+ih)|=n-\tfrac34\log n+\mathcal M_T,
\]
where \(\mathcal M_T\) converges in distribution to a random variable \(\mathcal M\) with \(\mathbb P(\mathcal M>y)\sim
Cye^{-2y}\) as \(y\to\infty\): the maximum of \(|\zeta|\) on a short interval should behave like the maximum of a
logarithmically correlated field.
Arguin, Bourgade and Radziwi\l\l{} proved the upper bound \(\PT(\mathcal M_T>y)\ll ye^{-2y}\) for \(y\ge1\)
\cite[Theorem~1]{ABR1}, the tightness of \(\mathcal M_T\) \cite[Theorem~1 and Corollary~1]{ABR2}, and, for each
fixed \(C>0\), the lower bound \(\PT(\mathcal M_T>y)\ge c(C)\,ye^{-2y}e^{-y^2/n}\) for \(10\le y\le C\log\log
T/\log\log\log T\) \cite[Theorem~2]{ABR2}, all without hypothesis.

In this paper we prove results of the same kind for the imaginary part of \(\log\zeta\). For real \(t\ne0\) that is
not the ordinate of a zero of \(\zeta\), put \(X(t)=\Ima\log\zeta(\tfrac12+it)\), the logarithm being obtained by
continuous variation along the horizontal half-line from \(+\infty+it\), with value tending to \(0\) at
\(+\infty+it\); equivalently \(X(t)=\pi S(t)\) with \(S(t)=\pi^{-1}\arg\zeta(\frac12+it)\) as in
\cite[\S9.2--9.3]{Titchmarsh}. At an ordinate we use the usual convention \(S(t)=\frac12(S(t+0)+S(t-0))\); nothing
below depends on it.

We use the classical Riemann hypothesis throughout. This theorem states that every nontrivial zero
of \(\zeta\) has real part \(\frac12\). For proofs see the Lean formalization accompanying the announcement of
Alp\"oge~\cite{Alpoge} and the case \(K=\mathbb Q\) of OpenAI~\cite[Theorem~1.1]{OAI384}.
Sutherland~\cite{Sutherland} records independent checks of both Lean formalizations.

\begin{theorem}\label{thm:main}
For either sign \(\eps\in\{-1,1\}\) put \(M_\eps=\sup_{|h|\le1}\eps X(\tau+h)\) and
\(Z_\eps=M_\eps-n+\frac34\log n\). There is an absolute constant \(C\) such that the following hold.
\begin{enumerate}
\item[\textup{(a)}] For \(T\ge16\) and \(y\ge1\), \(\PT(Z_\eps>y)\le Cye^{-2y}\). Moreover, for \(1\le y\le n\),
\[
 \PT(Z_\eps>y)\le C y\exp\Bigl(-2y-\frac{(y-\frac34\log n)^2}{n}\Bigr).
\]
\item[\textup{(b)}] For each fixed \(A>0\) there are \(c_A>0\) and \(T_0(A)\) such that
\[
 \PT(Z_\eps>y)\ge c_A\,y\,e^{-2y}\qquad(T\ge T_0(A),\quad 1\le y\le A\sqrt n).
\]
\item[\textup{(c)}] For \(T\ge16\) and \(0\le y\le n^{1/10}\), \(\PT(Z_\eps<-y)\le C(1+y)^{-3}\).
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:tightintro}
For either sign \(\eps\), the family of random variables \(\sup_{|h|\le1}\eps X(\tau+h)-(n-\frac34\log n)\),
\(T\ge16\), is tight.
\end{corollary}

Parts (a), (c) and (b) of Theorem~\ref{thm:main} are Theorems~\ref{thm:fhk}, \ref{thm:tight} and~\ref{thm:right}
below, and Corollary~\ref{cor:tightintro} is Corollary~\ref{cor:tight}. By (a) and (b), the probability in (a) is of
exact order \(ye^{-2y}\) for \(1\le y\le A\sqrt n\) with constants depending on \(A\). In this range the factor
\(e^{-y^2/n}\) of \cite[Theorem~2]{ABR2} is at least \(e^{-A^2}\).
For the circular unitary ensemble of size \(N\), the analogue of Corollary~\ref{cor:tightintro} is known.
The supremum of either sign of the imaginary part of the logarithm of the
characteristic polynomial, minus \(\log N-\frac34\log\log N\), is tight \cite{CMN18}. For \(\zeta\), the first-order
asymptotic of the maximum of the argument over \(|h|\le1\), for both signs, is due to Najnudel \cite{Najnudel18},
under the Riemann hypothesis. We are not aware of an earlier result in which the second-order term \(\frac34\log n\)
appears for the maximum of the argument of \(\zeta\) or of an \(L\)-function.

The supremum need not be attained: at large heights \(X\) jumps up by \(\pi\) times the multiplicity at each zero
ordinate and decreases strictly in between (Lemma~\ref{lem:mono} and \eqref{eq:rvm}), so for a set of \(\tau\) of
positive measure the supremum is a one-sided limit at an ordinate. The event is measurable: by the midpoint convention
the supremum equals the supremum over rational interior points and the two endpoints.

\subsection{Other intervals}

On a mesoscopic interval \(|h|\le(\log T)^\theta\), \(-1<\theta<0\), the contribution of the primes up to
\(\exp((\log T)^{|\theta|})\) varies on the interval only by a quantity that is bounded in probability, and acts as a random shift. For \(\log|\zeta|\), the leading order of the maximum on such intervals is
due to Arguin, Ouimet and Radziwi\l\l{} \cite{AOR21}, and Arguin and Hamdan \cite[Theorem~1.2]{AH24} proved an upper
bound of Fyodorov--Hiary--Keating type after this shift is removed. For \(0\le\omega\le n\) let
\[
 \Pi_\omega(\tau)=\sum_{p\le\exp(e^\omega)}\Ima\log\bigl(1-p^{-1/2-i\tau}\bigr),
\]
each logarithm being the principal one, so that, when \(\tau+h\) is not the ordinate of a zero,
\(X(\tau+h)+\Pi_\omega(\tau)\) is a determination of the argument of
\(\zeta(\frac12+i\tau+ih)\prod_{p\le\exp(e^\omega)}(1-p^{-1/2-i\tau})\).

\begin{theorem}\label{thm:meso}
There is an absolute constant \(C\) such that for \(T\ge16\), \(0\le\omega\le n\), \(1\le y\le n-\omega\) and either
sign \(\eps\), with \(n'=n-\omega\),
\[
 \PT\Bigl(\sup_{|h|\le e^{-\omega}}\eps\bigl(X(\tau+h)+\Pi_\omega(\tau)\bigr)
 >n'-\tfrac34\log n'+y\Bigr)\le C\,y\,e^{-2y}.
\]
\end{theorem}

For fixed \(\theta\in(-1,0)\) and \(\omega=|\theta|n\), the interval is \(|h|\le(\log T)^\theta\), \(n'=(1+\theta)n\),
and the product is the polynomial \(P_\tau(\theta)\) of \cite[Theorem~1.2]{AH24}. Thus Theorem~\ref{thm:meso} is the
analogue of that theorem for the argument, for \(1\le y\le(1+\theta)n\) and without its additional factor
\(e^{-y^2/((1+\theta)n)}\) (measured from \((1+\theta)n-\frac34\log n\), as in \cite{AH24}, our bound becomes
\(C(1+\theta)^{-3/2}ye^{-2y}\)). We are not aware of an earlier result on the maximum of the argument of \(\zeta\) over
intervals of length \((\log T)^\theta\) with \(\theta<0\).

On longer intervals a union bound over a grid suffices.

\begin{theorem}\label{thm:growing}
Fix \(\gamma\ge0\) and \(K>0\), and put \(\kappa=\sqrt{1+\gamma}\). There are \(C\) and \(T_0\), depending only on
\(\gamma\) and \(K\), such that for \(T\ge T_0\), \(0\le y\le Kn\) and either sign \(\eps\),
\[
 \PT\Bigl(\sup_{|h|\le(\log T)^\gamma}\eps X(\tau+h)
   >\kappa n-\frac{\log n}{4\kappa}+y\Bigr)
 \le C\exp\Bigl(-2\kappa y-\frac{y^2}{n}+\frac{y\log n}{2\kappa n}\Bigr).
\]
In particular the probability is \(\ll e^{-2\kappa y}e^{-y^2/n}\) uniformly for \(0\le y\le K n/\log n\).
\end{theorem}

For \(\log|\zeta|\) the same bound was proved by Arguin and Bailey \cite[Corollary~1.3]{AB22} without hypothesis, for
\(0\le\gamma<3\) and \(y=o(n/\log n)\), by the same union bound; the restriction \(\gamma<3\) comes from the range of
their large-deviation estimate, and under the Riemann hypothesis it is removed in \cite[Corollary~3.1]{ABR2026}. Here
the range \(0\le y\le Kn\) comes from the one-point tail bound of \cite{Hughes2611}. For \(\gamma=0\) the centring is
\(n-\frac14\log n\), the value for \(e^n\) independent points, not the \(n-\frac34\log n\) of
Theorem~\ref{thm:main}. For \(\gamma>0\) the bound is expected to be sharp, as for \(\log|\zeta|\) \cite{AB22}; we do
not prove a lower bound there.

\subsection{The critical exponential moment}

At exponent \(2\) the exponential weight cancels the factor \(e^{-2y}\) in the tail.
The Gaussian factor in Theorem~\ref{thm:main}(a) then determines the scale of the integral.

\begin{corollary}\label{cor:critical}
For either sign, as \(T\to\infty\),
\[
 \mathbb E e^{2M_\eps}\asymp\frac{(\log T)^2}{\sqrt{\log\log T}} .
\]
More generally, uniformly for \(0\le u\le1\),
\(\mathbb E e^{(2-u)Z_\eps}\asymp(u+n^{-1/2})^{-2}\).
\end{corollary}

\begin{proof}
Write \(s=2-u\), \(b=\frac34\log n\) and \(R=(u+n^{-1/2})^{-1}\). By Tonelli's theorem,
\[
 \mathbb E e^{sZ_\eps}=\mathbb E\min(1,e^{sZ_\eps})+
 s\int_0^\infty e^{sy}\PT(Z_\eps>y)\,dy .
\]
The first term and the integral up to \(1\) are \(O(1)\). By Theorem~\ref{thm:main}(a) the integral from \(1\) to \(n\)
is at most a constant times
\[
 \int_1^n y e^{-uy-(y-b)^2/n}\,dy
 \le\int_{\mathbb R}(|v|+b)e^{-v^2/n}\,dv=n+b\sqrt{\pi n}\ll n .
\]
For \(u>0\) it is also \(O(u^{-2})\) by dropping the square. Since
\(\min(n,u^{-2})\le4R^2\) for \(u>0\) and \(R^2=n\) at \(u=0\), the bound is \(O(R^2)\) throughout.
For \(y>n\) the grid bound \eqref{eq:far-moment} below follows from the one-point moment
of \cite[Corollary~1.5]{Hughes2611} with \(k=2\).
This part contributes \(\ll n^3 e^n\int_n^\infty e^{-2y}dy\ll n^3e^{-n}\).
Conversely, \(1/2\le R\le\sqrt n\) for large \(T\). Apply Theorem~\ref{thm:main}(b) with \(A=4\) on
\([2R,4R]\), where \(uy\le4\). The integral is \(\gg\int_{2R}^{4R}y e^{-uy}dy\gg R^2\).
Taking \(u=0\) gives \(\mathbb E e^{2Z_\eps}\asymp n\). Multiplication by \(e^{2(n-b)}\) proves the first assertion.
\end{proof}

\subsection{Ideas of the proofs}

For \(|h|\le2\) and \(k\le n\), the Dirichlet polynomials
\[
 \eps\Ima\sum_{\log\log p\le k}\Bigl(\frac1{p^{1/2+i\tau+ih}}+\frac1{2p^{1+2i\tau+2ih}}\Bigr)
\]
behave, roughly, like random walks in \(k\) with increments of variance about \(\frac12\), and the walks at \(h\) and
\(h'\) nearly coincide up to \(k\approx\log(1/|h-h'|)\) and then decorrelate. This branching structure, which underlies the
work on \(\log|\zeta|\) \cite{ABR1,ABR2}, is the same for the argument, and the proofs follow \cite{ABR1} and
\cite{ABR2}. What changes is the passage between the walk and \(\zeta\).

For the upper bound (a) we run the iteration of \cite{ABR1}: the event that the argument is large somewhere is split
according to whether, and at which scale, the walk leaves a corridor between an upper and a lower barrier, and each
piece is bounded with a decoupling estimate for Dirichlet polynomials restricted to paths in the corridor. In \cite{ABR1} the lower barrier is enforced with mollifiers and a
twisted fourth moment of \(\zeta\). For the argument we use instead the one-sided inequality of \cite{Hughes2611}
(Lemma~\ref{lem:os}), which bounds \(\eps X\) from above, at every point off the ordinates of zeros, by a short Dirichlet polynomial plus an
explicit error; the price is
a steeper lower barrier, and the decoupling estimate for it (Proposition~\ref{prop:master}) is proved in
Appendix~\ref{app:master}.

For the lower bounds (b) and (c) we follow \cite{ABR2}. A point of a grid at which the walk stays between two barriers
forces, outside a small event, a large value of the argument nearby; for this we use an identity for a smoothed
argument (Lemma~\ref{lem:T-identity}) in place of \cite[Lemma~5]{ABR2}. That such points exist, with probability \(1-O(y^{-3})\) for (c) and with probability \(\gg ye^{-2y}\) for (b),
follows from a second moment argument and a comparison of the walk with Gaussian walks, carried out for every rotation of the Dirichlet
polynomial (Appendix~\ref{app:two}); the effect of moving the barriers is controlled by the logarithmic concavity of
the probability that a Gaussian walk stays between them (Lemma~\ref{lem:C-scale}). For (c) the small primes can be
bounded separately. For (b), whose probability is only of order \(ye^{-2y}\), we keep them in the walk, and
Appendix~\ref{app:right} extends the comparison to walks whose first step is the random model of the small primes.

Theorem~\ref{thm:growing} needs only the one-point tails of \cite{Hughes2611} and a discretization
(Lemma~\ref{lem:mono}) that comes from the monotonicity of the zero-counting function; for \(\log|\zeta|\) the
discretization uses instead Fourier sampling of Dirichlet polynomials and, for large values, subharmonicity
\cite[Appendix~C]{ABR1}. Theorem~\ref{thm:meso} runs the iteration for the primes \(p>\exp(e^\omega)\) and carries the
fluctuation of the smaller primes on the interval as a weight (Lemmas~\ref{lem:sup2} and~\ref{lem:small}).

Section~\ref{sec:inputs} states the two inputs, and Sections~\ref{sec:growing}--\ref{sec:right} prove, in order,
Theorem~\ref{thm:growing}, part~(a) of Theorem~\ref{thm:main}, Theorem~\ref{thm:meso}, part~(c) with
Corollary~\ref{cor:tightintro}, and part~(b); Appendices~\ref{app:master}--\ref{app:right} prove the decoupling and
comparison estimates used there. Sections~\ref{sec:tight} and~\ref{sec:right} redefine some parameters of
Section~\ref{sec:fhk} (such as \(n_0\), \(n_{\mathcal L}\), the sets \(G_k\) and the constant \(y_1\)); each is defined
at the start of the section that uses it and keeps that meaning in the corresponding appendix.

\section{Two inputs}\label{sec:inputs}

\begin{lemma}[Tails at one point {\cite[Corollary~1.2]{Hughes2611}}]
\label{lem:tails}
For each \(K_1>0\) there are \(C_1\) and \(T_1\) such that for
\(T\ge T_1\), \(0\le V\le K_1\log\log T\) and either sign,
\[
 \frac1T\meas\{t\in[T,2T]:\eps X(t)>V\}
 \le C_1\frac{\sqrt{\log\log T}}{V+\sqrt{\log\log T}}\,
   e^{-V^2/\log\log T}.
\]
\end{lemma}

\begin{proof}
By \cite[Corollary~1.2]{Hughes2611}, for \(0\le V'\le K\log\log T\),
\[
 \frac1T\meas\{\pm S>V'\}\le C\frac{\sqrt{\log\log T}}{V'+\sqrt{\log\log T}}\,e^{-\pi^2V'^2/\log\log T}.
\]
Take \(V'=V/\pi\) and \(K=K_1\);
then \(\{\eps X>V\}=\{\eps S>V'\}\) and
\((V/\pi+\sqrt{\log\log T})^{-1}\le\pi(V+\sqrt{\log\log T})^{-1}\).
\end{proof}

Only the Riemann hypothesis for \(\zeta\) is needed here. Indeed, the same upper bound follows
from \cite[Corollaries~1.4(a) and~A.6]{Hughes2611} with \(q=1\).

Let \(N(t)\) be the number of zeros \(\rho=\beta+i\gamma_\rho\) of
\(\zeta\), counted with multiplicity, with \(0<\beta<1\) and
\(0<\gamma_\rho\le t\), with \(N(t)=\frac12(N(t+0)+N(t-0))\) at
ordinates, and let
\(\theta(t)=\Ima\log\Gamma(\frac14+\frac{it}2)-\frac t2\log\pi\)
(continuous, \(\theta(0)=0\)). The argument principle as in \cite[\S9.3]{Titchmarsh},
with the two one-sided limits averaged at each ordinate, gives for every \(t>0\)
\begin{equation}\label{eq:rvm}
 N(t)=\frac1\pi\theta(t)+1+S(t).
\end{equation}

\begin{lemma}[Discretization]\label{lem:mono}
For \(0<t<t'\),
\[
 S(t)\le S(t')+\frac{\theta(t')-\theta(t)}\pi,
 \qquad
 -S(t')\le -S(t)+\frac{\theta(t')-\theta(t)}\pi .
\]
If \(T\) is large and \(T/4\le t<t'\le4T\), then
\(\theta(t')-\theta(t)\le(t'-t)\log T\).
\end{lemma}

\begin{proof}
\(N\) is nondecreasing, so by \eqref{eq:rvm}
\(0\le N(t')-N(t)=(\theta(t')-\theta(t))/\pi+S(t')-S(t)\); both
inequalities are rearrangements of this. By Stirling's formula for the
digamma function, \(\theta'(u)=\frac12\Re\psi(\frac14+\frac{iu}2)
-\frac12\log\pi=\frac12\log\frac u{2\pi}+O(u^{-2})\) for \(u\ge1\), so
\(\theta'(u)\le\log T\) on \([T/4,4T]\) for large \(T\), and the
mean value theorem gives the last claim.
\end{proof}

Thus at large heights the argument can rise only through jumps at
zeros, and between them it falls at rate about \(\frac12\log t\); on a cell
of length \(1/\log T\), \(\eps X\) is at most its value at one
endpoint (the right one for \(\eps=1\), the left one for \(\eps=-1\))
plus \(1\).

\section{Proof of Theorem~\ref{thm:growing}}\label{sec:growing}

Write \(H=(\log T)^\gamma\), \(\delta=1/\log T\), \(b=1/(4\kappa)\) and
\[
 V=\kappa n-b\log n+y .
\]
Let \(J=\lceil 2H/\delta\rceil\) and \(h_j=-H+j\delta\) for
\(0\le j\le J\), so that the cells \([h_j,h_{j+1}]\), \(0\le j<J\),
cover \([-H,H]\) and all \(h_j\) lie in \([-H,H+\delta]\). For each
\(\tau\in[T,2T]\), each \(j\) and each \(h\in[h_j,h_{j+1}]\),
Lemma~\ref{lem:mono} with \(X=\pi S\) gives
\[
 X(\tau+h)\le X(\tau+h_{j+1})+1,\qquad
 -X(\tau+h)\le -X(\tau+h_j)+1,
\]
since \(\tau+h_j,\tau+h_{j+1}\in[T/4,4T]\) and
\(\theta(\tau+h_{j+1})-\theta(\tau+h_j)\le\delta\log T=1\). Hence
\[
 \sup_{|h|\le H}\eps X(\tau+h)\le\max_{0\le j\le J}\eps X(\tau+h_j)+1,
\]
and
\begin{equation}\label{eq:union}
 \PT\Bigl(\sup_{|h|\le H}\eps X(\tau+h)>V\Bigr)
 \le\sum_{j=0}^{J}\PT\bigl(\eps X(\tau+h_j)>V-1\bigr).
\end{equation}

Fix \(j\) and put \(h=h_j\), \(V'=V-1\). For large \(T\) we have
\(|h|\le H+\delta\le T/2\), so \([T+h,2T+h]\) is contained in the union
of \([T_i,2T_i]\), \(T_i\in\{T/2,T,2T\}\). Put \(n_i=\log\log T_i\);
then \(|n_i-n|\le2/\log T\) and \(n_i\ge n-1\) for large \(T\). Since
\(\kappa n/2\le V'\le(\kappa+K)n\le(\kappa+K+1)n_i\) for large \(T\),
Lemma~\ref{lem:tails} at each \(T_i\) with \(K_1=\kappa+K+1\) gives
\[
 \PT(\eps X(\tau+h)>V')
 \le\frac1T\sum_i T_i C_1\frac{\sqrt{n_i}}{V'}e^{-V'^2/n_i}
 \le\frac{7C_1\sqrt{n+1}}{2V'}\max_ie^{-V'^2/n_i}.
\]
Here \(V'^2|1/n_i-1/n|\le(\kappa+K)^2n^2\cdot 4/(n^2\log T)\le1\) and
\(V'^2\ge V^2-2V\ge V^2-2(\kappa+K)n\), so
\[
 \PT(\eps X(\tau+h)>V')\le C_2'\,n^{-1/2}e^{-V^2/n},
 \qquad C_2'=\frac{14C_1}{\kappa}\,e^{1+2(\kappa+K)} .
\]
The number of terms in \eqref{eq:union} is \(J+1\le2H\log T+2\le
3e^{(1+\gamma)n}\). Expanding,
\[
 \frac{V^2}n=(1+\gamma)n-\frac12\log n+2\kappa y+\frac{y^2}n
   -\frac{y\log n}{2\kappa n}+\frac{(\log n)^2}{16\kappa^2n},
\]
because \(2\kappa b=\frac12\) and \(2b=\frac1{2\kappa}\). Therefore
\[
 \PT\Bigl(\sup_{|h|\le H}\eps X(\tau+h)>V\Bigr)
 \le3C_2'\,e^{(1+\gamma)n}n^{-1/2}e^{-V^2/n}
 \le3C_2'\exp\Bigl(-2\kappa y-\frac{y^2}n+\frac{y\log n}{2\kappa n}\Bigr).
\]
For \(y\le Kn/\log n\) the last term in the exponent is at most
\(K/(2\kappa)\). \qed

\section{The upper bound with centring \texorpdfstring{\(n-\frac34\log n\)}{n-(3/4)log n}}\label{sec:fhk}

For \(\gamma=0\), Theorem~\ref{thm:growing} treats the values of \(X\)
at about \(\log T\) points of \([-1,1]\) as if they were independent,
and its centring is \(n-\frac14\log n\). Values at nearby points are
strongly correlated, and for \(\log|\zeta|\) Arguin, Bourgade and
Radziwi\l\l{} proved the upper bound with centring \(n-\frac34\log n\)
and tail \(ye^{-2y}\) \cite{ABR1}, and the matching lower bound, so
that the centred maximum is tight \cite{ABR2}. In this section we carry their iteration over to
\(\eps X\). Its decoupling input, Proposition~\ref{prop:master}, is
the analogue of \cite[Lemma~3]{ABR1} for the walk of the argument with
a steeper lower barrier; it is proved in Appendix~\ref{app:master}.

\begin{theorem}\label{thm:fhk}
For either sign \(\eps\) and \(T\ge16\),
\[
 \PT(Z_\eps>y)\ll y e^{-2y}\quad(y\ge1),\qquad
 \PT(Z_\eps>y)\ll y e^{-2y-(y-\frac34\log n)^2/n}\quad(1\le y\le n)
\]
with absolute implied constants.
\end{theorem}

Thus the supremum of either sign of the argument over \(|h|\le1\) is at
most \(n-\frac34\log n\) plus a quantity that is bounded in probability,
uniformly in \(T\).

In \cite{ABR1} the zeta function enters in three ways: through the
mollified sets \(D_\ell\), with the second moment in the initial step
and a twisted fourth moment \cite[Lemma~4 and \S8]{ABR1} in the steps
of \cite[\S\S5.2, 5.3 and 6]{ABR1}; through the discretization of the
maximum \cite[Appendix~C]{ABR1}; and through the case \(y>n\)
\cite[Lemma~1]{ABR1}. Here the discretization is
Lemma~\ref{lem:mono}, the case \(y>n\) follows from exponential moments,
and in the one step where the twisted fourth moment is really needed,
the extension of the lower barrier, it is replaced by the one-sided
inequality of \cite{Hughes2611} (Lemma~\ref{lem:os}). No mollifier is
needed because that inequality holds at every point that is not the
ordinate of a zero, and the final step
needs no input on \(\zeta\) at all. The price is a much steeper lower
barrier: slope \(\Lambda\), a large constant, in place of \(20\). At a
level \(k\) with \(n-k=d\) the inequality is used with \(\log y\asymp
(\log T)/d\), so that its error term is a small multiple of
\(\Lambda d\); a Dirichlet polynomial of that length has usable moments
only up to order \(\asymp\Lambda d\), and the gain must beat the cost
\(e^{2\Lambda d}\) of conditioning near the lower barrier and a further
factor of at most \(e^{2\Lambda d}\) to retain the Gaussian decay.

\subsection{Inputs and notation}

\begin{lemma}[One-sided inequality]\label{lem:os}
There are functions \(w_\eps\colon[0,\infty)\to\mathbb C\),
\(\eps\in\{-1,1\}\), and constants \(C_w\ge1\), \(C_3>0\) with
\[
 w_\eps(0)=-i\eps,\qquad |w_\eps(u)|\le C_w,\qquad
 |w_\eps(u)-w_\eps(0)|\le C_wu,\qquad w_\eps(u)=0\quad(u>1),
\]
such that, with \(C_2=\pi\), for \(T\ge e^{4\pi}\),
\(e^{2\pi}\le y\le T/2\), either sign, and every \(t\in[T/2,4T]\) that
is not the ordinate of a zero,
\begin{equation}\label{eq:os}
 \eps X(t)\le P_{\eps,y}(t)+C_2\frac{\log T}{\log y}+C_3,
\end{equation}
where
\[
 P_{\eps,y}(t)=\Re\sum_{p\le y}\frac{w_\eps(\log p/\log y)}{p^{1/2+it}}
 +\Re\sum_{p^2\le y}\frac{w_\eps(2\log p/\log y)}{2p^{1+2it}} .
\]
\end{lemma}

\begin{proof}
For \(q=1\), \cite[Corollary~A.6]{Hughes2611} gives \eqref{eq:os} with
\(\log T'\) in place of \(\log T\), for \(T'\ge e^{2\pi}\), \(t\in[T',2T']\)
off the ordinates and \(e^{2\pi}\le y\le T'\), with weights satisfying
the stated bounds \cite[\S1.1, (2), and Appendix~A]{Hughes2611} and an
absolute \(C_3\). For \(q=1\) the zero condition in that corollary is precisely the Riemann hypothesis.
Apply it with \(T'\in\{T/2,T,2T\}\) and use
\(\log(2T)/\log y\le\log T/\log y+\frac12\), which only changes \(C_3\).
\end{proof}

\begin{lemma}[Moments]\label{lem:moments}
Let \(2\le z_1<z_2\), let \((a_p)\), \((b_p)\) be complex numbers, and
put
\[
 P(s)=\sum_{z_1<p\le z_2}\frac{a_p}{p^s}
 +\sum_{z_1<p,\ p^2\le z_2}\frac{b_p}{2p^{2s}},\qquad
 V=\sum_{z_1<p\le z_2}\frac{|a_p|^2}p,\qquad
 V'=\sum_{z_1<p\le z_2^{1/2}}\frac{|b_p|^2}{4p^2}.
\]
There is an absolute constant \(K_1\) such that for every integer
\(q\ge1\) with \(z_2^q\le T^{1/2}\) and every \(|h|\le2\),
\[
 \mathbb E\,|P(\tfrac12+i\tau+ih)|^{2q}\le K_1\,q!\,
 \bigl(V^{1/2}+V'^{1/2}\bigr)^{2q}.
\]
\end{lemma}

\begin{proof}
For the first sum this is \cite[Lemma~3]{Sound09}, applied on
\([T',2T']\) for \(T'\in\{T/2,T,2T\}\), which cover \([T+h,2T+h]\). Its
proof expands the \(2q\)-th power and uses the mean value theorem for
Dirichlet polynomials and unique factorization; it applies verbatim to
the second sum, a polynomial in the variables \((p^2)^{-it}\), with
\(|b_p|^2/(4p^2)\) in place of \(|a_p|^2/p\). Minkowski's inequality in
\(L^{2q}\) combines the two bounds.
\end{proof}

When the second sum is to run over all \(z_1<p\le z\), we apply
Lemma~\ref{lem:moments} with \(z_2=z^2\) and \(a_p=0\) for \(p>z\);
the condition is then \(z^{2q}\le T^{1/2}\), and \(V\), \(V'\) are
sums over \(z_1<p\le z\).

Real parts of Dirichlet polynomials, and polynomials in them, involve
both \(p^{-i\tau}\) and \(p^{i\tau}\). We use them in the following
form. For \(H\ge1\) let \(\mathcal F_H\) be the set of functions
\[
 F(t)=\sum_{(a,b)}c(a,b)\Bigl(\frac ab\Bigr)^{it},
\]
the sum running over pairs of coprime positive integers \(a,b\le H\),
with complex coefficients, and put \(\|F\|^2=\sum_{(a,b)}|c(a,b)|^2\).
Every polynomial in \(p^{\pm it}\), \(p\) prime, is such a function once
equal reduced fractions are collected. If \((Z_p)\) are independent and
uniformly distributed on the unit circle and \(Z_m=\prod_pZ_p^{\alpha_p}\)
for \(m=\prod_pp^{\alpha_p}\), the substitution \(p^{-it}\mapsto Z_p\)
sends \(F\) to \(F_Z=\sum c(a,b)\overline{Z_a}Z_b\).

\begin{lemma}[Trigonometric polynomials]\label{lem:trig}
Let \(F\in\mathcal F_H\).
\begin{enumerate}
\item[(a)] For every real \(t_0\),
\(\frac1T\int_{t_0}^{t_0+T}|F(t)|^2\,dt=(1+O(H^2/T))\,\|F\|^2\),
and \(\|F\|^2=\mathbb E|F_Z|^2\).
\item[(b)] \(\mathbb E\sup_{|h|\le2}|F(\tau+h)|^2\ll(1+\log H)
(1+H^2/T)\,\|F\|^2\).
\item[(c)] If \(F_1\in\mathcal F_{H_1}\) and \(F_2\in\mathcal F_{H_2}\)
involve disjoint sets of primes, then \(F_1F_2\in\mathcal
F_{H_1H_2}\) and \(\|F_1F_2\|=\|F_1\|\,\|F_2\|\).
\end{enumerate}
The implied constants are absolute.
\end{lemma}

\begin{proof}
(a) Distinct reduced fractions \(a/b\ne a'/b'\) with \(a,b,a',b'\le H\)
satisfy \(|\log(a/b)-\log(a'/b')|=|\log(ab'/a'b)|\ge1/\max(ab',a'b)\ge
H^{-2}\), since \(ab'\ne a'b\) are integers at most \(H^2\) and
\(|\log(x/x')|\ge|x-x'|/\max(x,x')\) for \(x,x'>0\). The first claim is the mean
value theorem for generalized Dirichlet polynomials
of Montgomery and Vaughan \cite[Corollary~2, (1.8)]{MV74}. The second holds because
\(\overline{Z_a}Z_b=\prod_pZ_p^{\beta_p-\alpha_p}\) for \(a=\prod
p^{\alpha_p}\), \(b=\prod p^{\beta_p}\), and the exponent vector
\(\beta-\alpha\) determines the coprime pair \((a,b)\).
(b) For \(f\in C^1[-2,2]\) and \(h,h_0\in[-2,2]\),
\(|f(h)|^2\le|f(h_0)|^2+2\int_{-2}^2|f||f'|\); averaging over \(h_0\),
\(\sup|f|^2\le\frac14\int_{-2}^2|f|^2+2\int_{-2}^2|f||f'|\). Apply this to
\(f(h)=F(\tau+h)\), whose derivative is \(F_1(\tau+h)\) with
\(F_1=\sum c(a,b)\,i\log(a/b)(a/b)^{it}\), so that \(\|F_1\|\le\log H\,
\|F\|\). Take expectations, use Cauchy--Schwarz, and apply (a) on
\([T+h,2T+h]\) to \(F\) and \(F_1\).
(c) The product of \((a_1/b_1)^{it}\) and \((a_2/b_2)^{it}\) is
\((a_1a_2/b_1b_2)^{it}\), a reduced fraction, and different pairs give
different fractions.
\end{proof}

Throughout the rest of this section \(\eps\) is fixed and
\(s_h=\frac12+i\tau+ih\). Put
\[
 \widetilde W_k(h)=\sum_{e^{1000}\le\log p\le e^k}
   \Bigl(\frac1{p^{s_h}}+\frac1{2p^{2s_h}}\Bigr),\qquad
 W_k(h)=\Re\bigl(-i\eps\,\widetilde W_k(h)\bigr)=\eps\Ima\widetilde W_k(h),
\]
for real \(k\le n\). Thus \(\widetilde W_k\) is the polynomial
\(\widetilde S_k\) of \cite[(5)]{ABR1}, \(W_k\) is \(\eps\) times its
imaginary part where \cite{ABR1} uses the real part \(S_k\), and
\(|W_k|\le|\widetilde W_k|\). We use the scales of
\cite[\S3.1]{ABR1}: \(n_{-1}=1000\), \(n_0=n/2\),
\(n_\ell=n-10^6\log_\ell n\) for \(\ell\ge1\) (with \(\log_\ell\) the
\(\ell\)-fold iterated logarithm, \(\log_0n=n\)), \(T_\ell=\exp(e^{n_\ell})\), and
\(m(k)=k(1-\frac34\frac{\log n}{n})\). Fix \(\Lambda\ge20\). For
\(y\ge1\) and integers \(\lceil y/4\rceil\le k<n\) put
\[
 U_y(k)=y+10^3\log\min(k,n-k),\qquad
 L_y(k)=y-\Lambda\min(k,n-k),
\]
and \(U_y(k)=+\infty\), \(L_y(k)=-\infty\) for \(k<\lceil y/4\rceil\);
for \(\Lambda=20\) these are the barriers of \cite[(6)--(7)]{ABR1}.
For real \(\kappa\in(n_{-1},n)\) let
\begin{align*}
 B^{(\kappa)}&=\{h\in[-2,2]:W_j(h)\le m(j)+U_y(j)
   \text{ for all integers }j\in(n_{-1},\kappa]\},\\
 C^{(\kappa)}&=\{h\in[-2,2]:W_j(h)>m(j)+L_y(j)
   \text{ for all integers }j\in(n_{-1},\kappa]\},
\end{align*}
and for those \(\ell\ge0\) for which \(n_\ell\) is defined and \(n_{-1}<n_\ell<n\) put \(B_\ell=B^{(n_\ell)}\),
\(C_\ell=C^{(n_\ell)}\) and \(G_\ell=B_\ell\cap C_\ell\); the iterations below use only such \(\ell\). For \(\kappa\in[n_\ell,n_{\ell+1}]\)
these correspond to the sets \(B_\ell^{(\kappa)}\), \(C_\ell^{(\kappa)}\) of
\cite{ABR1}, with \(W\) in place of \(S\), our barriers, and all
\(h\in[-2,2]\) in place of the points of a grid.
Put \(\mathcal T_n=e^{-n-100}\mathbb Z\cap[-2,2]\) and
\[
 H(y)=\{h\in\mathcal T_n:\eps X(\tau+h)>m(n)+y\}.
\]
The sets \(A_\ell\) and \(D_\ell\) of \cite{ABR1} are not used.

\begin{lemma}[The random model]\label{lem:rm}
Let \((Z_p)\) be as above and \(h\in\mathbb R\). For primes \(p\) with
\(\log p\ge e^{1000}\) put
\[
 X^\eps_p(h)=\eps\Ima\Bigl(\frac{Z_p}{p^{1/2+ih}}
 +\frac{Z_p^2}{2p^{1+2ih}}\Bigr),\qquad m_p=\frac1{2p}+\frac1{8p^2}.
\]
\textup{(i)} The \(X^\eps_p(h)\) are independent and symmetric,
\(\mathbb EX^\eps_p(h)=0\), \(\mathbb EX^\eps_p(h)^2=m_p\) and
\(|X^\eps_p(h)|\le2p^{-1/2}\).
\textup{(ii)} \(\mathbb Ee^{\lambda X^\eps_p(h)}\le e^{\lambda^2m_p/2}\)
for every real \(\lambda\).
\textup{(iii)} If \(\mathcal P\) is a finite set of such primes,
\(s^2=\sum_{p\in\mathcal P}m_p\) and \(q\ge1\) is an integer, then
\[
 \mathbb E\Bigl[\Bigl(\sum_{p\in\mathcal P}X^\eps_p(h)\Bigr)^{2q}\Bigr]
 \le e\sqrt q\,\frac{(2q)!}{2^qq!}\,s^{2q}.
\]
\textup{(iv)} The function \(t\mapsto W_k(t-\tau+h)\), that is,
\(W_k(h)\) with \(\tau\) replaced by \(t\), lies in \(\mathcal
F_{\exp(2e^k)}\), and the substitution \(p^{-it}\mapsto Z_p\) sends it to
\(\sum_{e^{1000}\le\log p\le e^k}X^\eps_p(h)\).
\end{lemma}

\begin{proof}
Write \(e^{i\theta_p}=Z_pp^{-ih}\). The \(\theta_p\) are independent and
uniform, and \(X^\eps_p=\eps(\sin\theta_p/\sqrt p
+\sin2\theta_p/(2p))\). The reflection \(\theta_p\mapsto-\theta_p\) gives
the symmetry, and orthogonality gives the mean and the variance, which
proves (i). For (ii), \(p\ge\exp(e^{1000})\) gives
\((X^\eps_p)^2\le(1+\frac1{2\sqrt p})^2/p\le3m_p\), so for \(l\ge1\),
\(\mathbb E(X^\eps_p)^{2l}\le(3m_p)^{l-1}\mathbb E(X^\eps_p)^2
\le(2l-1)!!\,m_p^l\). The odd moments vanish, and
\((2l-1)!!/(2l)!=1/(2^ll!)\), so \(\mathbb Ee^{\lambda X^\eps_p}\le
\sum_l(\lambda^2m_p/2)^l/l!\). In (iii) both sides vanish if \(\mathcal P\) is empty.
Otherwise \(s^2>0\), and (i) and (ii) give \(\mathbb
E\cosh(\lambda\sum X^\eps_p)\le e^{\lambda^2s^2/2}\), and \(x^{2q}\le
(2q)!\lambda^{-2q}\cosh(\lambda x)\). Take \(\lambda^2=2q/s^2\) and use
\(q!\,e^q\le e\sqrt q\,q^q\). For (iv), \(W_k=\eps\Ima\widetilde W_k\)
is a polynomial in \(p^{\pm it}\), \(p^{\pm2it}\) with
\(p\le\exp(e^k)\), and the substitution sends \(p^{-s_h}\) to
\(Z_pp^{-1/2-ih}\) and its conjugate to the conjugate.
\end{proof}

\begin{proposition}[Decoupling for the walk of the argument]
\label{prop:master}
For each \(\Lambda\ge20\) there are \(y_1\ge4000\), \(j_1\) and \(K\),
depending only on \(\Lambda\), with the following property. Let
\(\ell\ge-1\) satisfy
\begin{equation}\label{eq:lc}
 \exp\bigl(10^6(n-n_\ell)^{10^5}e^{n_{\ell+1}}\bigr)\le
 \exp\bigl(\tfrac1{100}e^n\bigr),
\end{equation}
let \(k\in(n_\ell,n_{\ell+1}]\) be an integer with \(k\ge n_0-1\) and
\(n-k\ge j_1\), and
let \(\mathcal Q\) be a Dirichlet polynomial of length
\(N\le\exp(\frac1{100}e^n)\) supported on integers all of whose prime
factors exceed \(\exp(e^k)\). Then for \(y_1\le y\le n\) and
\(L_y(k)\le w-m(k)\le U_y(k)\),
\begin{multline*}
 \mathbb E\Bigl[\sup_{|h|\le2}\bigl\{|\mathcal Q(s_h)|^2\,
   \mathbf 1\bigl(h\in B^{(k)}\cap C^{(k)},\
   W_k(h)\in(w,w+1]\bigr)\bigr\}\Bigr]\\
 \le K\,\mathbb E|\mathcal Q(\tfrac12+i\tau)|^2\,
   \bigl(e^{-k}\log N+(n-k)^{800}\bigr)\\
   {}\times y\,\bigl(U_y(k)-w+m(k)+2\bigr)\,
   \exp\bigl(-2(w-m(k))-(w-k)^2/k\bigr).
\end{multline*}
\end{proposition}

\begin{remark}[On Proposition~\ref{prop:master}]\label{rem:master}
This is an analogue of \cite[Lemma~3]{ABR1}, which concerns the real
part \(S_k\) and slope \(20\). There the sets are restricted to a grid,
\(\ell\ge0\), \(4000\le y\le n\), and \(w-m(k)\) lies strictly
between the barriers; here the supremum is over all \(|h|\le2\), the
endpoints are included, and there are further conditions on \(k\). The
lemmas of the proof \cite[Lemmas~7 and~8]{ABR1} are stated for
\(\ell\ge-1\), and \cite[\S5.4]{ABR1} uses the case \(k=n_0\). The proof
\cite[\S7 and Appendices~A, B]{ABR1} uses the walk in three ways:
through mean values of Dirichlet polynomials, whose error terms are
uniform in the coefficients; through a random model, whose summands for \(W_k\) are
trigonometric polynomials in the phases with coefficients of the same
moduli as those for \(S_k\) (but they are symmetric, while those for
\(S_k\) have third moment \(3/(8p^2)\)); and through the
width of the band between the barriers, which for slope \(\Lambda\) is
\(\asymp\Lambda\min(k,n-k)\) instead of \(\asymp\min(k,n-k)\).
Appendix~\ref{app:master} goes through these in turn. The last one is
the reason for \(y\ge y_1(\Lambda)\) and \(n-k\ge j_1(\Lambda)\).
\end{remark}

\subsection{Choice of parameters and reduction}

Fix
\begin{equation}\label{eq:Lambda}
 \Lambda\ge\Lambda_0:=\max\Bigl\{10^3,\ \frac{4C_w^2}{25C_2}\,
   e^{2000C_2}\Bigr\},
\end{equation}
and let \(y_1\), \(j_1\), \(K\) be as in
Proposition~\ref{prop:master}. From now on all constants, including
those implied by \(\ll\), may depend on \(\Lambda\) and on
\(C_w,C_2,C_3\); since these are fixed, they are absolute. Let
\(z_1\ge e\) be a large constant; finitely many conditions of the form
\(z_1\ge c(\Lambda)\) are imposed below. For large \(n\) let \(L\) be the
largest integer \(\ell\ge1\) with \(\log_\ell n\ge z_1\). Then
\(n-n_\ell=10^6\log_\ell n\ge10^6z_1\) for \(1\le\ell\le L\),
\(n-n_L<10^6e^{z_1}\), and \eqref{eq:lc} holds for \(-1\le\ell\le L-1\):
for \(\ell\ge1\) it reads \(10^8(10^6\log_\ell n)^{10^5}\le
(\log_\ell n)^{10^6}\), and \(\log_\ell n\ge e^{z_1}\) for \(\ell\le
L-1\).

Put \(b=\frac34\log n\) and
\[
 D_n(t)=\exp\bigl(-2t-(t-b)_+^2/n\bigr),\qquad p_y=2+2(y-b)_+/n.
\]
For \(0\le y\le n\) we have \(2\le p_y\le4\). For \(0<k\le n\), writing \(z=w-m(k)\),
\begin{equation}\label{eq:decay-cell}
 e^{-2z-(w-k)^2/k}\le D_n(z)\le D_n(y)e^{p_y(y-z)} .
\end{equation}
Indeed \(w-k=z-bk/n\), so \((w-k)^2/k\ge(z-b)_+^2/n\). The second bound follows by concavity of
\(\log D_n\). Also \(D_n(y)\asymp e^{-2y-(y-b)^2/n}\) for \(y\ge0\) since \(b^2/n\) is bounded.

\begin{lemma}\label{lem:reduce}
Theorem~\ref{thm:fhk} follows if, for some \(T_*\) and all
\(T\ge T_*\) and \(y_1\le y\le n\),
\begin{equation}\label{eq:main-fhk}
 \PT\bigl(H(y)\ne\varnothing\bigr)\ll yD_n(y).
\end{equation}
\end{lemma}

\begin{proof}
If \(T<T_*\), then \(|X(t)|\le C(T_*)\) for \(15\le t\le3T_*\), so the
probability in Theorem~\ref{thm:fhk} vanishes for \(y>C(T_*)+1\) and is
trivially bounded otherwise. Let \(T\ge T_*\). Consecutive points of
\(\mathcal T_n\) bound cells of length
\(\delta=e^{-n-100}=e^{-100}/\log T\) that cover \([-1,1]\), and as in Section~\ref{sec:growing},
Lemma~\ref{lem:mono} gives \(\sup_{|h|\le1}\eps X(\tau+h)\le
\max_{h\in\mathcal T_n}\eps X(\tau+h)+\delta\log T\). Hence the
probability in Theorem~\ref{thm:fhk} is at most
\(\PT(H(u)\ne\varnothing)\) with \(u=y-e^{-100}\). For \(y\le n\),
\(D_n(u)\le D_n(y)e^{4(y-u)}\) by \eqref{eq:decay-cell}, so \eqref{eq:main-fhk} suffices when \(u\ge y_1\).
For \(u<y_1\), use \(D_n(y)\ge e^{-3y}\) on this range.
Let now \(y>n\) and \(V=m(n)+u\). Then
\(|\mathcal T_n|\le5e^{n+100}\), and for each \(h\in\mathcal T_n\)
Markov's inequality and \cite[Corollary~1.5]{Hughes2611} with \(k=2\)
(which states that \(\frac1{T'}\int_{T'}^{2T'}e^{2k\eps X(t)}\,dt\asymp
(\log T')^{k^2}\) for each fixed \(k>0\) and either sign, under the
one-sided inequality, which holds for \(\zeta\) by
\cite[Corollary~A.6]{Hughes2611} as in Lemma~\ref{lem:os}),
applied on \([T',2T']\), \(T'\in\{T/2,T,2T\}\), as in Section~\ref{sec:growing}, give
\(\PT(\eps X(\tau+h)>V)\le e^{-4V}\mathbb E\,e^{4\eps X(\tau+h)}\ll
e^{-4V}e^{4n}=n^3e^{-4u}\). Thus
\begin{equation}\label{eq:far-moment}
 \PT(Z_\eps>y)\le\PT(H(u)\ne\varnothing)\ll n^3e^{n-4y}
 \le n^3e^{-n}e^{-2y}\ll e^{-2y}\qquad(y>n).
\end{equation}
\end{proof}

From now on \(T\ge T_*\) is large and \(y_1\le y\le n\).

\subsection{The iteration}

Let \(0\le\ell<L\) and \(h\in G_\ell\setminus G_{\ell+1}\). Let \(k\) be
the least integer in \((n_\ell,n_{\ell+1}]\) with
\(W_k(h)>m(k)+U_y(k)\) or \(W_k(h)\le m(k)+L_y(k)\); we say that \(h\)
\emph{exits upward}, respectively \emph{downward}, at \(k\). Put
\(k'=k-1\). Then \(h\in B^{(k')}\cap C^{(k')}\), and
\(k'\in(n_{\ell'},n_{\ell'+1}]\) with \(\ell'=\ell\) if \(k'>n_\ell\)
and \(\ell'=\ell-1\) otherwise (then \(k'=\lfloor n_\ell\rfloor\), as
consecutive scales differ by more than \(1\)). Moreover
\(k'\ge\lfloor n_0\rfloor\), \(n-k'>n-n_{\ell+1}\ge n-n_L\), and
\eqref{eq:lc} holds for \(\ell'\), so Proposition~\ref{prop:master}
applies at level \(k'\). Every
\(h\in H(y)\) lies outside \(G_0\), or in \(G_L\), or in exactly one
\(G_\ell\setminus G_{\ell+1}\), so
\begin{multline}\label{eq:scheme}
 \PT(H(y)\ne\varnothing)\le\PT(\exists h\in\mathcal T_n\setminus G_0)
 +\sum_{\ell=0}^{L-1}\Bigl(\PT(\mathcal E_\ell^{\uparrow})
 +\PT(\mathcal E_\ell^{\downarrow})\Bigr)
 +\PT(\exists h\in\mathcal T_n\cap G_L),
\end{multline}
where \(\mathcal E_\ell^{\uparrow}\) is the event that some
\(h\in\mathcal T_n\cap G_\ell\) exits upward in \((n_\ell,n_{\ell+1}]\),
and \(\mathcal E_\ell^{\downarrow}\) the event that some
\(h\in H(y)\cap G_\ell\) exits downward there.

\begin{lemma}[Initial step]\label{lem:initial}
\(\PT(\exists h\in\mathcal T_n\setminus G_0)\ll D_n(y)\).
\end{lemma}

\begin{proof}
If \(h\notin G_0\), there is an integer \(k\) with \(\lceil
y/4\rceil\le k\le n_0\) and either \(W_k(h)>m(k)+U_y(k)\) or
\(W_k(h)\le m(k)+L_y(k)\). Since \(\log t/t\) decreases for \(t>e\), we
have \(\frac kn\log n\le\log k\), so \(m(k)\ge k-\frac34\log k\) and
\(m(k)+U_y(k)\ge x_k^+:=k+y+10\log k\); and \(m(k)+L_y(k)\le
k+y-\Lambda k\le-x_k^-\) with \(x_k^-:=(\Lambda-5)k\), as \(y\le4k\).
By Mertens' theorem \cite[(74)]{ABR1} there is an absolute \(C\ge0\) with
\(\sum_{e^{1000}\le\log p\le e^k}m_p\le(k+C)/2\). Let
\(x\in\{x_k^+,x_k^-\}\) and \(q=\lceil x^2/(k+C)\rceil\); then
\(q\ll\Lambda^2k\). By Lemma~\ref{lem:rm}(iv), \(W_k^q\) lies in \(\mathcal F_H\) with
\(\log H\le2qe^k\le e^n/8\) (a product of fractions with numerators
and denominators at most \(H_1\), \(H_2\) reduces to one with both at
most \(H_1H_2\)), and the substitution sends it to
\((\sum X^\eps_p(h))^q\). So Lemma~\ref{lem:trig}(a), (b) and
Lemma~\ref{lem:rm}(iii) give
\[
 \PT\Bigl(\sup_{|h|\le2}|W_k(h)|\ge x\Bigr)\le
 \frac{\mathbb E\sup_{|h|\le2}W_k(h)^{2q}}{x^{2q}}
 \ll qe^k\,q^{1/2}\frac{(2q)!}{2^qq!}\Bigl(\frac{k+C}{2x^2}\Bigr)^q
 \ll q^{3/2}e^{k-x^2/(k+C)},
\]
by Stirling's formula and the choice of \(q\). For \(x=x_k^+\) and \(a=y+10\log k\le5k\),
\[
 \frac{x^2}{k+C}=k+2a+\frac{a^2-C(k+2a)}{k+C}
 \ge k+2a+\frac{y^2}n-11C,
\]
as \(k\le n/2\) and \(n\) is large. Hence the probability is \(\ll k^{-18}D_n(y)\).
Since \(x_k^-\ge x_k^+\), the same bound applies to the other exit.
Summing over \(k\ge y/4\) gives the claim.
\end{proof}

\begin{lemma}[Upper barrier]\label{lem:upper}
For \(0\le\ell<L\),
\(\PT(\mathcal E_\ell^{\uparrow})\ll yD_n(y)(\log_{\ell+1}n)^{-100}\).
\end{lemma}

\begin{proof}
We follow \cite[\S5.4]{ABR1}. Suppose that \(h\in\mathcal T_n\cap
G_\ell\) exits upward at \(k+1\), and put \(d=n-k\), so \(d\ge
n-n_{\ell+1}\ge10^6z_1\). As explained above,
Proposition~\ref{prop:master} applies at level \(k\), and \(h\in
B^{(k)}\cap C^{(k)}\). Cover \((m(k)+L_y(k),m(k)+U_y(k)]\) by the
half-open intervals of length \(\frac12\) starting at \(m(k)+\bar w\),
\(\bar w\in L_y(k)+\frac12\mathbb Z_{\ge0}\), \(\bar w<U_y(k)\); each lies
in the unit interval \((w,w+1]\) with \(w=m(k)+\bar w\) used in
Proposition~\ref{prop:master}. If \(W_k(h)\) lies in the one starting
at \(m(k)+\bar w\), then with \(V=U_y(k+1)-\bar w\ge-\frac1{100}\),
\[
 W_{k+1}(h)-W_k(h)>m(k+1)-m(k)+V-\tfrac12\ge V+\tfrac14 .
\]
Let \(V_1=V+\frac54\) and \(q=\lfloor V_1^2/10\rfloor\). If \(q=0\) take
\(\mathcal Q=1\). Otherwise let \(\mathcal Q=(-i\eps(\widetilde
W_{k+1}-\widetilde W_k)+1)^q\), a Dirichlet polynomial supported on
\(1\) and on integers with prime factors in
\((\exp(e^k),\exp(e^{k+1})]\), of length \(N\le\exp(2qe^{k+1})\). Since
\(\Re(-i\eps\widetilde W)=W\), we have \(|\mathcal Q(s_h)|\ge
V_1^q\) at such \(h\). By Minkowski's inequality and
Lemma~\ref{lem:moments}, applied with \(z=\exp(e^{k+1})\) as in the
remark after it (the variance parameter of the increment is at most
\(2\), and \(z^{2q}=\exp(2qe^{k+1})\le T^{1/100}\) by the bound on
\(q\) below), \(\mathbb E|\mathcal Q|^2\le4^q(\mathbb E|\widetilde
W_{k+1}-\widetilde W_k|^{2q}+1)\ll8^qq!\), hence by Stirling's formula
\(\mathbb E|\mathcal Q|^2V_1^{-2q}\ll\sqrt q\,(0.8/e)^q\ll
e^{-V_1^2/10}\) if \(q\ge1\); if \(q=0\), then \(\mathbb
E|\mathcal Q|^2V_1^{-2q}=1\le e\,e^{-V_1^2/10}\) as \(V_1^2<10\). As \(\bar w\ge L_y(k)\), \(V_1\le\Lambda
d+10^3\log d+3\), so \(q\le\Lambda^2d^2\), \(\log N\le2\Lambda^2d^2e^{k+1}
\le\frac1{100}e^n\) and \(e^{-k}\log N\le d^{800}\). By
Proposition~\ref{prop:master} and \eqref{eq:decay-cell}, the contribution of this \(k\) is
\begin{align*}
 &\ll d^{800}yD_n(y)\sum_{\bar w}\bigl(U_y(k)-\bar w+2\bigr)e^{p_y(y-\bar w)-V_1^2/10}\\
 &\ll yD_n(y)d^{800-2000}\sum_{V}(V+3)e^{4V_+-(V+5/4)^2/10}
 \ll yD_n(y)d^{-1200}.
\end{align*}
Indeed \(U_y(k+1)=y+10^3\log(d-1)\) as \(k+1>n/2\), so
\(p_y(y-\bar w)\le-2000\log(d-1)+4V_+\).
The sum over \(V\ge-1/100\) is bounded uniformly in the translate of \(\tfrac12\mathbb Z\).
Summing over \(d\ge10^6\log_{\ell+1}n\) gives the claim.
\end{proof}

\begin{lemma}[Lower barrier]\label{lem:lower}
For \(0\le\ell<L\),
\(\PT(\mathcal E_\ell^{\downarrow})\ll yD_n(y)(\log_\ell n)^{-1}\).
\end{lemma}

\begin{proof}
Fix an integer \(k\in(n_\ell,n_{\ell+1}]\) and put \(d=n-k\), so that
\(10^6z_1\le d<n/2\). Let
\[
 y_k=T^{2C_2/(\Lambda d)},\qquad
 \text{so that}\quad C_2\frac{\log T}{\log y_k}=\frac{\Lambda d}2 .
\]
Since \(d<n/2\), \(\log y_k\ge 4C_2e^n/(\Lambda n)\), so \(e^{2\pi}\le
y_k\le T/2\); and \(2e^k\le\log y_k\), that is \(e^d\ge\Lambda
d/C_2\), because \(d\) is large. Write \(u_p=\log p/\log y_k\) and
\(w=w_\eps\). For \(h\in\mathcal T_n\), since \(w(0)=-i\eps\) and
\(p^2\le y_k\) whenever \(\log p\le e^k\),
\[
 P_{\eps,y_k}(\tau+h)=W_k(h)+\mathcal D(h)+\mathcal R(h)+\mathcal F(h),
\]
where \(\mathcal D\), \(\mathcal R\), \(\mathcal F\) are the real parts
of
\begin{align*}
 \widetilde{\mathcal D}(h)&=\sum_{e^{e^k}<p\le y_k}\frac{w(u_p)}{p^{s_h}}
   +\sum_{e^{e^k}<p,\ p^2\le y_k}\frac{w(2u_p)}{2p^{2s_h}},\\
 \widetilde{\mathcal R}(h)&=\sum_{e^{1000}\le\log p\le e^k}
   \Bigl(\frac{w(u_p)-w(0)}{p^{s_h}}+\frac{w(2u_p)-w(0)}{2p^{2s_h}}\Bigr),\\
 \widetilde{\mathcal F}(h)&=\sum_{\log p<e^{1000}}
   \Bigl(\frac{w(u_p)}{p^{s_h}}+\frac{w(2u_p)}{2p^{2s_h}}\Bigr),
\end{align*}
and \(|\mathcal F|\le K_0:=C_w\sum_{\log p<e^{1000}}(p^{-1/2}+p^{-1})\),
an absolute constant.

Suppose that \(h\in H(y)\) exits downward at \(k\). Then \(W_k(h)\le
m(k)+y-\Lambda d\) and \(\eps X(\tau+h)>m(n)+y\ge m(k)+y\), so by
Lemma~\ref{lem:os} (for almost every \(\tau\), since only finitely many
points \(\tau+h\) are involved)
\[
 \Lambda d<\eps X(\tau+h)-W_k(h)\le\mathcal D(h)+\mathcal R(h)+K_0
   +\frac{\Lambda d}2+C_3 .
\]
As \(\Lambda d\ge24(K_0+C_3)\), it follows that
\(|\widetilde{\mathcal D}(h)|>\Lambda d/4\) or
\(|\widetilde{\mathcal R}(h)|>\Lambda d/6\).

\emph{(a) Primes above \(\exp(e^k)\).} Let
\(q=\lfloor\Lambda d/(200C_2)\rfloor\), so that \(q\ge\Lambda
d/(250C_2)\). The polynomial \(\mathcal Q=\widetilde{\mathcal D}^q\)
has length at most \(y_k^q\le T^{1/100}\) and is supported on integers
whose prime factors exceed \(\exp(e^k)\ge\exp(e^{k'})\), \(k'=k-1\).
The point \(h\) lies in \(B^{(k')}\cap C^{(k')}\) and
\(W_{k'}(h)\in(w_i,w_i+1]\) for some \(w_i=m(k')+L_y(k')+i\),
\(0\le i<U_y(k')-L_y(k')\). By Markov's inequality and
Proposition~\ref{prop:master} at level \(k'\), using \eqref{eq:decay-cell} with
\(z=L_y(k')+i\) and \(p_y(y-z)\le4\Lambda(d+1)-2i\),
\begin{multline*}
 \PT\bigl(\exists h\in B^{(k')}\cap C^{(k')}:
   |\widetilde{\mathcal D}(h)|>\tfrac14\Lambda d\bigr)
 \le K\,\frac{\mathbb E|\widetilde{\mathcal D}|^{2q}}{(\Lambda d/4)^{2q}}\,
 \bigl(e^{-k'}\log y_k^q+(d+1)^{800}\bigr)\\
 \times yD_n(y)\sum_i\bigl(U_y(k')-L_y(k')-i+2\bigr)e^{4\Lambda(d+1)-2i}
 \ll\frac{\mathbb E|\widetilde{\mathcal D}|^{2q}}{(\Lambda d/4)^{2q}}\,
 d\,e^{d}\,yD_n(y)e^{4\Lambda d},
\end{multline*}
since \(L_y(k')\ge y-\Lambda(d+1)\), \(U_y(k')-L_y(k')\le2\Lambda(d+1)\),
\(e^{-k'}\log y_k^q\le e^{d+1}/100\) and \((d+1)^{800}\le e^{d+1}\). By
Lemma~\ref{lem:moments} with \(a_p=w(u_p)\), \(b_p=w(2u_p)\): here
\(V\le C_w^2\sum_{e^{e^k}<p\le y_k}p^{-1}\le C_w^2(d+1)\) by Mertens'
theorem, since \(\log\log y_k<n\), and \(V'\le C_w^2e^{-e^k}\), so
\((V^{1/2}+V'^{1/2})^2\le2C_w^2d\). With \(q!\le q^q\) and
\(q\le\Lambda d/(200C_2)\),
\[
 \frac{\mathbb E|\widetilde{\mathcal D}|^{2q}}{(\Lambda d/4)^{2q}}
 \le K_1\Bigl(\frac{32C_w^2q}{\Lambda^2d}\Bigr)^q
 \le K_1\Bigl(\frac{4C_w^2}{25C_2\Lambda}\Bigr)^q
 \le K_1e^{-8\Lambda d},
\]
by \eqref{eq:Lambda}, which gives \(\log(25C_2\Lambda/(4C_w^2))\ge
2000C_2\), and \(q\ge\Lambda d/(250C_2)\) since \(\Lambda d/(200C_2)\ge5\).
So case (a) has probability
\(\ll yD_n(y)d\,e^{d-4\Lambda d}\le yD_n(y)e^{-2\Lambda d}\).

\emph{(b) Primes up to \(\exp(e^k)\).} Split
\(\widetilde{\mathcal R}=\sum_{i=0}^\ell\widetilde{\mathcal R}_i\)
according to the primes: \(\widetilde{\mathcal R}_0\) over
\(p\le\Xi_0:=\min(T_1,\exp(e^k))\), and \(\widetilde{\mathcal R}_i\)
over \(T_i<p\le\Xi_i:=\min(T_{i+1},\exp(e^k))\) for \(1\le i\le\ell\).
Put \(x_i=n-\log\log\Xi_i\); then \(x_i\ge n-n_{i+1}\) for all
\(i\le\ell\) (for \(i=\ell\), \(x_\ell=d\ge n-n_{\ell+1}\)). For
\(p\le\Xi_i\) the coefficients of \(\widetilde{\mathcal R}_i\) are at
most \(C_wu_p\) and \(2C_wu_p\) in modulus, with
\(u_p\le\log\Xi_i/\log y_k=\Lambda de^{-x_i}/(2C_2)\). We apply
Lemma~\ref{lem:moments} to \(\widetilde{\mathcal R}_i\) with \(z=\Xi_i\) as
in the remark after it; then \(V'\le C_w^2\sum_{p\le\Xi_i}u_p^2/p^2\) is at
most the bound for \(V\), and since \(\sum_{p\le z}(\log p)^2/p\le\log
z\sum_{p\le z}(\log p)/p<(\log z)^2\) for \(z>1\)
\cite[(3.24)]{RS62},
\((V^{1/2}+V'^{1/2})^2\le2(V+V')\le4(C_w\Lambda d/(2C_2))^2e^{-2x_i}\). Let \(\eta_i=\frac12(\ell+1-i)^{-2}\), so
that \(\sum_i\eta_i<1\) and \(|\widetilde{\mathcal R}|>\Lambda d/6\)
forces \(|\widetilde{\mathcal R}_i|>\eta_i\Lambda d/6\) for some \(i\).
Take \(q_i=\lfloor e^{x_i}/200\rfloor\), so that
\(\widetilde{\mathcal R}_i^{q_i}\) has length at most
\(\Xi_i^{2q_i}\le\exp(\frac1{100}e^n)\). Then
\begin{equation}\label{eq:Ri}
 \frac{\mathbb E|\widetilde{\mathcal R}_i|^{2q_i}}
   {(\eta_i\Lambda d/6)^{2q_i}}
 \le K_1\bigl(M_ie^{-x_i}\bigr)^{q_i},\qquad
 M_i=\frac{9C_w^2}{50C_2^2\eta_i^2}.
\end{equation}

For \(i=0\) we use no conditioning. The polynomial
\(\widetilde{\mathcal R}_0^{q_0}\) has length at most
\(\Xi_0^{2q_0}\le\exp(\frac1{100}e^n)\), so Lemma~\ref{lem:trig} gives
\(\mathbb E\sup_{|h|\le2}|\widetilde{\mathcal
R}_0(h)|^{2q_0}\ll e^n\,\mathbb E|\widetilde{\mathcal R}_0|^{2q_0}\). Since
\(x_0\ge n-n_1=10^6\log n\) and \(M_0\le Cn^4\le e^{x_0/2}\) (as
\(\ell+1\le L+1\le n\)), \eqref{eq:Ri} gives
\(\PT(\exists h\in[-2,2]:|\widetilde{\mathcal R}_0(h)|>\eta_0\Lambda d/6)\ll
e^{n-q_0x_0/2}\le e^{-6n}\le D_n(y)e^{-n}\), since \(D_n(y)\ge e^{-3y}\).

For \(1\le i\le\ell\) we condition at level \(\kappa_i=\lfloor
n_i\rfloor\in(n_{i-1},n_i]\): \(\widetilde{\mathcal R}_i^{q_i}\) is
supported on integers with prime factors \(>T_i\ge\exp(e^{\kappa_i})\),
and \(h\in G_\ell\subset B^{(\kappa_i)}\cap C^{(\kappa_i)}\).
Proposition~\ref{prop:master} at level \(\kappa_i\), with the same
decomposition into cells as in (a), gives
\[
 \PT\bigl(\exists h\in G_\ell:|\widetilde{\mathcal R}_i(h)|>
 \tfrac16\eta_i\Lambda d\bigr)\ll\bigl(M_ie^{-x_i}\bigr)^{q_i}
 (n-\kappa_i)\,e^{n-\kappa_i}\,yD_n(y)e^{4\Lambda(n-\kappa_i)}.
\]
Write \(a=\log_in\ge\log_\ell n\ge z_1\). Then \(n-\kappa_i\le10^6a+1\),
\(x_i\ge n-n_{i+1}=10^6\log a\), \(e^{x_i}\ge a^{10^6}\), and
\(\ell+1-i\le a\), because \(\log_in\) is obtained from \(\log_\ell
n\ge1\) by \(\ell-i\) exponentiations and \(e^t\ge t+1\). Hence
\(M_i\le Ca^4\le e^{x_i/2}\), and the last display is
\[
 \ll yD_n(y)\exp\Bigl((4\Lambda+2)(10^6a+1)
   -\bigl(\tfrac{a^{10^6}}{200}-1\bigr)\tfrac{10^6\log a}2\Bigr)
 \le yD_n(y)\exp\bigl(-a^{10^5}\bigr),
\]
for \(z_1\) large.

\emph{Summation.} The number of \(k\) is at most \(n\) for \(\ell=0\)
and at most \(10^6\log_\ell n\) for \(\ell\ge1\). Summing (a) over
\(k\) gives \(\ll yD_n(y)e^{-2\Lambda(n-n_{\ell+1})}
=yD_n(y)(\log_\ell n)^{-2\cdot10^6\Lambda}\). Summing (b) over \(k\)
and \(i\) gives \(\ll yD_n(y)\bigl(ne^{-n}+\log_\ell n\cdot
e^{-(\log_\ell n)^{10^5}}\bigr)\), since \(\log_i n\ge\log_\ell n+\ell-i\)
for \(i\le\ell\), and the sum over \(i\) is bounded by a geometric series. Both
are \(\ll yD_n(y)(\log_\ell n)^{-1}\).
\end{proof}

\begin{lemma}[Final step]\label{lem:final}
\(\PT(\exists h\in\mathcal T_n\cap G_L)\ll yD_n(y)\).
\end{lemma}

\begin{proof}
Let \(\kappa=\lfloor n_L\rfloor\in(n_{L-1},n_L]\). Every \(h\in G_L\)
lies in \(B^{(\kappa)}\cap C^{(\kappa)}\) and has
\(W_\kappa(h)>m(\kappa)+L_y(\kappa)\). Proposition~\ref{prop:master} with
\(\mathcal Q\equiv1\) at level \(\kappa\), summed over the cells as in
the proof of Lemma~\ref{lem:lower}, gives
\[
 \PT(\exists h\in G_L)\ll(n-\kappa)^{801}\,y\,
   D_n(y)e^{4\Lambda(n-\kappa)}\ll yD_n(y),
\]
because \(n-\kappa\le n-n_L+1<10^6e^{z_1}+1\) is bounded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fhk}]
In each application of Proposition~\ref{prop:master} above the level
\(k\) satisfies \(k\ge\lfloor n_0\rfloor\ge n_0-1\),
\(n-k\ge n-n_L\ge10^6z_1\ge j_1\) (the last inequality is one of
the conditions \(z_1\ge c(\Lambda)\)), \(y\ge y_1\), and
\eqref{eq:lc} holds for the relevant index (\(-1\le\ell\le L-1\)). By
\eqref{eq:scheme} and Lemmas~\ref{lem:initial}--\ref{lem:final},
\[
 \PT(H(y)\ne\varnothing)\ll D_n(y)+yD_n(y)\sum_{\ell=0}^{L-1}
 \Bigl(\frac1{(\log_{\ell+1}n)^{100}}+\frac1{\log_\ell n}\Bigr)
 +yD_n(y)\ll yD_n(y),
\]
since \(\log_\ell n\ge\log_Ln\ge z_1\) and the iterated logarithms grow
like a tower as \(\ell\) decreases. This is \eqref{eq:main-fhk}, and
Lemma~\ref{lem:reduce} completes the proof.
\end{proof}

\section{Mesoscopic windows}\label{sec:meso}

In this section we prove Theorem~\ref{thm:meso}. Let \(\omega\) be real
with \(1000\le\omega\le n\) (the case \(\omega<1000\) is deduced from
Theorem~\ref{thm:main}(a) at the end of the section), put
\(n'=n-\omega\), and keep the notation of Section~\ref{sec:fhk}; in
particular \(W_\omega(h)\) is the sum over \(e^{1000}\le\log p\le
e^\omega\).

On the window \(|h|\le2e^{-\omega}\) the primes \(p\le\exp(e^\omega)\)
contribute an almost constant amount, and the primes
\(p>\exp(e^\omega)\) form a walk of \(n'\) steps, for which we run the
iteration of Section~\ref{sec:fhk}. Its quantities are of two kinds.
\emph{Levels} count steps of the walk: \(k\), \(j\), \(r\), \(d\), the
barriers, \(m(k)\), the scales \(n_\ell\), \(\Delta_j\), \(\psi\), and the
conditions relating \(y\), \(y_1\), \(j_0\), \(z_1\), \(L\) and \(n\).
For the new walk they are counted from \(\omega\), and \(n\) becomes
\(n'\). \emph{Lengths} are the ranges of the primes, the lengths of
Dirichlet polynomials, the parameter \(y_k\) of the one-sided
inequality, the window and the spacing of the grid; they stay absolute.
A step of Section~\ref{sec:fhk} or Appendix~\ref{app:master} that
involves only levels is an inequality between real numbers that holds
once \(n\) is large in terms of \(\Lambda\) and \(z_1\), and it holds
with \(n'\) in place of \(n\) once \(n'\) is large. We write out every
step in which a length, the window or the primes \(p\le\exp(e^\omega)\)
enter. Two ingredients are new: a bound for suprema over two windows
(Lemma~\ref{lem:sup2}), and a bound for the fluctuation of the primes
\(p\le\exp(e^\omega)\) on the window (Lemma~\ref{lem:small}), which is
carried through the iteration as a weight.

\subsection{Two lemmas}

\begin{lemma}[Suprema over two windows]\label{lem:sup2}
Let \(0<\delta\le1\) and \(I=[-2\delta,2\delta]\), and let \(F\in\mathcal
F_{H_1}\) and \(G\in\mathcal F_{H_2}\) involve disjoint sets of primes,
with \(H_1H_2\le T^{1/4}\). Then
\[
 \mathbb E\Bigl[\sup_{v\in I}|F(\tau+v)|^2\sup_{h\in I}|G(\tau+h)|^2\Bigr]
 \ll(1+8\delta\log H_1)(1+8\delta\log H_2)\,\|F\|^2\|G\|^2 ,
\]
with an absolute implied constant. In particular, taking \(G=1\),
\(\mathbb E\sup_{h\in I}|F(\tau+h)|^2\ll(1+8\delta\log H_1)\|F\|^2\)
if \(H_1\le T^{1/4}\).
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:trig}(b), \(\sup_I|f|^2\le\int_Ia_f\)
for \(f\in C^1(I)\), where \(a_f=|I|^{-1}|f|^2+2|f||f'|\) and
\(|I|=4\delta\). Let \(f(v)=F(\tau+v)\) and \(g(h)=G(\tau+h)\), so that
\(\sup_I|f|^2\sup_I|g|^2\le\int_I\int_Ia_f(v)a_g(h)\,dv\,dh\). For
\(F=\sum c(a,b)(a/b)^{it}\) write \(F'=\sum c(a,b)\,i\log(a/b)(a/b)^{it}\);
then \(f'(v)=F'(\tau+v)\) and \(\|F'\|\le\log H_1\|F\|\), and likewise
for \(G\). Expanding, \(a_f(v)a_g(h)\) is a sum of four terms
\(c\,|F_1(\tau+v)G_1(\tau+h)|\,|F_2(\tau+v)G_2(\tau+h)|\) with
\(F_i\in\{F,F'\}\), \(G_i\in\{G,G'\}\) and
\(c\in\{|I|^{-2},2|I|^{-1},4\}\). For fixed \(v\) the function
\(t\mapsto F_i(t+v)\) is \(\sum c_i(a,b)(a/b)^{iv}(a/b)^{it}\in\mathcal
F_{H_1}\), whose coefficients have the same moduli as those of \(F_i\),
and likewise for \(G_i\) and \(h\). By Lemma~\ref{lem:trig}(c), and then
(a) with \(t_0=T\) and \((H_1H_2)^2\le T^{1/2}\),
\(\mathbb E|F_i(\tau+v)G_i(\tau+h)|^2\ll\|F_i\|^2\|G_i\|^2\). By
Cauchy--Schwarz in \(\tau\), each term has expectation
\(\ll c\,\|F_1\|\|F_2\|\|G_1\|\|G_2\|\), so
\[
 \mathbb E\bigl[a_f(v)a_g(h)\bigr]\ll\bigl(|I|^{-1}+2\log H_1\bigr)
 \bigl(|I|^{-1}+2\log H_2\bigr)\|F\|^2\|G\|^2 .
\]
Integrating over \(I\times I\) gives the claim, since
\(|I|(|I|^{-1}+2\log H)=1+8\delta\log H\).
\end{proof}

Let
\[
 D_\omega(t)=\sum_{e^{1000}\le\log p\le e^\omega}\log p\,
 \Bigl(\frac1{p^{1/2+it}}+\frac1{p^{1+2it}}\Bigr),\qquad
 M=\sup_{|h|\le2e^{-\omega}}|W_\omega(h)-W_\omega(0)| .
\]
Since \(\frac d{dh}\widetilde W_\omega(h)=-iD_\omega(\tau+h)\), we have
\(|W_\omega(h)-W_\omega(0)|\le|h|\sup_{|v|\le|h|}|D_\omega(\tau+v)|\),
and so
\begin{equation}\label{eq:Mbound}
 M\le2e^{-\omega}\sup_{|v|\le2e^{-\omega}}|D_\omega(\tau+v)| .
\end{equation}

\begin{lemma}[Small primes]\label{lem:small}
Let \(j\) be an integer with \(5\le j\le n'+2\), let
\(q=\lfloor(j-1)^2/16\rfloor\) and \(\mathcal
A_j=(2e^{-\omega}D_\omega/(j-1))^q\). Then \(\mathcal A_j\in\mathcal
F_{H_j}\) with \(\log H_j\le2qe^\omega\), it involves only primes
\(p\le\exp(e^\omega)\),
\(\mathbf 1(M\ge j-1)\le\sup_{|v|\le2e^{-\omega}}|\mathcal
A_j(\tau+v)|^2\), and, for large \(T\),
\[
 (1+e^{-\omega}\log H_j)\,\|\mathcal A_j\|^2\ll e^{-(j-1)^2/8}.
\]
In particular \(\PT(M\ge j-1)\ll e^{-(j-1)^2/8}\).
\end{lemma}

\begin{proof}
\(D_\omega^q\) is a Dirichlet polynomial \(\sum_mc_mm^{-it}\) with
\(m\le\exp(2qe^\omega)\), so it lies in \(\mathcal F_{H_j}\) (pairs
\((1,m)\)), and the inequality for \(\mathbf 1(M\ge j-1)\) is
\eqref{eq:Mbound}. As \(q\le(n'+1)^2/16\le e^{n'}/8\), we have
\(H_j^2\le\exp(4qe^\omega)\le T^{1/2}\). So by
Lemma~\ref{lem:trig}(a), for large \(T\), and by
Lemma~\ref{lem:moments}, applied as in the remark after it with
\(z=\exp(e^\omega)\) (so \(z^{2q}\le T^{1/2}\)), \(a_p=\log p\) and
\(b_p=2\log p\),
\[
 \|D_\omega^q\|^2\le2\,\mathbb E|D_\omega(\tau)|^{2q}\le2K_1\,q!\,
 \bigl(V^{1/2}+V'^{1/2}\bigr)^{2q},
\]
where \(V=\sum(\log p)^2/p<e^{2\omega}\) by \cite[(3.24)]{RS62} (as in
the proof of Lemma~\ref{lem:lower}) and \(V'=\sum(\log p)^2/p^2\le1\),
both sums over \(e^{1000}\le\log p\le e^\omega\). Hence
\(V^{1/2}+V'^{1/2}\le1.005e^\omega\), and with \((j-1)^2\ge16q\) and
\(q!\le e\sqrt q\,(q/e)^q\),
\[
 \|\mathcal A_j\|^2\le2K_1\,q!\Bigl(\frac{2.01}{j-1}\Bigr)^{2q}
 \le2eK_1\sqrt q\Bigl(\frac{4.05}{16e}\Bigr)^q\le2eK_1\sqrt q\,e^{-2.37q}.
\]
Since \(q>(j-1)^2/16-1\) and \(1+e^{-\omega}\log H_j\le3q\), the left
side of the claim is \(\ll q^{3/2}e^{-0.148(j-1)^2}\ll e^{-(j-1)^2/8}\).
The last assertion follows from Lemma~\ref{lem:sup2} with \(G=1\) and
\(\delta=e^{-\omega}\).
\end{proof}

\subsection{The shifted walk}
For real \(0\le k\le n'\) put
\[
 W^\sharp_k(h)=W_{\omega+k}(h)-W_\omega(h)
 =\eps\Ima\sum_{e^\omega<\log p\le e^{\omega+k}}\Bigl(\frac1{p^{s_h}}
 +\frac1{2p^{2s_h}}\Bigr).
\]
Let \(n^\sharp_\ell\), \(m^\sharp\), \(U^\sharp_y\) and \(L^\sharp_y\)
be \(n_\ell\), \(m\), \(U_y\) and \(L_y\) of Section~\ref{sec:fhk} with
\(n'\) in place of \(n\); so \(n^\sharp_{-1}=1000\),
\(n^\sharp_0=n'/2\), \(n^\sharp_\ell=n'-10^6\log_\ell n'\) for
\(\ell\ge1\), and \(m^\sharp(k)=k(1-\frac34\frac{\log n'}{n'})\). Put
\(T^\sharp_\ell=\exp(e^{\omega+n^\sharp_\ell})\). For real
\(\kappa\in(1000,n')\) let \(B^{\sharp(\kappa)}\) and
\(C^{\sharp(\kappa)}\) be the sets of
\(h\in[-2e^{-\omega},2e^{-\omega}]\) with \(W^\sharp_j(h)\le
m^\sharp(j)+U^\sharp_y(j)\), respectively \(W^\sharp_j(h)>
m^\sharp(j)+L^\sharp_y(j)\), for all integers \(j\in(1000,\kappa]\), and
define \(B^\sharp_\ell\), \(C^\sharp_\ell\) and \(G^\sharp_\ell\) from them
as in Section~\ref{sec:fhk}. Let \(\mathcal T^\sharp=e^{-n-100}\mathbb
Z\cap[-2e^{-\omega},2e^{-\omega}]\), with the spacing of \(\mathcal
T_n\), and for real \(y'\) let
\[
 H^\sharp(y')=\{h\in\mathcal T^\sharp:\eps X(\tau+h)-W_\omega(h)>
 m^\sharp(n')+y'\}.
\]
As \(\omega\ge1000\), the variables \(X^\eps_p(h)\) of Lemma~\ref{lem:rm}
are defined for \(\log p>e^\omega\), and the proof of
Lemma~\ref{lem:rm}(iv) shows that \(t\mapsto W^\sharp_k(t-\tau+h)\) lies
in \(\mathcal F_{\exp(2e^{\omega+k})}\) and that the substitution sends
it to \(\sum_{e^\omega<\log p\le e^{\omega+k}}X^\eps_p(h)\). Mertens'
theorem in the form \cite[(74)]{ABR1}, whose statement and proof hold
for all real \(2\le a<b\), together with
\(\sum_{\log p>e^{\omega+a}}1/(8p^2)\le e^{-e^{\omega+a}}\) for the second
term of \(m_p\), gives an absolute \(c_0>0\) with
\begin{equation}\label{eq:mertens-shift}
 \sum_{e^{\omega+a}<\log p\le e^{\omega+b}}m_p=\frac{b-a}2
 +O\bigl(e^{-c_0e^{(\omega+a)/2}}\bigr)\qquad(0\le a<b).
\end{equation}
For \(\ell\ge-1\) consider the condition
\begin{equation}\label{eq:lcs}
 10^6(n'-n^\sharp_\ell)^{10^5}e^{\omega+n^\sharp_{\ell+1}}\le
 \tfrac1{100}e^n ,
\end{equation}
which, after division by \(e^\omega\), is \eqref{eq:lc} with \(n'\) in
place of \(n\). For \(\mathcal A\in\mathcal F_{H_{\mathcal A}}\) put
\[
 \mathcal A^*=\sup_{|v|\le2e^{-\omega}}|\mathcal A(\tau+v)|^2,\qquad
 \Phi_{\mathcal A}=(1+e^{-\omega}\log H_{\mathcal A})\,\|\mathcal A\|^2 .
\]

\begin{proposition}[Decoupling with a weight]\label{prop:shift}
For each \(\Lambda\ge20\) there are \(y_1\ge4000\), \(j_1\) and \(K\),
depending only on \(\Lambda\), with the following property. Let
\(1000\le\omega\le n\), let \(\ell\ge-1\) satisfy \eqref{eq:lcs}, let
\(k\in(n^\sharp_\ell,n^\sharp_{\ell+1}]\) be an integer with \(k\ge
n^\sharp_0-1\) and \(n'-k\ge j_1\), let \(\mathcal Q\) be a Dirichlet
polynomial of length \(N\le\exp(\frac1{100}e^n)\) supported on integers
all of whose prime factors exceed \(\exp(e^{\omega+k})\), and let
\(\mathcal A\in\mathcal F_{H_{\mathcal A}}\) involve only primes
\(p\le\exp(e^\omega)\), with \(H_{\mathcal A}\le T^{1/100}\). Then for
\(y_1\le y\le n'\) and \(L^\sharp_y(k)\le w-m^\sharp(k)\le
U^\sharp_y(k)\),
\begin{multline*}
 \mathbb E\Bigl[\mathcal A^*\sup_{|h|\le2e^{-\omega}}\bigl\{|\mathcal Q(s_h)|^2\,
 \mathbf 1\bigl(h\in B^{\sharp(k)}\cap C^{\sharp(k)},\
 W^\sharp_k(h)\in(w,w+1]\bigr)\bigr\}\Bigr]\\
 \le K\,\Phi_{\mathcal A}\,\mathbb E|\mathcal Q(\tfrac12+i\tau)|^2
 \bigl(e^{-\omega-k}\log N+(n'-k)^{800}\bigr)\,y\,
 \bigl(U^\sharp_y(k)-w+m^\sharp(k)+2\bigr)e^{-2(w-m^\sharp(k))}.
\end{multline*}
\end{proposition}

For \(\mathcal A=1\) this is the analogue of
Proposition~\ref{prop:master} for the shifted walk on the window
\(|h|\le2e^{-\omega}\). It is proved in Appendix~\ref{app:shift}.

\subsection{The iteration with a weight}
Fix \(\Lambda\) as in \eqref{eq:Lambda}. Enlarging the constants, we may
take \(y_1\), \(j_1\) and \(K\) to serve in both
Proposition~\ref{prop:master} and Proposition~\ref{prop:shift}, and
\(z_1\) as in Section~\ref{sec:fhk} with \(10^6z_1\ge j_1\). Let
\(L^\sharp\) be the largest integer \(\ell\ge1\) with \(\log_\ell n'\ge
z_1\); then \eqref{eq:lcs} holds for \(-1\le\ell\le L^\sharp-1\), as
\eqref{eq:lc} does for \(-1\le\ell\le L-1\) with \(n'\) in place of
\(n\). From now on \(n'\) is large, \(\mathcal A\) is as in
Proposition~\ref{prop:shift}, and \(y_1\le y'\le n'\); the sets
\(B^\sharp_\ell\), \(C^\sharp_\ell\) and \(G^\sharp_\ell\) are those of
the barriers \(U^\sharp_{y'}\) and \(L^\sharp_{y'}\).

For an integer \(k\in(n^\sharp_\ell,n^\sharp_{\ell+1}]\) with
\(0\le\ell<L^\sharp\) let \(d=n'-k\), \(y_k=T^{2C_2/(\Lambda d)}\),
\(\eta_0=\frac12(\ell+1)^{-2}\), \(u_p=\log p/\log y_k\), \(w=w_\eps\),
\(\Xi_0=\min(T^\sharp_1,\exp(e^{\omega+k}))\) and
\[
 \widetilde{\mathcal R}^{(k)}_0(h)=\sum_{\substack{e^{1000}\le\log p\\
 p\le\Xi_0}}\Bigl(\frac{w(u_p)-w(0)}{p^{s_h}}
 +\frac{w(2u_p)-w(0)}{2p^{2s_h}}\Bigr),
\]
and let \(\mathfrak B\) be the event that
\(|\widetilde{\mathcal R}^{(k)}_0(h)|>\eta_0\Lambda d/6\) for some such
\(k\) and some \(|h|\le2e^{-\omega}\). It does not depend on
\(\mathcal A\) or \(y'\).

\begin{proposition}\label{prop:weighted}
\(\PT(\mathfrak B)\ll e^{-2n'}\), and
\(\mathbb E\bigl[\mathcal A^*\,\mathbf 1\bigl(H^\sharp(y')\ne\varnothing,\
\mathfrak B^c\bigr)\bigr]\ll\Phi_{\mathcal A}\,y'e^{-2y'}\).
\end{proposition}

\begin{proof}
Write \(\mathbb E_{\mathcal A}[Y]=\mathbb E[\mathcal A^*Y]\). With the
shifted objects (exits at levels in \((n^\sharp_\ell,n^\sharp_{\ell+1}]\),
events \(\mathcal E^{\sharp\uparrow}_\ell\), \(\mathcal
E^{\sharp\downarrow}_\ell\)), the decomposition \eqref{eq:scheme} and the
check that Proposition~\ref{prop:shift} applies at the levels \(k'\) used
are as in Section~\ref{sec:fhk}, since they involve only levels. So
\(\mathbb E_{\mathcal A}[\mathbf 1(H^\sharp(y')\ne\varnothing,\mathfrak
B^c)]\) is at most
\[
 \mathbb E_{\mathcal A}[\mathbf 1(\exists h\in\mathcal T^\sharp\setminus
 G^\sharp_0)]+\sum_{\ell=0}^{L^\sharp-1}\Bigl(\mathbb E_{\mathcal A}
 [\mathbf 1(\mathcal E^{\sharp\uparrow}_\ell)]+\mathbb E_{\mathcal A}
 [\mathbf 1(\mathcal E^{\sharp\downarrow}_\ell\cap\mathfrak B^c)]\Bigr)
 +\mathbb E_{\mathcal A}[\mathbf 1(\exists h\in\mathcal T^\sharp\cap
 G^\sharp_{L^\sharp})].
\]
We show that the four terms are \(\Phi_{\mathcal A}\) times the bounds of
Lemmas~\ref{lem:initial}, \ref{lem:upper}, \ref{lem:lower} and
\ref{lem:final} with \(y'\), \(n'\) in place of \(y\), \(n\) and \(e^{-2y'}\) in place of \(D_n(y)\).
Indeed, for Proposition~\ref{prop:shift} the cell estimate \eqref{eq:decay-cell} is replaced by
\(e^{-2z}=e^{-2y'}e^{2(y'-z)}\), so one uses \(p_{y'}=2\) throughout.
The summation in the proof of Theorem~\ref{thm:fhk} involves only levels.

\emph{Initial step.} As in the proof of Lemma~\ref{lem:initial}, if
\(h\notin G^\sharp_0\) there are an integer \(\lceil y'/4\rceil\le k\le
n^\sharp_0\) and \(x\in\{x_k^+,x_k^-\}\) with \(|W^\sharp_k(h)|\ge x\). By
\eqref{eq:mertens-shift}, \(\sum_{e^\omega<\log p\le e^{\omega+k}}m_p\le
(k+C)/2\). With \(q=\lceil x^2/(k+C)\rceil\ll\Lambda^2k\), the function
\((W^\sharp_k)^q\) lies in \(\mathcal F_H\) with \(\log H\le
2qe^{\omega+k}\le e^n/8\), and the substitution sends it to
\((\sum_{e^\omega<\log p\le e^{\omega+k}}X^\eps_p(h))^q\). By Markov's
inequality, Lemma~\ref{lem:sup2} with \(F=\mathcal A\), \(G=(W^\sharp_k)^q\)
and \(\delta=e^{-\omega}\), Lemma~\ref{lem:trig}(a) and
Lemma~\ref{lem:rm}(iii),
\[
 \mathbb E_{\mathcal A}\Bigl[\mathbf 1\Bigl(\sup_{|h|\le2e^{-\omega}}
 |W^\sharp_k(h)|\ge x\Bigr)\Bigr]\ll\Phi_{\mathcal A}\,(1+16qe^k)\,
 q^{1/2}\frac{(2q)!}{2^qq!}\Bigl(\frac{k+C}{2x^2}\Bigr)^q
 \ll\Phi_{\mathcal A}\,q^{3/2}e^{k-x^2/(k+C)},
\]
which is \(\Phi_{\mathcal A}\) times the bound in the proof of
Lemma~\ref{lem:initial}; the rest of that proof involves only levels.

\emph{Upper barrier.} In the proof of Lemma~\ref{lem:upper} take
\(\mathcal Q=(-i\eps(\widetilde W_{\omega+k+1}-\widetilde W_{\omega+k})+1)^q\),
supported on \(1\) and on integers with prime factors in
\((\exp(e^{\omega+k}),\exp(e^{\omega+k+1})]\), of length \(N\le
\exp(2qe^{\omega+k+1})\). The variance parameter of the increment is at
most \(2\) by \eqref{eq:mertens-shift}, and as \(q\le\Lambda^2d^2\),
\(z^{2q}=\exp(2qe^{\omega+k+1})\le T^{1/100}\) for
\(z=\exp(e^{\omega+k+1})\) (this is \(2qe^{1-d}\le\frac1{100}\)), so
\(\mathbb E|\mathcal Q|^2V_1^{-2q}\ll e^{-V_1^2/10}\) as there. Also
\(\log N\le\frac1{100}e^n\) and \(e^{-\omega-k}\log N\le2e\Lambda^2d^2\le
d^{800}\). With Proposition~\ref{prop:shift} in place of
Proposition~\ref{prop:master}, the proof gives \(\mathbb E_{\mathcal
A}[\mathbf 1(\mathcal E^{\sharp\uparrow}_\ell)]\ll\Phi_{\mathcal A}\,
y'e^{-2y'}(\log_{\ell+1}n')^{-100}\).

\emph{Lower barrier.} Let \(k\in(n^\sharp_\ell,n^\sharp_{\ell+1}]\), so
\(10^6z_1\le d<n'/2\). Then \(\log y_k=2C_2e^n/(\Lambda d)\ge
4C_2e^n/(\Lambda n')\), so \(e^{2\pi}\le y_k\le T/2\); and
\(2e^{\omega+k}\le\log y_k\), that is \(e^d\ge\Lambda d/C_2\), so that
\(p^2\le y_k\) when \(\log p\le e^{\omega+k}\). Hence, for
\(h\in\mathcal T^\sharp\),
\(P_{\eps,y_k}(\tau+h)=W_{\omega+k}(h)+\mathcal D(h)+\mathcal R(h)+\mathcal
F(h)\), with \(\widetilde{\mathcal D}\), \(\widetilde{\mathcal R}\) and
\(\widetilde{\mathcal F}\) as in the proof of Lemma~\ref{lem:lower} with
\(e^{\omega+k}\) in place of \(e^k\): \(\widetilde{\mathcal D}\) over
\(\exp(e^{\omega+k})<p\le y_k\), \(\widetilde{\mathcal R}\) over
\(e^{1000}\le\log p\le e^{\omega+k}\), and \(|\mathcal F|\le K_0\). If
\(h\in H^\sharp(y')\) exits downward at \(k\), then \(W^\sharp_k(h)\le
m^\sharp(k)+y'-\Lambda d\) and \(\eps X(\tau+h)-W_\omega(h)>
m^\sharp(n')+y'\ge m^\sharp(k)+y'\), so \(\eps
X(\tau+h)-W_{\omega+k}(h)>\Lambda d\), and Lemma~\ref{lem:os} gives, as
there, \(|\widetilde{\mathcal D}(h)|>\Lambda d/4\) or
\(|\widetilde{\mathcal R}(h)|>\Lambda d/6\).

(a) With \(q=\lfloor\Lambda d/(200C_2)\rfloor\), \(\mathcal
Q=\widetilde{\mathcal D}^q\) has length at most \(y_k^q\le T^{1/100}\),
its prime factors exceed \(\exp(e^{\omega+k})\ge\exp(e^{\omega+k'})\),
\(k'=k-1\), and \(e^{-\omega-k'}\log y_k^q=2C_2qe^{d+1}/(\Lambda d)\le
e^{d+1}/100\). In Lemma~\ref{lem:moments}, \(V\le
C_w^2\sum_{\exp(e^{\omega+k})<p\le y_k}p^{-1}\le C_w^2(d+1)\) by
\cite[(74)]{ABR1}, since \(\log\log y_k<n=\omega+k+d\), and \(V'\le
C_w^2e^{-e^{\omega+k}}\). These are the inputs of part (a) of the proof
of Lemma~\ref{lem:lower}; with Proposition~\ref{prop:shift} at level
\(k'\) it gives \(\ll\Phi_{\mathcal A}\,y'e^{-2y'}e^{-2\Lambda d}\).

(b) Split \(\widetilde{\mathcal R}=\sum_{i=0}^\ell\widetilde{\mathcal
R}_i\), with \(\widetilde{\mathcal R}_0=\widetilde{\mathcal R}^{(k)}_0\)
and \(\widetilde{\mathcal R}_i\) over \(T^\sharp_i<p\le\Xi_i:=
\min(T^\sharp_{i+1},\exp(e^{\omega+k}))\) for \(1\le i\le\ell\). With
\(x_i=n-\log\log\Xi_i\) we have \(x_i\ge n'-n^\sharp_{i+1}\), and
\(u_p\le\log\Xi_i/\log y_k=\Lambda de^{-x_i}/(2C_2)\) for \(p\le\Xi_i\);
so \eqref{eq:Ri} holds as there, with \(q_i=\lfloor e^{x_i}/200\rfloor\)
and \(\Xi_i^{2q_i}\le\exp(\frac1{100}e^n)\). On \(\mathfrak B^c\),
\(|\widetilde{\mathcal R}|>\Lambda d/6\) forces
\(|\widetilde{\mathcal R}_i|>\eta_i\Lambda d/6\) for some \(1\le
i\le\ell\). For such \(i\), \(\widetilde{\mathcal R}_i^{q_i}\) is
supported on integers with prime factors exceeding \(T^\sharp_i\ge
\exp(e^{\omega+\kappa_i})\), \(\kappa_i=\lfloor n^\sharp_i\rfloor\), and
\(h\in G^\sharp_\ell\subset B^{\sharp(\kappa_i)}\cap
C^{\sharp(\kappa_i)}\); Proposition~\ref{prop:shift} at level
\(\kappa_i\), with \(e^{-\omega-\kappa_i}\log N\le e^{n'-\kappa_i}/100\),
gives \(\Phi_{\mathcal A}\) times the bound of the proof of
Lemma~\ref{lem:lower} for this \(i\). The rest of that proof involves
only levels, and gives \(\mathbb E_{\mathcal A}[\mathbf 1(\mathcal
E^{\sharp\downarrow}_\ell\cap\mathfrak B^c)]\ll\Phi_{\mathcal A}\,
y'e^{-2y'}(\log_\ell n')^{-1}\).

\emph{The event \(\mathfrak B\).} For each \(k\), \((\widetilde{\mathcal
R}^{(k)}_0)^{q_0}\) has length at most \(\Xi_0^{2q_0}\le
\exp(\frac1{100}e^n)\), so Lemma~\ref{lem:sup2} with \(G=1\) and
\(\delta=e^{-\omega}\), and Lemma~\ref{lem:trig}(a), give
\(\mathbb E\sup_{|h|\le2e^{-\omega}}|\widetilde{\mathcal
R}^{(k)}_0(h)|^{2q_0}\ll e^{n'}\,\mathbb E|\widetilde{\mathcal
R}^{(k)}_0|^{2q_0}\). As \(x_0\ge n'-n^\sharp_1=10^6\log n'\) and
\(M_0\le Cn'^4\le e^{x_0/2}\) (as \(\ell+1\le L^\sharp+1\le n'\)),
\eqref{eq:Ri} gives probability \(\ll e^{n'-q_0x_0/2}\le e^{-3n'}\) for
each \(k\). There are at most \(n'\) values of \(k\), so
\(\PT(\mathfrak B)\ll n'e^{-3n'}\le e^{-2n'}\).

\emph{Final step.} Let \(\kappa=\lfloor n^\sharp_{L^\sharp}\rfloor\).
Proposition~\ref{prop:shift} with \(\mathcal Q=1\) at level \(\kappa\),
summed over the cells, gives \(\mathbb E_{\mathcal A}[\mathbf 1(\exists
h\in\mathcal T^\sharp\cap G^\sharp_{L^\sharp})]\ll\Phi_{\mathcal A}
(n'-\kappa)^{801}y'e^{-2y'+2\Lambda(n'-\kappa)}\ll\Phi_{\mathcal A}\,
y'e^{-2y'}\), as \(n'-\kappa\) is bounded.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:meso}}
Write \(s_0=\frac12+i\tau\). Expanding the logarithms,
\[
 \eps\Pi_\omega(\tau)=-W_\omega(0)
 -\eps\Ima\sum_{\substack{\log p<e^{1000}\\ p\le\exp(e^\omega)}}
 \Bigl(\frac1{p^{s_0}}+\frac1{2p^{2s_0}}\Bigr)
 -\eps\Ima\sum_{p\le\exp(e^\omega)}\sum_{m\ge3}\frac1{m\,p^{ms_0}},
\]
with \(W_\omega=0\) if \(\omega<1000\). The second sum is at most \(K_0\)
in modulus, as \(C_w\ge1\), and the third at most
\(\frac13\sum_pp^{-3/2}(1-p^{-1/2})^{-1}<1\). Hence
\(\eps\Pi_\omega(\tau)\le-W_\omega(0)+K_0+1\).

If \(\omega<1000\), then \(W_\omega=0\), and
\(n'-\frac34\log n'\ge n-\frac34\log n-1000\) as \(1\le n'\le n\); so the
event of Theorem~\ref{thm:meso} is contained in the event of
Theorem~\ref{thm:main}(a) with \(y-1001-K_0\) in place of \(y\), and the
claim follows from Theorem~\ref{thm:main}(a) if \(y\ge1002+K_0\) and is
trivial otherwise. Let \(\omega\ge1000\). If \(n'<n_*\), for a suitable
absolute \(n_*\), then \(y<n_*\) and the claim is trivial; so let \(n'\)
be large.

By Lemma~\ref{lem:mono}, as in the proof of Lemma~\ref{lem:reduce} (cells
of length \(e^{-n-100}\) with endpoints in \(\mathcal T^\sharp\)), the
supremum of \(\eps X(\tau+h)\) over \(|h|\le e^{-\omega}\) is at most
\(\max_{h\in\mathcal T^\sharp}\eps X(\tau+h)+e^{-100}\). Hence, with
\(u=y-K_0-2\), the event of Theorem~\ref{thm:meso} implies that some
\(h\in\mathcal T^\sharp\) has \(\eps X(\tau+h)-W_\omega(0)>
m^\sharp(n')+u\). We may assume \(u\ge y_1+5\).

Let \(M\) be as in \eqref{eq:Mbound} and \(J=\lfloor u-y_1\rfloor\ge5\).
If \(h\in\mathcal T^\sharp\) has \(\eps X(\tau+h)-W_\omega(0)>
m^\sharp(n')+u\) and \(j-1\le M<j\), then \(h\in H^\sharp(u-j)\). So the
probability in Theorem~\ref{thm:meso} is at most
\[
 \PT(\mathfrak B)+\sum_{j=1}^J\PT\bigl(M\ge j-1,\
 H^\sharp(u-j)\ne\varnothing,\ \mathfrak B^c\bigr)+\PT(M\ge J).
\]
By Proposition~\ref{prop:weighted}, \(\PT(\mathfrak B)\ll e^{-2n'}\le
e^{-2y}\). By Lemma~\ref{lem:small} with \(j=J+1\le n'+2\),
\(\PT(M\ge J)\ll e^{-J^2/8}\ll e^{-2u}\), since \(J\ge u-y_1-1\). For
\(j\le4\) we drop the condition on \(M\) and apply
Proposition~\ref{prop:weighted} with \(\mathcal A=1\) and
\(y'=u-j\in[y_1,n']\); the term is \(\ll ue^{-2u}\). For \(5\le j\le J\),
Lemma~\ref{lem:small} gives \(\mathbf 1(M\ge j-1)\le\mathcal A_j^*\),
and \(\mathcal A_j\) is admissible in Proposition~\ref{prop:shift}, as
\(\log H_j\le2qe^\omega\le\frac1{100}e^n\) for \(q\le n'^2/16\); so by
Proposition~\ref{prop:weighted} and Lemma~\ref{lem:small} the term is
at most
\[
 \mathbb E\bigl[\mathcal A_j^*\,\mathbf 1\bigl(H^\sharp(u-j)\ne\varnothing,\
 \mathfrak B^c\bigr)\bigr]\ll\Phi_{\mathcal A_j}(u-j)e^{-2(u-j)}
 \ll ue^{-2u}e^{2j-(j-1)^2/8}.
\]
Summing over \(j\), the probability is \(\ll ue^{-2u}+e^{-2y}\ll
ye^{-2y}\). \qed

\section{Tightness}\label{sec:tight}

Theorem~\ref{thm:main}(a) bounds the upper tail of the centred supremum. In this section we bound its lower tail,
following the proof of the lower bound for \(\log|\zeta|\) by Arguin, Bourgade and Radziwi\l\l{} \cite{ABR2}.

\begin{theorem}\label{thm:tight}
There is an absolute constant \(C\) such that for \(T\ge16\), \(0\le y\le n^{1/10}\) and either sign \(\eps\),
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)<n-\tfrac34\log n-y\Bigr)\le C\,(1+y)^{-3}.
\]
\end{theorem}

\begin{corollary}\label{cor:tight}
For either sign, the family of random variables \(\sup_{|h|\le1}\eps X(\tau+h)-(n-\frac34\log n)\), \(T\ge16\),
is tight.
\end{corollary}

\begin{proof}
Given \(\delta>0\), Theorem~\ref{thm:main}(a) and Theorem~\ref{thm:tight} give \(M\) and \(T_1\) such that the probability
that the variable lies outside \([-M,M]\) is at most \(\delta\) for \(T\ge T_1\). For \(16\le T\le T_1\) the
variable is bounded by a constant depending on \(T_1\), since \(|X(t)|\ll\log t\) \cite[Theorem~9.4]{Titchmarsh}.
\end{proof}

This is the analogue for the argument of \cite[Corollary~1]{ABR2}. In the random-matrix model the corresponding
statement for the imaginary part of the logarithm of the characteristic polynomial is part of \cite{CMN18}.

\subsection{Notation and outline}

In this section and in Appendix~\ref{app:two}, \(\eps\in\{-1,1\}\) is fixed, and we use the notation of \cite[\S2]{ABR2} with
the real part replaced by \(\eps\) times the imaginary part. For \(y\ge1000\) put
\[
 n_0=\lfloor y\rfloor,\qquad n_{\mathcal L}=\lfloor n\rfloor-n_0,\qquad z=\exp\bigl(e^{n_{\mathcal L}}\bigr).
\]
With \(s_h=\frac12+i\tau+ih\) for real \(h\), let
\[
 S_k(h)=\eps\Ima\sum_{n_0<\log\log p\le k}\Bigl(\frac1{p^{s_h}}+\frac1{2p^{2s_h}}\Bigr),\qquad
 P_{n_0}(h)=\eps\Ima\sum_{\log\log p\le n_0}\Bigl(\frac1{p^{s_h}}+\frac1{2p^{2s_h}}\Bigr),
\]
for integers \(n_0\le k\le n_{\mathcal L}\); \(S_k(h)\), always with a subscript, is unrelated to the function
\(S(t)\) of Section~1. Since \(\eps\Ima w=\Re(-i\eps w)\), \(S_k\) and \(P_{n_0}\) are the sums of
\cite[(3) and (55)]{ABR2} with every coefficient multiplied by \(-i\eps\). The slope \(\alpha\), the barriers
\(L_k\), \(U_k\) and the sets \(G_0\subset[-\frac12,\frac12]\) and \(G_\ell\) are defined by \cite[(4)--(7)]{ABR2}
with this \(S_k\), the condition in \(G_\ell\) being imposed for \(n_0<k\le\ell\) (so \(G_{n_0}=G_0\)); there, and in Appendix~\ref{app:two}, \(n\) stands for \(\lfloor\log\log T\rfloor\), so in this
section these definitions are used with \(\lfloor n\rfloor\) in place of \(n\). By Lemma~\ref{lem:rm}(iv), under \(p^{-i\tau}\mapsto Z_p\) the increments of \(S_k\) become
sums of the independent variables \(X^\eps_p(h)\) of Lemma~\ref{lem:rm}, whose variances and covariances are those
of the real parts (Lemma~\ref{lem:C-cov}). The comparison Gaussian walk is therefore
\(\mathcal G_k(h)=\sum_{n_0<j\le k}\mathcal N_j(h)\), with the variances \(\mathfrak s_j^2\) and covariances \(\rho_j\)
of \cite[(10), (11)]{ABR2}. The sum in \cite[(9)]{ABR2} is printed from \(j=n_0\), but the proofs there use
\(n_0<j\le k\). For pairs \(h\ne h'\) with \(|h-h'|\le e^{-n_0}\), Appendix~\ref{app:two} compares instead with a
slightly perturbed walk (Lemma~\ref{lem:C-cells}). Put \(\nu=\lfloor n\rfloor\) and \(N=n_{\mathcal L}-n_0\). For
\(y\le n^{1/10}\) we have \(n_0^{10}\le\nu\), so the standing assumptions of Appendix~\ref{app:two} hold when \(y\)
is large; we use its notation \(\eta=2n_0^{-3}\), \(p_\ell(a)\), \(p(a)\) and \(B_N=e^{-N}y^2e^{20y}\), where
\(\mathcal G\) is the walk with independent steps \(\mathcal N(0,\mathfrak s_j^2)\), \(n_0<j\le n_{\mathcal L}\).

As in \cite[\S2]{ABR2}, Theorem~\ref{thm:tight} follows from two propositions: with probability
\(1-O(e^{-y})\), the existence of a point of \(G_{n_{\mathcal L}}\) forces
\(\sup_{|h|\le1}\eps X(\tau+h)\ge n-\frac34\log n-100y-C\) (Proposition~\ref{prop:T-local}), and such a point
exists with probability \(1-O(y^{-3})\) (Proposition~\ref{prop:T-exists}). The first is proved in
\S\S\ref{sec:T-analytic}--\ref{sec:T-local}. Its main new ingredient is an identity for the smoothed argument
(Lemma~\ref{lem:T-identity}), which takes the place of \cite[Lemma~5]{ABR2}. The second is the second-moment
argument of \cite{ABR2}, with the comparison estimates and the bounds for the band probability of
Appendix~\ref{app:two}.

\subsection{An identity for the argument}\label{sec:T-analytic}

\begin{lemma}\label{lem:T-f}
There is a smooth function \(f\colon\mathbb R\to[0,\infty)\) with \(\int f=1\), whose Fourier transform
\(\widehat f(\xi)=\int f(x)e^{-2\pi ix\xi}\,dx\) is smooth and supported in \([-\frac1{2\pi},\frac1{2\pi}]\),
such that \(f(x)\ll e^{-2\sqrt{|x|}}\). It extends to an entire function with
\(|f(w)|\le C_A(1+|w|)^{-A}e^{|\Ima w|}\) for every \(A\ge0\) and complex \(w\).
\end{lemma}

\begin{proof}
Let \(a_j=j^{-3/2}/(6\pi)\) and \(\varphi(x)=\prod_{j\ge1}\bigl(\sin(\pi a_jx)/(\pi a_jx)\bigr)^2\), with
\(\varphi(0)=1\). Each factor lies in \([0,1]\), and \(\sum_ja_j^2<\infty\), so the product converges locally
uniformly; \(\varphi\) is continuous, and the partial products \(\varphi_N\) tend to \(\varphi\) in \(L^1\), being
dominated by the first factor. The transform of \((\sin(\pi ax)/(\pi ax))^2\) is
\(\max(0,1-|\xi|/a)/a\ge0\), supported in \([-a,a]\). Hence \(\widehat\varphi_N\ge0\) is supported in
\([-\sum_ja_j,\sum_ja_j]\), and so is its uniform limit \(\widehat\varphi\); here
\(\sum_ja_j=\zeta(\frac32)/(6\pi)<\frac1{2\pi}\). If \(j\le(a_1|x|)^{2/3}\), then \(\pi a_j|x|\ge\pi\) and the \(j\)th
factor is at most \(\pi^{-2}\). So \(\varphi(x)\le\pi^{-2\lfloor(a_1|x|)^{2/3}\rfloor}\ll e^{-2\sqrt{|x|}}\). Put
\(f=\varphi/\int\varphi\). Since \(f\) decays faster than any power, \(\widehat f\) is smooth, and all its
derivatives vanish at \(\pm\frac1{2\pi}\). The integral \(f(w)=\int\widehat f(\xi)e^{2\pi iw\xi}\,d\xi\) defines the
extension. As \(|e^{2\pi iw\xi}|\le e^{|\Ima w|}\) for \(|\xi|\le\frac1{2\pi}\), integrating by parts \(A\) times gives
\(|f(w)|\le\|\widehat f^{(A)}\|_1(2\pi|w|)^{-A}e^{|\Ima w|}\) for integers \(A\). Together with
\(|f(w)|\le\|\widehat f\|_1e^{|\Ima w|}\), this gives the bound for all \(A\ge0\).
\end{proof}

For real \(\omega\ge0\) and \(z=\exp(e^\omega)\) let
\[
 \Pi_\omega(t)=\sum_{p\le z}\Ima\log\bigl(1-p^{-1/2-it}\bigr)=-\Ima\sum_{p\le z}\sum_{k\ge1}\frac1{k\,p^{k(1/2+it)}} ,
\]
with principal logarithms; for \(0\le\omega\le n\) this is the function of Section~1. In Section~\ref{sec:T-analytic}, \(z=\exp(e^\omega)\) for the \(\omega\) at hand (in the remark at its end, \(z\) is
that of \cite[Lemma~5]{ABR2}); in the rest of this section \(z\) is as above, Lemma~\ref{lem:T-point} is applied with
\(\omega=n_{\mathcal L}\), and \eqref{eq:T-argbound} is used once with \(\omega=0\).

\begin{lemma}\label{lem:T-identity}
Let \(f\) be as in Lemma~\ref{lem:T-f}. There is an absolute constant \(C\) such that for real \(\omega\ge0\),
\(z=\exp(e^\omega)\) and real \(v_0\) with \(|v_0|\ge2\),
\[
 \Bigl|\int_{\mathbb R}\bigl(X(v_0+x)+\Pi_\omega(v_0+x)\bigr)\,f(x\log z)\,\log z\,dx\Bigr|\le C\,z^{1/2}v_0^{-2}.
\]
\end{lemma}

The integrand is defined for every \(x\ne-v_0\) (at ordinates by the convention of Section~1); at \(x=-v_0\) the
half-line of Section~1 passes through the pole of \(\zeta\), and this single point does not affect the integral.

\begin{proof}
Let \(\Omega=\{\Re s>\frac12\}\setminus(\frac12,1]\), a simply connected domain. By the Riemann hypothesis,
\(\zeta(s)\prod_{p\le z}(1-p^{-s})\) is analytic and nonvanishing on \(\Omega\); let \(F\) be its logarithm on
\(\Omega\) that is real on \((1,\infty)\). For \(\Re s>1\),
\begin{equation}\label{eq:T-F}
 F(s)=\sum_{p>z}\sum_{k\ge1}\frac1{k\,p^{ks}},
\end{equation}
and for \(t\ne0\) and \(\sigma>\frac12\), \(\Ima F(\sigma+it)=\arg\zeta(\sigma+it)+\sum_{p\le z}\Ima\log(1-p^{-\sigma-it})\),
where \(\arg\zeta(\sigma+it)\) is obtained by continuous variation along the horizontal half-line from
\(+\infty+it\), which lies in \(\Omega\), and the logarithms are principal. If \(t\) is not the ordinate of a zero,
\(\zeta\) does not vanish on the closed half-line \([\frac12,\infty)+it\), so
\(\Ima F(\sigma+it)\to X(t)+\Pi_\omega(t)\) as \(\sigma\to\frac12^+\). Moreover
\begin{equation}\label{eq:T-argbound}
 |\Ima F(\sigma+it)|\le C\log(|t|+3)+\sum_{p\le z}2p^{-1/2}\qquad(\sigma>\tfrac12,\ t\ne0).
\end{equation}
Indeed \(|\Ima\log(1-p^{-s})|\le\arcsin(p^{-\sigma})\le2p^{-1/2}\). By conjugation we may take \(t>0\). For \(t\ge2\) off the zero ordinates,
\cite[(9.4.1)]{Titchmarsh} with \(f=\zeta\), \(\alpha=0\) and \(\beta=\frac12\) gives
\(|\arg\zeta(\sigma+it)|\ll\log t\) uniformly for \(\sigma\ge\frac12\), since
\(\Re\zeta(2+it)\ge2-\zeta(2)>0\) and \(\zeta\) has polynomial growth in the strip.
For each \(\sigma>\frac12\) the bound extends to the ordinates by continuity. For \(0<|t|\le2\),
\(\arg\zeta(\sigma+it)=\arg((s-1)\zeta(s))-\arg(s-1)\) is bounded, because \((s-1)\zeta(s)\) has no zeros on
\(\{\frac12\le\Re s\le3,\ |\Ima s|\le2\}\). By the Riemann hypothesis only \(\Re s=\frac12\) needs checking, and there
the Euler--Maclaurin formula \(\zeta(s)=\frac{s+1}{2(s-1)}+\frac s{12}-\frac{s(s+1)}2\int_1^\infty
B_2(\{x\})x^{-s-2}\,dx\), with \(|B_2(\{x\})|\le\frac16\), gives
\(|\zeta(s)-\frac{s+1}{2(s-1)}|\le\frac{|s|}{12}+\frac{|s(s+1)|}{18}<0.46<\frac12\le|\frac{s+1}{2(s-1)}|\).

Fix \(\sigma_0\in(\frac12,1)\) and put, for complex \(s\),
\(g(s)=f\bigl((-i(s-\sigma_0)-v_0)\log z\bigr)\log z\), so that \(g(\sigma_0+i(v_0+x))=f(x\log z)\log z\). For
\(\sigma_0\le\Re s\le2\) the argument \(w\) of \(f\) has \(|\Ima w|\le\frac32\log z\) and
\(|w|\ge|\Ima s-v_0|\log z\), so by Lemma~\ref{lem:T-f}, \(|g(s)|\le C_Az^{3/2}\log z\,(1+|\Ima s-v_0|\log z)^{-A}\).
Apply Cauchy's theorem to \(Fg\) on the rectangle \(\sigma_0\le\Re s\le2\), \(|\Ima s|\le U\), cut along
\([\sigma_0,1]\), with a small circle around \(s=1\). For
\(\sigma_0\le\Re s\le2\) and \(|\Ima s|\ge3\) we have \(F(s)\ll_{\sigma_0,z}\log|\Ima s|\). Indeed, the disc of radius
\(r=\frac12(\sigma_0-\frac12)\) about \(s\) lies in \(\Omega\), and on it \(|\Ima F|\ll_z\log|\Ima s|\) by
\eqref{eq:T-argbound}; the gradient estimate for the harmonic function \(\Ima F\) and the Cauchy--Riemann equations
give \(|F'(s)|=|\nabla\Ima F(s)|\le\frac2r\sup|\Ima F|\), the supremum over the disc; and
\(|F(2+i\Ima s)|\le\sum_{m\ge2}m^{-2}<1\) by \eqref{eq:T-F}, so integrating \(F'\) along the horizontal segment from
\(2+i\Ima s\) to \(s\) gives the bound. As \(z\), \(v_0\) and \(\sigma_0\) are fixed, the horizontal sides contribute
\(o(1)\) as \(U\to\infty\); the circle contributes \(o(1)\) as its radius tends to \(0\), since
\(F(s)=-\log(s-1)+O_z(1)\) near \(1\). The jump of \(F\) across \((\frac12,1)\) is \(\pm2\pi i\) (\(\zeta\) is negative there and has a simple
pole at \(1\)), and on \([\sigma_0,1]\) the argument \(w\) of \(f\) has \(|\Ima w|\le\frac12\log z\) and
\(|w|\ge|v_0|\log z\). Hence
\[
 \int_{(\sigma_0)}F(s)g(s)\,ds=\int_{(2)}F(s)g(s)\,ds+O\bigl(z^{1/2}v_0^{-2}\bigr),
\]
the lines being traversed upwards. On \(\Re s=2\) the series \eqref{eq:T-F} converges absolutely and uniformly, and
\(g\) is integrable, so
\(\int_{(2)}Fg\,ds=\sum_{p>z}\sum_kk^{-1}\int_{(2)}p^{-ks}g(s)\,ds\). For \(m=p^k\), \(m^{-s}g(s)\) is entire and
decays rapidly in the strip, so the line of integration can be moved back to \(\Re s=\sigma_0\):
\[
 \int_{(2)}m^{-s}g(s)\,ds=i\,m^{-\sigma_0-iv_0}\int_{\mathbb R}e^{-ix\log m}f(x\log z)\log z\,dx
 =i\,m^{-\sigma_0-iv_0}\,\widehat f\Bigl(\frac{\log m}{2\pi\log z}\Bigr)=0,
\]
because \(m>z\). Since \(ds=i\,dx\) on \(\Re s=\sigma_0\), this gives
\(\int_{\mathbb R}F(\sigma_0+i(v_0+x))f(x\log z)\log z\,dx=O(z^{1/2}v_0^{-2})\), with an absolute implied constant. Since
\(f\) is real, taking imaginary parts gives
\[
 \Bigl|\int_{\mathbb R}\Ima F(\sigma_0+i(v_0+x))\,f(x\log z)\log z\,dx\Bigr|\le Cz^{1/2}v_0^{-2}
\]
for every \(\sigma_0\in(\frac12,1)\). Let \(\sigma_0\to\frac12^+\). The integrand converges for almost every \(x\),
and by \eqref{eq:T-argbound} it is dominated by
\(\bigl(C\log(|v_0+x|+3)+2\sum_{p\le z}p^{-1/2}\bigr)f(x\log z)\log z\), which is integrable. Dominated convergence
gives the claim.
\end{proof}

\begin{lemma}\label{lem:T-point}
There are absolute constants \(C_4,C_5\) such that the following holds for real \(\omega\ge0\),
\(z=\exp(e^\omega)\), real \(v_0\) with \(|v_0|\ge C_5z^{1/4}\), and either sign: the set of real \(u\) with
\[
 \eps X(v_0+u)\ge-\eps\Pi_\omega(v_0+u)+\sqrt{|u|\log z}-C_4
\]
has positive measure.
\end{lemma}

\begin{proof}
Let \(C_4=2+\int\sqrt{|v|}f(v)\,dv\) and choose \(C_5\) so that the right-hand side of Lemma~\ref{lem:T-identity} is
at most \(1\). If the inequality failed for almost every \(u\), then, as \(f\ge0\) and \(\int f=1\),
\begin{align*}
 \eps\int_{\mathbb R}(X+\Pi_\omega)(v_0+u)f(u\log z)\log z\,du
 &\le\int_{\mathbb R}\bigl(\sqrt{|u|\log z}-C_4\bigr)f(u\log z)\log z\,du\\
 &=\int_{\mathbb R}\sqrt{|v|}f(v)\,dv-C_4=-2,
\end{align*}
contradicting Lemma~\ref{lem:T-identity}.
\end{proof}

\begin{remark}
\cite[Lemma~5]{ABR2} smooths the product \(\zeta(s)\prod_{p\le z}(1-p^{-s})\) itself. Its smoothed value is
\(1+O(T^{-1})\), and taking absolute values gives a point at which \(\log|\zeta|\) is large. A value of the product
determines the argument only modulo \(2\pi\), and the logarithm of a smoothed value carries no information on the
mean of the continuously varied argument. Lemma~\ref{lem:T-identity} instead fixes the branch of the logarithm
before smoothing, which is possible under the Riemann hypothesis. Its main term is \(0\), and its error term comes
from the slit. Since the estimate is two-sided, Lemma~\ref{lem:T-point} needs no positive lower bound for the
modulus of a smoothed product.
\end{remark}

\subsection{Large shifts}

\begin{lemma}\label{lem:T-easy}
For \(1000\le y\le n^{1/10}\) and \(T\) large,
\begin{align}
 &\PT\Bigl(\sup_{|h|\le(\log T)^2}|X(\tau+h)|\le3n\Bigr)=1-O(e^{-n}),\label{eq:T-e1}\\
 &\PT\Bigl(\forall m\in\mathbb Z_{\ge1}:\ \sup_{|u|\le2^m}|S_{n_{\mathcal L}}(u)|\le2^{m/100}e^{n_{\mathcal L}/100}\Bigr)
 =1-O(e^{-n}),\label{eq:T-e2}\\
 &\PT\Bigl(\forall m\in\mathbb Z_{\ge1}:\ \sup_{|u|\le2^m}|P_{n_0}(u)|\le2^{m/100}\cdot10y\Bigr)=1-O(e^{-y}).\label{eq:T-e3}
\end{align}
\end{lemma}

\begin{proof}
\eqref{eq:T-e1}: apply Theorem~\ref{thm:growing} with \(\gamma=2\), \(K=1\) and \(y=n\), for both signs; as
\(\kappa=\sqrt3\) and \(\sqrt3+1<3\), the probability of the complement is
\(\ll e^{-(2\sqrt3+1)n+\log n}\ll e^{-n}\).

For \eqref{eq:T-e2} and \eqref{eq:T-e3} we use that the proof of Lemma~\ref{lem:trig}(b) applies with \(\tau+a\) in
place of \(\tau\), for every real \(a\), since Lemma~\ref{lem:trig}(a) holds for every \(t_0\): for
\(F\in\mathcal F_H\),
\begin{equation}\label{eq:T-sup}
 \mathbb E\sup_{|u|\le2^m}|F(\tau+u)|^2\le\sum_{\substack{a\in4\mathbb Z\\|a|\le2^m+2}}
 \mathbb E\sup_{|h|\le2}|F(\tau+a+h)|^2\ll2^m(1+\log H)(1+H^2/T)\,\|F\|^2 .
\end{equation}
\eqref{eq:T-e2}: as a function of \(\tau\), \(S_{n_{\mathcal L}}\) lies in
\(\mathcal F_{\exp(2e^{n_{\mathcal L}})}\), and under the substitution \(p^{-i\tau}\mapsto Z_p\) it becomes \(\sum_{n_0<\log\log p\le n_{\mathcal L}}X^\eps_p(0)\), as in
Lemma~\ref{lem:rm}(iv) (all these primes have \(\log p>e^{1000}\)). Apply \eqref{eq:T-sup} to \(F=S_{n_{\mathcal L}}^{200}\),
with \(H=\exp(400e^{n_{\mathcal L}})\le T^{1/4}\), and Lemma~\ref{lem:rm}(iii) with \(q=200\) and \(s^2\le n\):
\[
 \mathbb E\sup_{|u|\le2^m}|S_{n_{\mathcal L}}(u)|^{400}\ll2^me^{n_{\mathcal L}}n^{200}.
\]
By Chebyshev's inequality the complement has probability
\[
 \ll\sum_{m\ge1}\frac{2^me^{n_{\mathcal L}}n^{200}}{2^{4m}e^{4n_{\mathcal L}}}\ll e^{-3n_{\mathcal L}}n^{200}\ll e^{-n},
\]
as \(n_{\mathcal L}\ge n-n^{1/10}-1\).

\eqref{eq:T-e3}: here all primes \(p\le\exp(e^{n_0})\) occur. The variables
\(X_p=\eps(\sin\theta_p/\sqrt p+\sin(2\theta_p)/(2p))\), \(\theta_p\) independent and uniform, are symmetric with
\(|X_p|\le b_p=p^{-1/2}+(2p)^{-1}\), so \(\mathbb E\cosh(\lambda X_p)\le\cosh(\lambda b_p)\le e^{\lambda^2b_p^2/2}\).
With \(B^2=\sum_{\log\log p\le n_0}b_p^2\le1.84\sum_{\log\log p\le n_0}p^{-1}\le1.84(y+1)\) (for \(w\ge4\),
partial summation from \(4\) with \(\sum_{p\le t}(\log p)/p<\log t\) \cite[(3.24)]{RS62} gives
\(\sum_{p\le w}p^{-1}<\log\log w+1-\log\log4+\sum_{p\le3}(1-\frac{\log p}{\log4})p^{-1}<\log\log w+0.993\)) and
\(x^{2v}\le(2v)!\lambda^{-2v}\cosh(\lambda x)\), \(\lambda^2=2v/B^2\), we get
\[
 \mathbb E\Bigl(\sum_pX_p\Bigr)^{2v}\le(2v)!\,(eB^2/2v)^v\le e\sqrt{2v}\,(2vB^2/e)^v .
\]
Take \(v=\lfloor y\rfloor\) and
\(F=P_{n_0}^v\in\mathcal F_H\), \(H=\exp(2ve^{n_0})\le T^{1/4}\). By \eqref{eq:T-sup} and Chebyshev's inequality the
complement has probability at most a constant times
\[
 \sum_{m\ge1}\bigl(2^{m/100}10y\bigr)^{-2v}\,2^m\,ye^y\,\sqrt y\,\bigl(1.36\,y(y+1)\bigr)^v
 \ll y^{3/2}e^y\Bigl(\frac{1.36(y+1)}{100y}\Bigr)^{v}\sum_{m\ge1}2^{m(1-v/50)}\ll e^{-3y},
\]
since \(v\ge y-1\ge999\) and \(e\cdot0.0137^{\,(y-1)/y}<e^{-3}\).
\end{proof}

\subsection{From the walk to the argument}\label{sec:T-local}

\begin{proposition}\label{prop:T-max}
There is an absolute constant \(C_6\) such that for \(1000\le y\le n^{1/10}\) and \(T\) large,
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)\ge\max_{h\in G_0}\min_{|u|\le1}\bigl(S_{n_{\mathcal L}}(h+u)
 +\sqrt{|u|e^{n_{\mathcal L}}}\bigr)-C_6-20y\Bigr)=1-O(e^{-y}).
\]
\end{proposition}

\begin{proof}
Let \(\tau\) lie in the intersection \(E\) of the three events of Lemma~\ref{lem:T-easy}, which has probability
\(1-O(e^{-y})\), and let \(h\in G_0\). Since \(z=\exp(e^{n_{\mathcal L}})\le T^{1/100}\) and \(|\tau+h|\ge T-1\),
Lemma~\ref{lem:T-point} applies with \(\omega=n_{\mathcal L}\) and \(v_0=\tau+h\); choose \(u\) in the set it
provides with \(\tau+h+u\ne0\) and not the ordinate of a zero. As \(p\le z\) if and only if
\(\log\log p\le n_{\mathcal L}\),
\[
 -\eps\Pi_{n_{\mathcal L}}(\tau+h+u)=S_{n_{\mathcal L}}(h+u)+P_{n_0}(h+u)+R,\qquad
 |R|\le\sum_p\sum_{k\ge3}\frac1{k\,p^{k/2}}=:C_R,
\]
so that
\begin{equation}\label{eq:T-opoi}
 \eps X(\tau+h+u)-S_{n_{\mathcal L}}(h+u)-P_{n_0}(h+u)-\sqrt{|u|e^{n_{\mathcal L}}}\ge-C_4-C_R .
\end{equation}
Suppose \(|u|>\frac14\), and let \(m\ge1\) be least with \(|u|+\frac12\le2^m\); then \(2^m\le4|u|+2\le12|u|\). On
\(E\), \(|S_{n_{\mathcal L}}(h+u)|+|P_{n_0}(h+u)|\le(12|u|)^{1/100}(e^{n_{\mathcal L}/100}+10y)\). If
\(|h+u|\le(\log T)^2\), \eqref{eq:T-e1} gives \(\eps X(\tau+h+u)\le3n\); otherwise \(|u|\ge e^{2n}/2\) and
\(|X(\tau+h+u)|\le C\log(3T+|u|)\le C(2e^n+\log(|u|+3))\), by \eqref{eq:T-argbound} with \(\omega=0\) and
\(|\Pi_0|\le-\log(1-2^{-1/2})\). In both cases the left-hand
side of \eqref{eq:T-opoi} is at most
\[
 \max\bigl(3n,\;C(2e^n+\log(|u|+3))\mathbf 1_{|u|\ge e^{2n}/2}\bigr)
 +(12|u|)^{1/100}\bigl(e^{n_{\mathcal L}/100}+10y\bigr)-\sqrt{|u|}\,e^{n_{\mathcal L}/2},
\]
which is less than \(-C_4-C_R\) for \(T\) large, because \(\sqrt{|u|}e^{n_{\mathcal L}/2}\) exceeds each of the other
terms by a factor tending to infinity, uniformly in \(|u|>\frac14\): note \(e^{n_{\mathcal L}/2}\ge e^{n/2-n^{1/10}-1}\),
and \(\sqrt{|u|}e^{n_{\mathcal L}/2}\ge e^ne^{n_{\mathcal L}/2}/2\) when \(|u|\ge e^{2n}/2\). Hence \(|u|\le\frac14\).
Then \(|h+u|\le\frac34\), so \(|P_{n_0}(h+u)|\le2^{1/100}\cdot10y\le20y\) on \(E\), and \eqref{eq:T-opoi} gives
\[
 \sup_{|v|\le1}\eps X(\tau+v)\ge\eps X(\tau+h+u)\ge\min_{|u'|\le1}\bigl(S_{n_{\mathcal L}}(h+u')
 +\sqrt{|u'|e^{n_{\mathcal L}}}\bigr)-C_4-C_R-20y .
\]
This holds for every \(h\in G_0\); take the maximum over \(h\), and \(C_6=C_4+C_R\).
\end{proof}

\begin{proposition}\label{prop:T-low}
There is an absolute \(y_1\ge\max(1000,y_0)\) such that for \(y_1\le y\le n^{1/10}\) and \(T\) large,
\[
 \PT\Bigl(|S_{n_{\mathcal L}}(h+u)-S_{n_{\mathcal L}}(h)|\le20y+\sqrt{|u|e^{n_{\mathcal L}}}\ \text{ for all }
 h\in G_{n_{\mathcal L}}\text{ and }|u|\le1\Bigr)=1-O(e^{-y}).
\]
\end{proposition}

Here \(y_0\) is the constant of Appendix~\ref{app:two} (so that \(n_0\ge\max(j_0',n_*)\) for \(y\ge y_0\)), and \(y_1\)
is taken so large that Propositions~\ref{prop:T-local}--\ref{prop:T-exists} below also hold for \(y\ge y_1\).
This is the analogue of \cite[Proposition~4]{ABR2}. We give a proof that uses only Lemmas~\ref{lem:moments}
and~\ref{lem:trig}, Proposition~\ref{prop:T-one} below, Lemma~\ref{lem:C-scale}(i) and Mertens' theorem in the form
\eqref{eq:C-mertens}.

\begin{proof}
Let \(d_*=\lfloor2\log y\rfloor\) and \(K=n_{\mathcal L}-d_*\), so \(n_0<K\). For integers \(n_0\le k\le K\) put
\(d_k=n_{\mathcal L}-k\), and let \(R_{n_0}=\{e^{-n_0}<|u|\le1\}\), \(R_k=\{e^{-k}<|u|\le e^{1-k}\}\) for
\(n_0<k<K\), and \(R_K=\{|u|\le e^{1-K}\}\); these sets cover \([-1,1]\). Put \(r_{n_0}=1\) and \(r_k=e^{1-k}\) for
\(k>n_0\), so \(R_k\subset[-r_k,r_k]\). If \(k<K\) and \(u\in R_k\), then \(\sqrt{|u|e^{n_{\mathcal L}}}\ge e^{d_k/2}\);
and \(e^{d_K/2}\le y\). So it suffices to show that, with probability \(1-O(e^{-y})\),
\begin{equation}\label{eq:T-lowgoal}
 |S_{n_{\mathcal L}}(h+u)-S_{n_{\mathcal L}}(h)|<e^{d_k/2}\qquad\text{for all }n_0\le k\le K,\ h\in G_{n_{\mathcal L}},\
 u\in R_k .
\end{equation}

\emph{Decomposition.} For \(n_0<j\le n_{\mathcal L}\) let \(Y_j=S_j-S_{j-1}\), and put
\[
 \widetilde P_k(s)=\sum_{k<\log\log p\le n_{\mathcal L}}\Bigl(\frac1{p^s}+\frac1{2p^{2s}}\Bigr),\qquad
 Q_j(s)=-i\sum_{j-1<\log\log p\le j}\log p\,\Bigl(\frac1{p^s}+\frac1{p^{2s}}\Bigr).
\]
Then \(S_{n_{\mathcal L}}-S_k=\eps\Ima \widetilde P_k(s_\cdot)\), and \(\frac d{dx}Y_j(h+x)=\eps\Ima Q_j(s_{h+x})\), so
\(|Y_j(h+u)-Y_j(h)|\le\int_{-r}^r|Q_j(s_{h+x})|\,dx\) for \(|u|\le r\). For \(n_0<j\le k\) write \(s=k-j+1\). If
\(h\in G_{n_{\mathcal L}}\), \(u\in R_k\), \(\int_{-r_k}^{r_k}|Q_j(s_{h+x})|\,dx\le e^{d_k/2}/(4s^2)\) for \(n_0<j\le k\),
and \(\sup_{|x|\le r_k}|\widetilde P_k(s_{h+x})|\le e^{d_k/2}/4\), then
\[
 |S_{n_{\mathcal L}}(h+u)-S_{n_{\mathcal L}}(h)|\le\sum_{n_0<j\le k}|Y_j(h+u)-Y_j(h)|+2\sup_{|x|\le r_k}|\widetilde P_k(s_{h+x})|
 \le\Bigl(\frac{\pi^2}{24}+\frac12\Bigr)e^{d_k/2}<e^{d_k/2}.
\]
Since \(G_{n_{\mathcal L}}\subset G_\ell\) for \(\ell\le n_{\mathcal L}\), \eqref{eq:T-lowgoal} holds outside the
union of the events
\begin{align*}
 E_{k,j}&=\Bigl\{\exists\,h\in G_{j-1}:\ \int_{-r_k}^{r_k}|Q_j(s_{h+x})|\,dx>\frac{e^{d_k/2}}{4(k-j+1)^2}\Bigr\}
 \qquad(n_0<j\le k\le K),\\
 E_k&=\Bigl\{\exists\,h\in G_k:\ \sup_{|x|\le r_k}|\widetilde P_k(s_{h+x})|>\tfrac14e^{d_k/2}\Bigr\}\qquad(n_0\le k\le K).
\end{align*}

\emph{Two inputs.} Let \(n_0\le\ell\le n_{\mathcal L}\), let \(\mathcal Q\) be a Dirichlet polynomial of length
\(M\le\exp(e^\nu/100)\) supported on integers whose prime factors exceed \(\exp(e^\ell)\), and let
\(\|\mathcal Q\|^2=\sum_m|q_m|^2/m\) be as in Proposition~\ref{prop:T-one}. For \(|h|\le\frac12\) and \(|x|\le1\),
\(\mathcal Q(s_{h+x})=\mathcal Q_x(s_h)\) with \(\mathcal Q_x(s)=\mathcal Q(s+ix)\), and \(\|\mathcal Q_x\|=\|\mathcal Q\|\).
So Proposition~\ref{prop:T-one}, with \(p_\ell(\eta)\le p_\ell(1)\), gives
\begin{equation}\label{eq:T-twist}
 \mathbb E\bigl[\mathbf 1(h\in G_\ell)\,|\mathcal Q(s_{h+x})|^2\bigr]\le2\,\|\mathcal Q\|^2\,p_\ell(1).
\end{equation}
The derivative \(\frac d{dx}\mathcal Q(s_{h+x})\) is \(\mathcal Q'(s_{h+x})\), where \(\mathcal Q'\) has coefficients
\(-iq_m\log m\), so \(\|\mathcal Q'\|\le\log M\,\|\mathcal Q\|\). For \(f\in C^1[-r,r]\),
\(\sup|f|^2\le\frac1{2r}\int_{-r}^r|f|^2+2\int_{-r}^r|f||f'|\), as in the proof of Lemma~\ref{lem:trig}(b). With
\(f(x)=\mathcal Q(s_{h+x})\), \eqref{eq:T-twist} for \(\mathcal Q\) and \(\mathcal Q'\), and the Cauchy--Schwarz
inequality,
\begin{equation}\label{eq:T-twistsup}
 \mathbb E\Bigl[\mathbf 1(h\in G_\ell)\sup_{|x|\le r}|\mathcal Q(s_{h+x})|^2\Bigr]\le2\,(1+4r\log M)\,\|\mathcal Q\|^2\,p_\ell(1)
 \qquad(0<r\le1).
\end{equation}
Second, if \(\mathcal Q=P^v\) for a polynomial \(P\) as in Lemma~\ref{lem:moments} with \(z_2^v\le T^{1/2}\), and
\(\mathcal Q\) has length \(M\le\exp(e^\nu/100)\le T^{1/100}\) as above, then Lemma~\ref{lem:trig}(a) on
\([T+h,2T+h]\), whose error term is then \(O(M^2/T)=O(T^{-49/50})\), and Lemma~\ref{lem:moments} give, for \(T\) large,
\begin{equation}\label{eq:T-norm}
 \|P^v\|^2\le2K_1\,v!\,\bigl(V^{1/2}+V'^{1/2}\bigr)^{2v}.
\end{equation}
We use \(\sum_{j-1<\log\log p\le j}1/p\le\frac54\) for \(j>n_0\), and \(|G_0|\,p_\ell(1)\le e^{C(y+n_{\mathcal L}-\ell)}\)
(Lemma~\ref{lem:C-scale}(i)). Constants \(C,c\) are absolute.

\emph{The events \(E_{k,j}\).} Let \(n_0<j\le k\le K\), \(s=k-j+1\), \(d=d_k\), \(r=r_k=e^{1-k}\),
\(\theta=e^{d/2}/(4s^2)\) and \(v=\lfloor e^{d+s-14}\rfloor\ge1\). Apply \eqref{eq:T-norm} to \(Q_j^v\) (with
\(z_1=\exp(e^{j-1})\), \(z_2=\exp(2e^j)\), \(a_p=-i\log p\), \(b_p=-2i\log p\) and \(a_p=0\) for \(\log p>e^j\)):
here \(V\le\frac54e^{2j}\) and \(V'\le e^{2j}\sum_{\log p>e^{j-1}}p^{-2}\le10^{-3}e^{2j}\), so
\(\|Q_j^v\|^2\le2K_1v!\,(1.5\,e^{2j})^v\). The length of \(Q_j^v\) is at most \(\exp(2ve^j)\le\exp(e^\nu/100)\), since
\(v\le e^{\nu-n_0-j-13}\), and its prime factors exceed \(\exp(e^{j-1})\). By H\"older's inequality,
\((\int_{-r}^r|f|)^{2v}\le(2r)^{2v-1}\int_{-r}^r|f|^{2v}\). Chebyshev's inequality, \eqref{eq:T-twist} with
\(\ell=j-1\) and \(v!\le v^v\) give
\[
 \PT(E_{k,j})\le\sum_{h\in G_0}\Bigl(\frac{2r}\theta\Bigr)^{2v}\sup_{|x|\le r}
 \mathbb E\bigl[\mathbf 1(h\in G_{j-1})|Q_j^v(s_{h+x})|^2\bigr]
 \le4K_1|G_0|\,p_{j-1}(1)\,\bigl(96e^2s^4v\,e^{2j-n_{\mathcal L}-k}\bigr)^v .
\]
Here \(2r/\theta=8es^2e^{-(n_{\mathcal L}+k)/2}\) and \(2j-n_{\mathcal L}-k=-d-2s+2\), so the base is at most
\(96e^{-10}s^4e^{-s}\le e^{-1-s/2}\), as \(\max_s96e^{-9}s^4e^{-s/2}<0.9\). With \(n_{\mathcal L}-(j-1)=d+s\) and
\(v\ge e^{d+s-15}\),
\[
 \PT(E_{k,j})\le4K_1e^{C(y+d+s)}\exp\bigl(-e^{d+s-15}\bigr).
\]
For each \(m\), at most \(m\) pairs \((k,j)\) have \(d+s=m\), and \(m>d_*\ge2\log y-1\). Summing,
\(\sum_{k,j}\PT(E_{k,j})\le e^{Cy}\sum_{m>d_*}me^{Cm}\exp(-e^{m-15})\le e^{Cy-cy^2}\).

\emph{The events \(E_k\).} Let \(n_0\le k\le K\), \(d=d_k\), \(r=r_k\), \(b=\min(d,n_0)\) and
\(v=\lfloor e^{b-14}/b^4\rfloor\), so that \(1\le v\le e^{n_0}/200\) (as \(b\ge d_*\) is large). Apply
\eqref{eq:T-norm} to \(\widetilde P_k^v\) (with \(z_1=\exp(e^k)\), \(z_2=\exp(2e^{n_{\mathcal L}})\), \(a_p=b_p=1\) and
\(a_p=0\) for \(\log\log p>n_{\mathcal L}\)): here \(V\le d+\frac1{100}\) by \eqref{eq:C-mertens} and \(V'\le10^{-3}\),
so \(\|\widetilde P_k^v\|^2\le2K_1v!\,(2d)^v\). The length of \(\widetilde P_k^v\) is at most \(\exp(2ve^{n_{\mathcal L}})\le\exp(e^\nu/100)\),
as \(\nu-n_{\mathcal L}=n_0\), and its prime factors exceed \(\exp(e^k)\). Chebyshev's inequality and
\eqref{eq:T-twistsup} with \(\ell=k\) give
\begin{align*}
 \PT(E_k)&\le\sum_{h\in G_0}\bigl(4e^{-d/2}\bigr)^{2v}\,
 \mathbb E\Bigl[\mathbf 1(h\in G_k)\sup_{|x|\le r}|\widetilde P_k^v(s_{h+x})|^2\Bigr]\\
 &\le4K_1|G_0|\,p_k(1)\,\bigl(1+8rve^{n_{\mathcal L}}\bigr)\bigl(32dve^{-d}\bigr)^v .
\end{align*}
If \(k=n_0\), then \(d=N\), \(b=n_0\), \(p_{n_0}(1)=1\), \(|G_0|\le e^{N+1}\), \(r=1\) and \(32Nv\le e^{N/2}\), so
\(\PT(E_{n_0})\le36eK_1ve^{2N+n_0}e^{-Nv/2}\le e^{-N/2}\), as \(v\ge6\). If \(k>n_0\), then \(8rve^{n_{\mathcal L}}=8eve^d\)
and \(|G_0|p_k(1)\le e^{C(y+d)}\). For \(d\le n_0\), \(32dve^{-d}\le32e^{-14}d^{-3}\le e^{-10}\), so
\(\PT(E_k)\le e^{C(y+d)}\exp(-10e^{d-15}/d^4)\). For \(d>n_0\),
\(32dve^{-d}\le32e^{-14}n_0^{-3}(d/n_0)e^{-(d-n_0)}\le e^{-10-(d-n_0)/2}\), so
\(\PT(E_k)\le e^{C(y+d)}e^{-v(10+(d-n_0)/2)}\) with \(v\ge e^{n_0-15}/n_0^4\). Summing over \(d\ge d_*\), and using
\(e^{d_*}\ge y^2/e\) and \(d_*\le2\log y\),
\[
 \sum_{n_0\le k\le K}\PT(E_k)\le e^{-N/2}+e^{Cy-cy^2/(\log y)^4}.
\]
Both sums are \(O(e^{-y})\) for \(y\ge y_1\), as \(N\ge\nu-2n^{1/10}\ge2y\).
\end{proof}

\begin{proposition}\label{prop:T-local}
There is an absolute constant \(C_7\) such that for \(y_1\le y\le n^{1/10}\) and \(T\) large,
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)\ge n-\tfrac34\log n-100y-C_7\Bigr)\ge\PT\bigl(G_{n_{\mathcal L}}\ne\emptyset\bigr)
 -O(e^{-y}).
\]
\end{proposition}

\begin{proof}
Outside an event of probability \(O(e^{-y})\), the conclusions of Propositions~\ref{prop:T-max} and~\ref{prop:T-low}
hold. Suppose that, in addition, \(h\in G_{n_{\mathcal L}}\). Then
\[
 \min_{|u|\le1}\bigl(S_{n_{\mathcal L}}(h+u)+\sqrt{|u|e^{n_{\mathcal L}}}\bigr)\ge S_{n_{\mathcal L}}(h)-20y
 \ge L_{n_{\mathcal L}}-20y .
\]
With \(\nu=\lfloor n\rfloor\), \cite[(4), (6)]{ABR2} give \(L_{n_{\mathcal L}}=-10y+\alpha(\nu-2n_0)\ge
\nu-2n_0-\frac34\log\nu-10y\ge n-\frac34\log n-12y-1\). Proposition~\ref{prop:T-max} then gives
\(\sup_{|h|\le1}\eps X(\tau+h)\ge n-\frac34\log n-52y-1-C_6\). Take \(C_7=C_6+1\).
\end{proof}

\subsection{Good points exist}\label{sec:T-exists}

\begin{proposition}\label{prop:T-one}
Let \(|h|\le2\), \(n_0\le\ell\le n_{\mathcal L}\), and let \(\mathcal Q(s)=\sum_{m\le M}q_mm^{-s}\) be a Dirichlet
polynomial with \(M\le\exp(e^\nu/100)\), supported on integers all of whose prime factors exceed \(\exp(e^\ell)\); put
\(\|\mathcal Q\|^2=\sum_m|q_m|^2/m\). For \(y\ge y_1\), \(y\le n^{1/10}\) and \(T\) large,
\begin{align*}
 \mathbb E\bigl[|\mathcal Q(s_h)|^2\,\mathbf 1\bigl(S_k(h)\in[L_k,U_k],\ n_0<k\le\ell\bigr)\bigr]
 &\le\bigl(1+8n_0^{-7}\bigr)\,\|\mathcal Q\|^2\,p_\ell(\eta),\\
 \PT\bigl(S_k(h)\in[L_k,U_k],\ n_0<k\le\ell\bigr)&\ge\bigl(1-n_0^{-7}\bigr)\,p_\ell(-\eta),
\end{align*}
the second for \(\ell>n_0\).
\end{proposition}

\begin{proof}
Since \(\eps\Ima w=\Re(-i\eps w)\), \(S_k\) is the sum of Appendix~\ref{app:two} with \(\varpi=-i\eps\), and the
variables \(X_p(h)\) there are the \(X^\eps_p(h)\) of Lemma~\ref{lem:rm}. The barriers are admissible by the
remark after Proposition~\ref{prop:C-comp}, the \(n\) of Appendix~\ref{app:two} is \(\nu\), and
\(\nu-n_{\mathcal L}=n_0\ge n_*\) for \(y\ge y_1\). So the claims are Proposition~\ref{prop:C-comp}(b) and~(c).
\end{proof}

This is the analogue of \cite[Proposition~7]{ABR2}, with the barriers of the Gaussian walk moved by \(\eta\) instead
of \(1\) and with the factors \(1+8n_0^{-7}\) and \(1-n_0^{-7}\); the lower bound is stated without a twist and the
upper bound in terms of the coefficient norm \(\|\mathcal Q\|^2\), the forms used in the proofs of
Propositions~\ref{prop:T-exists} and~\ref{prop:T-low}, respectively.

\begin{proposition}\label{prop:T-exists}
There is an absolute constant \(C\) such that for \(y_1\le y\le n^{1/10}\) and \(T\) large,
\(\PT(G_{n_{\mathcal L}}\ne\emptyset)\ge1-Cy^{-3}\).
\end{proposition}

\begin{proof}
Let \(\#G=\#G_{n_{\mathcal L}}\); recall \(|G_0|\in[e^N-1,e^N+1]\). By the Cauchy--Schwarz inequality,
\(\PT(\#G\ge1)\ge(\mathbb E\#G)^2/\mathbb E(\#G)^2\). Constants \(c,C\) are absolute.

\emph{First moment.} Proposition~\ref{prop:T-one} with \(\ell=n_{\mathcal L}\), summed over \(h\in G_0\), gives
\(\mathbb E\#G\ge(1-n_0^{-7})|G_0|\,p(-\eta)\). By Lemma~\ref{lem:C-scale}(iii), \(p(-\eta)\ge p(-1)\ge cB_N\), so
\(\mathbb E\#G\ge c\,e^NB_N=c\,y^2e^{20y}\).

\emph{Second moment.} We have \(\mathbb E(\#G)^2=\mathbb E\#G+\sum_{h\ne h'}\PT(h,h'\in G_{n_{\mathcal L}})\), the sum
over ordered pairs of distinct points of \(G_0\). The first term is at most
\((\mathbb E\#G)^2/(cy^2e^{20y})\). Let \(h\ne h'\in G_0\) and \(\delta=|h-h'|\). By
Proposition~\ref{prop:C-comp}(a) with \(\varpi=-i\eps\),
\[
 \PT(h,h'\in G_{n_{\mathcal L}})\le\bigl(1+8n_0^{-7}\bigr)\,
 \mathbb P\bigl(\mathcal G_k,\mathcal G'_k\in[L_k-\eta,U_k+\eta]\ \forall\,n_0<k\le n_{\mathcal L}\bigr),
\]
where \((\mathcal G,\mathcal G')\) is the walk of Lemma~\ref{lem:C-cells} for the pair. We split the pairs into
three classes.

\emph{Far pairs, \(\delta>e^{-n_0/2}\).} Here \(\sigma_j=0\), and the steps \((\xi_j,\xi'_j)\) of
\((\mathcal G,\mathcal G')\) are independent centred Gaussian vectors with covariance \(V_j\). Let \(\varphi_j\) be the
\(\mathcal N(0,\mathfrak s_j^2)\) density and \(r_j=\rho_j/\mathfrak s_j^2\). By Lemma~\ref{lem:C-two}(i), (iii),
\(\mathfrak s_j^2\ge0.49\) and \(|r_j|\le7e^{n_0/2-j}\le\frac12\), and the density \(f_j\) of \((\xi_j,\xi'_j)\)
satisfies
\[
 \frac{f_j(x,x')}{\varphi_j(x)\varphi_j(x')}=\frac1{\sqrt{1-r_j^2}}
 \exp\Bigl(\frac{2r_jxx'-r_j^2(x^2+x'^2)}{2\mathfrak s_j^2(1-r_j^2)}\Bigr)\le\exp\bigl(2|r_j|(1+x^2+x'^2)\bigr).
\]
On the event in question, \(|\xi_j|,|\xi'_j|\le100\Delta_j^{1/4}\le100j\) for all \(j\), by \eqref{eq:C-bar} with
\(\eta\le1\). So the probability is at most
\(\exp\bigl(\sum_{j>n_0}2|r_j|(1+2\cdot10^4j^2)\bigr)\,p(\eta)^2\le\bigl(1+Cn_0^2e^{-n_0/2}\bigr)p(\eta)^2\). There
are at most \(|G_0|^2\) far pairs.

\emph{Intermediate pairs, \(e^{-n_0}<\delta\le e^{-n_0/2}\).} Again \(\sigma_j=0\). As \(\delta e^j>e\) for
\(j>n_0\), Lemma~\ref{lem:C-two}(i) gives \(\mathfrak s_j^2-|\rho_j|\ge c_1\), and (iii) gives
\(\sum_{j>n_0}|\rho_j|\le3e^{n_0}\sum_{j>n_0}e^{-j}\le2\). Since \(V_j\le(\mathfrak s_j^2+|\rho_j|)I\) and
\(\det V_j=(\mathfrak s_j^2+|\rho_j|)(\mathfrak s_j^2-|\rho_j|)\), the density of \((\xi_j,\xi'_j)\) is at most
\(\bigl((\mathfrak s_j^2+|\rho_j|)/(\mathfrak s_j^2-|\rho_j|)\bigr)^{1/2}\le e^{|\rho_j|/c_1}\) times the density of two
independent \(\mathcal N(0,\mathfrak s_j^2+|\rho_j|)\) variables. The variances \(v_j=\mathfrak s_j^2+|\rho_j|\) lie in
\([\frac1{15},2]\) and \(\sum_j|v_j-\frac12|\le\sum_j|\mathfrak s_j^2-\frac12|+2\le C_0'\), an absolute constant, by
Lemma~\ref{lem:C-two}(i). By Lemma~\ref{lem:C-scale}(ii) the probability is at most \(e^{2/c_1}(CB_N)^2\). For fixed
\(h\) there are at most \(2e^{N-n_0/2}+1\le3e^{N-n_0/2}\) such \(h'\), so these pairs contribute at most
\(Ce^{-n_0/2}(e^NB_N)^2\).

\emph{Close pairs, \(\delta\le e^{-n_0}\).} As \(\eta\le1\), the Gaussian event is contained in \(\mathfrak S(h,h')\), and
Lemma~\ref{lem:C-case3} bounds the sum of its probabilities over these pairs by \(e^{-y/2}(e^NB_N)^2\); with the
factor \(1+8n_0^{-7}\), these pairs contribute at most \(2e^{-y/2}(e^NB_N)^2\).

\emph{Conclusion.} By Lemma~\ref{lem:C-scale}(iv), \(p(\eta)\le(1+C\eta)p(-\eta)\). With the first moment,
\(|G_0|^2p(\eta)^2\le(1+Cn_0^{-3})(\mathbb E\#G)^2\) and \((e^NB_N)^2\le C(\mathbb E\#G)^2\). Altogether
\[
 \frac{\mathbb E(\#G)^2}{(\mathbb E\#G)^2}\le1+\frac C{y^2e^{20y}}+C\bigl(n_0^{-3}+n_0^2e^{-n_0/2}+e^{-n_0/2}
 +e^{-y/2}\bigr)\le1+Cy^{-3},
\]
as \(n_0\ge y-1\), and \(\PT(\#G\ge1)\ge(1+Cy^{-3})^{-1}\ge1-Cy^{-3}\).
\end{proof}

The second-moment argument is that of \cite[proof of Proposition~6]{ABR2}. The first moment and the two-point bound
are compared with the Gaussian walk with the barriers moved by \(\eta\) in opposite directions, and
Lemma~\ref{lem:C-scale}(iv) shows that this costs a factor \(1+O(n_0^{-3})\); this is where the bound
\(1-Cy^{-3}\) comes from. The lower bound for the first moment, \cite[(77)]{ABR2}, is replaced by
Lemma~\ref{lem:C-scale}(iii).

\begin{proof}[Proof of Theorem~\ref{thm:tight}]
The probability in Theorem~\ref{thm:tight} is at most \(1\). So, after enlarging \(C\), it suffices to prove the bound
\(Cy^{-3}\) for \(y\ge y_2\) and \(T\ge T_2\), where \(y_2\) and \(T_2\) are absolute constants. Let
\(y_2\le y\le n^{1/10}\) and \(y'=(y-C_7)/100\). Then \(y_1\le y'\le n^{1/10}\) if \(y_2\) is large, and by
Propositions~\ref{prop:T-local} and~\ref{prop:T-exists} applied with \(y'\),
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)<n-\tfrac34\log n-y\Bigr)\le1-\PT(G_{n_{\mathcal L}}\ne\emptyset)+O(e^{-y'})
 =O(y'^{-3})=O(y^{-3}).
\]
Here \(n_0\) and \(n_{\mathcal L}\) are defined with \(y'\) in place of \(y\).
\end{proof}

\section{A lower bound for the upper tail}\label{sec:right}

\begin{theorem}\label{thm:right}
For each fixed \(A>0\) there are constants \(c>0\) and \(T_0\), depending only on \(A\),
such that for \(T\ge T_0\), \(1\le y\le A\sqrt n\) and either sign \(\eps\),
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)>n-\tfrac34\log n+y\Bigr)\ge c\,y\,e^{-2y}.
\]
\end{theorem}

With Theorem~\ref{thm:main}(a), this probability is of exact order \(ye^{-2y}\) for \(1\le y\le A\sqrt n\). This is the
analogue for the argument of \cite[Theorem~2]{ABR2}, which is stated, for each fixed \(C>0\), for
\(10\le y\le C\log\log T/\log\log\log T\) with the additional factor \(e^{-y^2/n}\).
On our range this factor is \(\asymp_A1\). We make no attempt to control the size of \(c\) and \(T_0\) as \(A\) varies.

\emph{Setting.} Fix \(A>0\) and put \(B=A+1\). Throughout this section \(\nu=\lfloor n\rfloor\), the sign \(\eps\)
is fixed, and we use the setting of Appendix~\ref{app:right}, with \(n\) there equal to \(\nu\), the same \(B\)
and \(\varpi=-i\eps\). We work up to \(B\sqrt\nu\) to allow a bounded shift at the end. Thus
\(\alpha=1-\frac34\frac{\log\nu}\nu\); \(b_0\), \(g\) and \(y_0\) are the constants chosen there; \(n_0=\lfloor y/50\rfloor\),
\(n_{\mathcal L}=\nu-g\), \(G_0=[-\frac12,\frac12]\cap e^{-n_{\mathcal L}}\mathbb Z\); and, with \(s_w=\frac12+i(\tau+w)\),
\[
 \widehat S_k(w)=\eps\Ima\sum_{\log\log p\le k}\Bigl(\frac1{p^{s_w}}+\frac1{2p^{2s_w}}\Bigr)
\]
is the walk of Proposition~\ref{prop:D-comp}, since \(\eps\Ima w=\Re(-i\eps w)\). The set \(G_*\) is that of
Proposition~\ref{prop:D-exists}. For \(0\le\ell<n_{\mathcal L}\) let \(G_\ell=\{h\in G_0:\widehat S_k(h)\in[L_k,U_k],\ n_0\le k\le\ell\}\)
if \(\ell\ge n_0\), and \(G_\ell=G_0\) if \(\ell<n_0\). As the starred barriers agree with \((L_k,U_k)\) for
\(k<n_{\mathcal L}\), \(G_*\subset G_\ell\) for all \(0\le\ell<n_{\mathcal L}\). As in Appendix~\ref{app:right},
\(r_k=\min(k,\nu-k)\). Recall \(g\ge n_{**}\ge3555\) (Proposition~\ref{prop:D-comp}); for the lengths of the Dirichlet
polynomials in this section the only numerical lower bound needed on \(g\) is \(e^{-g}\le1/2000\), and all hypotheses of
Appendix~\ref{app:right} are retained.

\begin{proposition}\label{prop:R-max}
For \(T\) large,
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)\ge\max_{h\in G_0}\min_{|u|\le1}\bigl(\widehat S_{n_{\mathcal L}}(h+u)
 +\sqrt{|u|e^{n_{\mathcal L}}}\bigr)-C_6\Bigr)=1-O(e^{-\nu}),
\]
where \(C_6=C_4+C_R\) is the constant of Proposition~\ref{prop:T-max}, and the implied constant depends only on \(g\).
\end{proposition}

This is Proposition~\ref{prop:T-max} with the small primes inside the walk. There, the primes with
\(\log\log p\le\lfloor y\rfloor\) were bounded separately, by \eqref{eq:T-e3}, at the cost of a loss of \(20y\) in the
threshold. This loss would be too large here: the probability to be bounded from below is of order \(ye^{-2y}\), and
raising the level by \(20y\) lowers this order by the factor \(21e^{-40y}\). (The exceptional set of \eqref{eq:T-e3} has
probability \(O(e^{-3y})\) by its proof; this is small compared with \(ye^{-2y}\) and would be acceptable.)

\begin{proof}
Let \(E\) be the intersection of the event in \eqref{eq:T-e1} (whose proof does not use \(y\)) and the event
\[
 E'=\Bigl\{\forall m\in\mathbb Z_{\ge1}:\ \sup_{|w|\le2^m}|\widehat S_{n_{\mathcal L}}(w)|\le2^{m/100}e^{n_{\mathcal L}/100}\Bigr\}.
\]
As a function of \(\tau\), \(\widehat S_{n_{\mathcal L}}(w)\) lies in \(\mathcal F_{\exp(2e^{n_{\mathcal L}})}\), and the
substitution \(p^{-i\tau}\mapsto Z_p\) sends it to \(\sum_{\log\log p\le n_{\mathcal L}}X_p\), with independent symmetric
\(X_p\), \(|X_p|\le b_p=p^{-1/2}+(2p)^{-1}\), as in the proof of \eqref{eq:T-e3}. That proof, with
\(B^2=\sum_{\log\log p\le n_{\mathcal L}}b_p^2\le1.84(n_{\mathcal L}+1)\le2\nu\) and \(v=200\), gives
\(\mathbb E(\sum_pX_p)^{400}\le e\sqrt{400}\,(800\nu/e)^{200}\ll\nu^{200}\). Apply \eqref{eq:T-sup} to
\(F=\widehat S_{n_{\mathcal L}}^{200}\), with \(H=\exp(400e^{n_{\mathcal L}})\le T^{1/4}\) (as \(e^{n_{\mathcal L}}\le
e^{-g}\log T\) and \(400e^{-g}\le\frac14\)): \(\mathbb E\sup_{|u|\le2^m}|\widehat S_{n_{\mathcal L}}(u)|^{400}\ll2^me^{n_{\mathcal L}}\nu^{200}\). By
Chebyshev's inequality, \(\PT(E')\ge1-C\sum_{m\ge1}2^{-3m}e^{-3n_{\mathcal L}}\nu^{200}=1-O(e^{-\nu})\). So
\(\PT(E)=1-O(e^{-\nu})\).

Let \(\tau\in E\) and \(h\in G_0\). Since \(z=\exp(e^{n_{\mathcal L}})\le T^{1/100}\) and \(|\tau+h|\ge T-1\),
Lemma~\ref{lem:T-point} applies with \(\omega=n_{\mathcal L}\) and \(v_0=\tau+h\); choose \(u\) in the set it provides
with \(\tau+h+u\ne0\) and not the ordinate of a zero. As \(p\le z\) if and only if \(\log\log p\le n_{\mathcal L}\),
\(-\eps\Pi_{n_{\mathcal L}}(\tau+h+u)=\widehat S_{n_{\mathcal L}}(h+u)+R\) with \(|R|\le C_R\), so that
\begin{equation}\label{eq:R-opoi}
 \eps X(\tau+h+u)-\widehat S_{n_{\mathcal L}}(h+u)-\sqrt{|u|e^{n_{\mathcal L}}}\ge-C_4-C_R .
\end{equation}
Suppose \(|u|>\frac14\), and let \(m\ge1\) be least with \(|u|+\frac12\le2^m\); then \(2^m\le12|u|\), and on \(E\),
\(|\widehat S_{n_{\mathcal L}}(h+u)|\le(12|u|)^{1/100}e^{n_{\mathcal L}/100}\). Exactly as in the proof of
Proposition~\ref{prop:T-max}, the left-hand side of \eqref{eq:R-opoi} is then at most
\[
 \max\bigl(3n,\;C(2e^n+\log(|u|+3))\mathbf 1_{|u|\ge e^{2n}/2}\bigr)+(12|u|)^{1/100}e^{n_{\mathcal L}/100}
 -\sqrt{|u|}\,e^{n_{\mathcal L}/2},
\]
which is less than \(-C_4-C_R\) for \(T\) large, uniformly in \(|u|>\frac14\), as \(e^{n_{\mathcal L}/2}\ge e^{n/2-g-1}\).
Hence \(|u|\le\frac14\), and \eqref{eq:R-opoi} gives
\[
 \sup_{|h'|\le1}\eps X(\tau+h')\ge\eps X(\tau+h+u)\ge\min_{|u'|\le1}\bigl(\widehat S_{n_{\mathcal L}}(h+u')
 +\sqrt{|u'|e^{n_{\mathcal L}}}\bigr)-C_4-C_R .
\]
Take the maximum over \(h\in G_0\).
\end{proof}

\begin{proposition}\label{prop:R-loc}
There is \(C_9\), depending only on \(B,b_0,g\), such that for every \(C\ge1\), \(y_0\le y\le B\sqrt\nu\)
and \(T\) sufficiently large in terms of \(B,b_0,g,y_0\) alone,
\[
 \PT\Bigl(\exists\,h\in G_*,\ |u|\le1:\ \bigl|\widehat S_{n_{\mathcal L}}(h+u)-\widehat S_{n_{\mathcal L}}(h)\bigr|
 >C+\sqrt{|u|e^{n_{\mathcal L}}}\Bigr)\le C_9C^{-10}\,ye^{-2y}+e^{-\nu/2}.
\]
\end{proposition}

This is the analogue of Proposition~\ref{prop:T-low}, whose proof also weights the twisted moments by the
probabilities of the prefixes of the band. There the exceptional probability \(O(e^{-y})\) sufficed; here it must be a
small fraction of \(ye^{-2y}\), so these probabilities are bounded sharply, with Proposition~\ref{prop:D-comp}(b) and
Lemma~\ref{lem:D-band}(iii).

\begin{proof}
The probability is at most \(\PT(G_*\ne\emptyset)\le\mathbb E\#G_*\le C'ye^{-2y}\), by Proposition~\ref{prop:D-exists}; so we may assume \(C\ge25\), and take \(C_9\ge25^{10}C'\). Constants \(C,c\) other than
the \(C\) of the statement are written \(C',C''\); they may depend on \(B,b_0,g\).

\emph{Prefix bounds.} The law of \((X_p(h))_p\) does not depend on \(h\), as \((Z_pp^{-ih})_p\) has the law of
\((Z_p)_p\). For \(n_0\le\ell<n_{\mathcal L}\) put \(\hat p_\ell=(1+9g^{-7})\bigl(\mathbb EF_\ell(\Lambda_Z(0);\eta_1)
+e^{-\nu^{30}}\bigr)\), and \(\hat p_\ell=2\) for \(0\le\ell<n_0\); put \(R_\ell=|G_0|\,\hat p_\ell\). Let \(\mathcal Q\) be a
Dirichlet polynomial of length \(M\le\exp(e^\nu/100)\), supported on integers all of whose prime factors exceed
\(\exp(e^\ell)\), and \(\|\mathcal Q\|^2=\sum_m|q_m|^2/m\). For \(h\in G_0\) and \(|x|\le1\),
\(\mathcal Q(s_{h+x})=\mathcal Q_x(s_h)\) with \(\mathcal Q_x(s)=\mathcal Q(s+ix)\) and \(\|\mathcal Q_x\|=\|\mathcal Q\|\);
so Proposition~\ref{prop:D-comp}(b) (for \(\ell\ge n_0\)) and Lemma~\ref{lem:trig}(a) (for \(\ell<n_0\)) give
\begin{equation}\label{eq:R-twist}
 \mathbb E\bigl[\mathbf 1(h\in G_\ell)\,|\mathcal Q(s_{h+x})|^2\bigr]\le\hat p_\ell\,\|\mathcal Q\|^2,\qquad
 \mathbb E\Bigl[\mathbf 1(h\in G_\ell)\sup_{|x|\le r}|\mathcal Q(s_{h+x})|^2\Bigr]\le(1+4r\log M)\,\hat p_\ell\,\|\mathcal Q\|^2
\end{equation}
for \(0<r\le1\), the second as \eqref{eq:T-twistsup} is derived from \eqref{eq:T-twist}. We claim that
\begin{equation}\label{eq:R-prefix}
 R_\ell\le C'\,ye^{-2y}\,e^{3(n_{\mathcal L}-\ell)}+e^{-\nu}\qquad(0\le\ell<n_{\mathcal L}).
\end{equation}
Let \(d_\ell=n_{\mathcal L}-\ell\). If \(\ell\le\nu/2\), then \(\hat p_\ell\le3\) (as \(F_\ell\le1\)), so \(R_\ell\le3|G_0|\le9e^{n_{\mathcal L}}\), and, for \(T\)
large, \(3d_\ell-n_{\mathcal L}\ge2n_{\mathcal L}-\frac32\nu\ge\frac\nu3\ge2y+3\), so \(R_\ell\le ye^{-2y}e^{3d_\ell}\). If
\(\ell>\nu/2\), then \(\ell\ge2n_0\) for \(T\) large, so \(1+\ell\le2(1+\ell-n_0)\), and \eqref{eq:C-conc} gives
\(e^{n_{\mathcal L}-\alpha^2\ell}\le e^{d_\ell}(1+\ell)^{3/2}\le3e^{d_\ell}(1+\ell-n_0)^{3/2}\). By Lemma~\ref{lem:D-band}(iii), with
\(e^{-2\alpha y}\le e^{1-2y}\) and \((2+\Gamma_\ell)^2e^{2\alpha\Gamma_\ell}\le e^{3\Gamma_\ell}\),
\(R_\ell\le C'ye^{-2y}e^{d_\ell+3\Gamma_\ell}+e^{-\nu}\). As \(r_\ell\le\nu-\ell=g+d_\ell\), \(3yd_\ell/n_{\mathcal L}\le d_\ell/10\),
\((g+d_\ell)^{3/4}\le g^{3/4}+d_\ell^{3/4}\) and \(3d_\ell^{3/4}\le d_\ell+9\), we have \(3\Gamma_\ell\le42+3g^{3/4}+\frac{11}{10}d_\ell\), which gives
\eqref{eq:R-prefix}.

\emph{Decomposition.} For integers \(1\le k\le n_{\mathcal L}\) let \(\mathcal K_k=\{e^{-k}<|u|\le e^{1-k}\}\) if \(k<n_{\mathcal L}\)
and \(\mathcal K_{n_{\mathcal L}}=\{|u|\le e^{1-n_{\mathcal L}}\}\); these sets cover \([-1,1]\), and \(\mathcal K_k\subset[-\varrho_k,\varrho_k]\) with
\(\varrho_k=e^{1-k}\). Put \(\varkappa_k=\max(C,e^{d_k/2})\), with \(d_k=n_{\mathcal L}-k\) as above. For \(j\ge1\) let
\(B_j=\{p:e^{j-1}<\log p\le e^j\}\) (as in Appendix~\ref{app:two}; \(p=2\) lies in no \(B_j\)), \(Y_j(w)=\eps\Ima\sum_{p\in B_j}(p^{-s_w}+\frac12p^{-2s_w})\), and
\[
 Q_j(s)=-i\sum_{p\in B_j}\log p\,\Bigl(\frac1{p^s}+\frac1{p^{2s}}\Bigr),\qquad
 \widetilde P_k(s)=\sum_{e^k<\log p\le e^{n_{\mathcal L}}}\Bigl(\frac1{p^s}+\frac1{2p^{2s}}\Bigr).
\]
Then \(\widehat S_{n_{\mathcal L}}=Y_0+\sum_{1\le j\le k}Y_j+\eps\Ima\widetilde P_k(s_\cdot)\), where \(Y_0\) is the term
\(p=2\), with \(|Y_0(w)-Y_0(w')|\le2(2^{-1/2}+2^{-2})\le2\); and \(\frac d{dx}Y_j(h+x)=\eps\Ima Q_j(s_{h+x})\). Let
\(h\in G_*\) and \(u\in \mathcal K_k\). If \(\int_{-\varrho_k}^{\varrho_k}|Q_j(s_{h+x})|dx\le \varkappa_k/(4s^2)\) for \(1\le j\le k\), where
\(s=k-j+1\), and \(\sup_{|x|\le \varrho_k}|\widetilde P_k(s_{h+x})|\le \varkappa_k/4\), then
\(|\widehat S_{n_{\mathcal L}}(h+u)-\widehat S_{n_{\mathcal L}}(h)|\le2+(\frac{\pi^2}{24}+\frac12)\varkappa_k\le2+0.92\,\varkappa_k\). This
is at most \(C+\sqrt{|u|e^{n_{\mathcal L}}}\): for \(k<n_{\mathcal L}\), \(\sqrt{|u|e^{n_{\mathcal L}}}\ge e^{d_k/2}\), and
\(2+0.92\max(C,w)\le C+w\) for \(w\ge0\) as \(C\ge25\); for \(k=n_{\mathcal L}\), \(\varkappa_k=C\). Since \(G_*\subset G_\ell\) for all
\(\ell<n_{\mathcal L}\), the event in the proposition is contained in the union of
\begin{align*}
 E_{k,j}&=\Bigl\{\exists\,h\in G_{j-1}:\ \int_{-\varrho_k}^{\varrho_k}|Q_j(s_{h+x})|\,dx>\frac{\varkappa_k}{4(k-j+1)^2}\Bigr\}
 \qquad(1\le j\le k\le n_{\mathcal L}),\\
 E_k&=\Bigl\{\exists\,h\in G_k:\ \sup_{|x|\le \varrho_k}|\widetilde P_k(s_{h+x})|>\tfrac14\varkappa_k\Bigr\}\qquad(1\le k<n_{\mathcal L}).
\end{align*}

\emph{Moments.} Let \(v=10\). By \eqref{eq:C-mertens}, \(\sum_{p\in B_j}1/p\le C''\) for \(j\ge1\), and
\(\sum_{e^k<\log p\le e^{n_{\mathcal L}}}1/p\le d_k+C''\). Apply \eqref{eq:T-norm} to \(Q_j^v\) (Lemma~\ref{lem:moments}
with \(z_1=\exp(e^{j-1})\ge e\), \(z_2=\exp(2e^j)\), \(a_p=-i\log p\), \(b_p=-2i\log p\) on \(B_j\) and \(a_p=0\)
otherwise): \(V\le C''e^{2j}\) and \(V'\le e^{2j}\), so \(\|Q_j^v\|^2\le2K_1v!\,(C'e^{2j})^v\). Apply it to
\(\widetilde P_k^v\) (\(z_1=\exp(e^k)\), \(z_2=\exp(2e^{n_{\mathcal L}})\), \(a_p=b_p=1\) for \(\log\log p\le n_{\mathcal L}\) and \(a_p=0\) for \(\log\log p>n_{\mathcal L}\)):
\(\|\widetilde P_k^v\|^2\le2K_1v!\,(2(d_k+C''))^v\). These polynomials have length at most
\(\exp(2ve^{n_{\mathcal L}})\le\exp(e^\nu/100)\) (as \(2ve^{-g}\le\frac1{100}\)), the prime factors of \(Q_j^v\) exceed
\(\exp(e^{j-1})\) and those of \(\widetilde P_k^v\) exceed \(\exp(e^k)\), and \(z_2^v\le T^{1/2}\). By H\"older's
inequality, \((\int_{-r}^r|f|)^{2v}\le(2r)^{2v-1}\int_{-r}^r|f|^{2v}\). Chebyshev's inequality and \eqref{eq:R-twist}
with \(\ell=j-1\), resp.\ \(\ell=k\) and \(\log M\le2ve^{n_{\mathcal L}}\), give, with \(s=k-j+1\), \(r=\varrho_k\) and
\(2\varrho_k\cdot4s^2/\varkappa_k=8es^2e^{-k}/\varkappa_k\),
\begin{align*}
 \PT(E_{k,j})&\le R_{j-1}\Bigl(\frac{8es^2e^{-k}}{\varkappa_k}\Bigr)^{2v}\|Q_j^v\|^2\le C'R_{j-1}\,s^{4v}e^{-2vs}\,\varkappa_k^{-2v},\\
 \PT(E_k)&\le R_k\,(1+8eve^{d_k})\,(4/\varkappa_k)^{2v}\,\|\widetilde P_k^v\|^2\le C'R_k\,e^{d_k}(1+d_k)^v\,\varkappa_k^{-2v},
\end{align*}
using \(e^{2(j-k)}=e^{2-2s}\) in the first line.

\emph{Summation.} By \eqref{eq:R-prefix}, \(R_{j-1}\le C'ye^{-2y}e^{3(d_k+s)}+e^{-\nu}\) and
\(R_k\le C'ye^{-2y}e^{3d_k}+e^{-\nu}\), and \(\varkappa_k^{-2v}\le\min(C^{-2v},e^{-vd_k})\le C^{-v}e^{-vd_k/2}\). Each pair
\((k,j)\) corresponds to one pair \((d,s)=(d_k,k-j+1)\) with \(d\ge0\), \(s\ge1\). Hence
\[
 \sum_{k,j}\PT(E_{k,j})+\sum_k\PT(E_k)\le C'ye^{-2y}C^{-10}\sum_{d\ge0}\Bigl(e^{-2d}\sum_{s\ge1}s^{40}e^{-17s}
 +e^{-d}(1+d)^{10}\Bigr)+C'\nu^2e^{-\nu},
\]
where for the terms \(e^{-\nu}\) we used \(s^{4v}e^{-2vs}\le C'\) and \(e^d(1+d)^v\varkappa_k^{-2v}\le e^{d-vd}(1+d)^v\le C'\). This
is at most \(C_9C^{-10}ye^{-2y}+e^{-\nu/2}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:right}]
Let \(c_*\) be the constant of Proposition~\ref{prop:D-exists}. Fix \(C\ge25\) in terms of \(A\) with
\(C_9C^{-10}\le c_*/4\). Let \(y_0\le y\le B\sqrt\nu\). Outside an event of probability at most
\(\frac{c_*}4ye^{-2y}+O(e^{-\nu/2})\), the conclusions of Propositions~\ref{prop:R-max} and~\ref{prop:R-loc} hold. If, in
addition, \(h_*\in G_*\), then \(\widehat S_{n_{\mathcal L}}(h_*)\ge U_{n_{\mathcal L}}-b_0-1\) and
\[
 \min_{|u|\le1}\bigl(\widehat S_{n_{\mathcal L}}(h_*+u)+\sqrt{|u|e^{n_{\mathcal L}}}\bigr)\ge\widehat S_{n_{\mathcal L}}(h_*)-C
 \ge U_{n_{\mathcal L}}-b_0-1-C .
\]
Here \(U_{n_{\mathcal L}}=y+\alpha(\nu-g)-10\log g\ge\nu-\frac34\log\nu+y-g-10\log g\), and \(\nu\ge n-1\),
\(\log\nu\le\log n\). By Proposition~\ref{prop:R-max}, \(\sup_{|h|\le1}\eps X(\tau+h)\ge n-\frac34\log n+y-C_8\) with
\(C_8=g+10\log g+b_0+2+C+C_6\), which depends only on \(A\). By Proposition~\ref{prop:D-exists}, as
\(ye^{-2y}\ge e^{-2B\sqrt\nu}\),
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)\ge n-\tfrac34\log n+y-C_8\Bigr)\ge c_*ye^{-2y}-\tfrac{c_*}4ye^{-2y}
 -O(e^{-\nu/2})\ge\tfrac{c_*}2ye^{-2y}
\]
for \(T\) large. Now let \(y_0\le y'\le A\sqrt n\) and \(y=y'+C_8+1\). Since
\(\sqrt n-\sqrt\nu\le1/(2\sqrt\nu)\) and \(B=A+1\), we have \(y\le B\sqrt\nu\) for all sufficiently large \(T\).
Thus
\[
 \PT\Bigl(\sup_{|h|\le1}\eps X(\tau+h)>n-\tfrac34\log n+y'\Bigr)\ge\tfrac{c_*}2ye^{-2y}\ge\tfrac{c_*}2e^{-2C_8-2}\,y'e^{-2y'} .
\]
For \(1\le y'<y_0\) the probability is at least its value at \(y_0\), which is at least
\(\frac{c_*}2e^{-2C_8-2}y_0e^{-2y_0}\ge c\,y'e^{-2y'}\), taking \(T_0\) large enough that \(A\sqrt n\ge y_0\).
The constants \(c\) and \(T_0\) depend only on \(A\).
\end{proof}

\appendix
\section{Proof of Proposition~\ref{prop:master}}\label{app:master}

We follow the proof of \cite[Lemma~3]{ABR1} in \cite[\S7]{ABR1}, which concerns \(\Lambda=20\) and \(W=S\)
under the restrictions listed in Remark~\ref{rem:master}, and give the argument in full wherever the slope or the walk
makes a difference. Fix \(\Lambda\ge20\) and put \(A=20\),
\(r=\lceil y/4\rceil\), \(\Delta_j=\min(j,n-j)^4\),
\(\delta_j=\Delta_j^{-A/2}\) and \(Y_j(h)=W_j(h)-W_{j-1}(h)\). Let
\(j_0\ge10^4\) be a constant depending on \(\Lambda\), fixed by finitely
many conditions below, and take \(y_1=4j_0\) and \(j_1=j_0\). In
Proposition~\ref{prop:master}, \(y\le n\), so \(n\ge y_1=4j_0\):
every requirement below that \(n\) be large is met by taking \(j_0\)
large in terms of \(\Lambda\). Since \(k\ge n_0-1\), we get \(k>r+1\),
and \(d:=n-k\ge j_0\). Hence
\begin{equation}\label{eq:j0}
 \min(j,n-j)\ge j_0\qquad(r\le j\le k).
\end{equation}
Constants implied by \(\ll\) and \(O\) in this appendix depend only on
\(\Lambda\).

\subsection{Polynomials}
For \(\Delta,A\ge3\) let \(\mathcal D_{\Delta,A}\) be the polynomial of
degree at most \(\nu=\lfloor\Delta^{10A}\rfloor\) of \cite[(28)]{ABR1}, built from the
function \(G_{\Delta,A}\) of \cite[Lemma~6]{ABR1}. The increment
\(Y_j(h)\) is a polynomial in \(p^{\pm i\tau}\) and \(p^{\pm2i\tau}\),
\(e^{j-1}<\log p\le e^j\), and \(W_r(h)\) one in \(p^{\pm i\tau}\),
\(p^{\pm2i\tau}\), \(e^{1000}\le\log p\le e^r\). So for grid points
\(v\), \(u_j\) the product
\[
 \mathfrak D_{v,\mathbf u}(\tau+h)=\mathcal D_{\Delta_r,A}(W_r(h)-v)
 \prod_{r<j\le k}\mathcal D_{\Delta_j,A}(Y_j(h)-u_j)
\]
lies in \(\mathcal F_H\) with \(\log H\le2\sum_{r\le j\le k}e^j\Delta_j^{10A}\).
For \(j\le n/2\) the summand is \(e^jj^{800}\), which grows at least by
the factor \(e\) from one \(j\) to the next, so these summands add up to
at most \(2e^{n/2}(n/2)^{800}\le2e^{k+1}(d-1)^{800}\), because
\(t\mapsto e^t(n-t)^{800}\) increases for \(n-t>800\) and \(k+1\ge
n/2\). For \(n/2<j\le k\) the summand is \(e^j(n-j)^{800}\le
e^kd^{800}e^{-(k-j)/2}\), as \(d\ge1600\), and these add up to at most
\(3e^kd^{800}\). Hence \(\log H\le20e^kd^{800}\), and
\(\log H\le10^{-6}e^n\) by \eqref{eq:lc}, as \(k\le n_{\ell+1}\) and
\(d<n-n_\ell\). The substitution
\(p^{-i\tau}\mapsto Z_p\) is a ring homomorphism, so
\((\mathfrak D_{v,\mathbf u})_Z\) is the same product with \(W_r(h)\) and
\(Y_j(h)\) replaced by the random variables
\[
 \mathcal S^\eps_r(h)=\sum_{e^{1000}\le\log p\le e^r}X^\eps_p(h),\qquad
 \mathcal Y^\eps_j(h)=\sum_{e^{j-1}<\log p\le e^j}X^\eps_p(h),
\]
with \(X^\eps_p\) as in Lemma~\ref{lem:rm}. (As \(\|\cdot\|\) is
taken for functions of \(\tau+h\), the substitution produces these at
\(h=0\); since \((Z_pp^{-ih})_p\) has the same law as \((Z_p)_p\), their
joint law does not depend on \(h\).) These are
the analogues of \cite[(36)]{ABR1}, and by independence of the \(Z_p\)
in disjoint ranges,
\begin{equation}\label{eq:modelfactor}
 \|\mathfrak D_{v,\mathbf u}\|^2=\mathbb E\,|\mathcal D_{\Delta_r,A}(\mathcal
 S^\eps_r-v)|^2\prod_{r<j\le k}\mathbb E\,|\mathcal D_{\Delta_j,A}(\mathcal
 Y^\eps_j-u_j)|^2 .
\end{equation}
This replaces the first assertion of \cite[Lemma~8]{ABR1}.

By Lemma~\ref{lem:rm}(i) the \(X^\eps_p\) have the same means,
variances and bounds as the \(X_p\) of \cite[(73)]{ABR1}, and by
Lemma~\ref{lem:rm}(ii),
\begin{equation}\label{eq:laplace}
 \mathbb Ee^{\lambda\mathcal Y^\eps_j}\le e^{\lambda^2/2},\qquad
 \mathbb Ee^{\lambda\mathcal S^\eps_r}\le e^{\lambda^2s_r^2/2},\qquad
 s_r^2=\sum_{e^{1000}\le\log p\le e^r}m_p,
\end{equation}
for every real \(\lambda\), since \(\sum_{e^{j-1}<\log p\le e^j}m_p\le1\).
This replaces \cite[Lemma~15]{ABR1}.

\begin{lemma}[Gaussian increments]\label{lem:model}
For every interval \(I\),
\(\PP(\mathcal Y^\eps_j\in I)=\PP(\mathcal N_j\in I)+O(e^{-ce^{j/2}})\),
where \(\mathcal N_j\) is centred Gaussian with variance \(\frac12\) and
\(c>0\) is absolute.
\end{lemma}

\begin{proof}
This is \cite[Lemma~20]{ABR1} for \(\mathcal Y_j\). Its proof uses
only independence, the means, the variances and \(|X_p|\le Cp^{-1/2}\)
(Berry--Esseen and Pinsker's inequality), which are the same for the
\(X^\eps_p\).
\end{proof}

\subsection{The band}

In \cite[(27)]{ABR1} the starting and terminal cells satisfy
\(v-m(r)\in[L_y(r),U_y(r)]\) and \(w-m(k)\in[L_y(k),U_y(k)]\).
With our barriers the tuples in \(\mathcal I_{r,k}(v,w)\) have \(u_j\in\Delta_j^{-1}\mathbb Z\) and satisfy
\[
 v+\sum_{r<i\le j}u_i-m(j)\in[L_y(j)-1,U_y(j)+1]\quad(r<j\le k),\qquad
 \Bigl|v+\sum_{r<i\le k}u_i-w\Bigr|\le1 .
\]

\begin{lemma}\label{lem:band}
Assume \eqref{eq:j0}. \textup{(a)} \(U_y(j)-L_y(j)\le2\Lambda\min(j,n-j)\)
for \(r\le j\le k\). \textup{(b)} If \(v-m(r)\in[L_y(r),U_y(r)]\) then
\(|v|\le(\Lambda+5)r\). \textup{(c)} Let \(\mathcal I_{r,k}(v,w)\) be the
set of \cite[(27)]{ABR1}, defined with our barriers. If
\(\mathbf u\in\mathcal I_{r,k}(v,w)\), then
\(|u_j|\le3\Lambda\Delta_j^{1/4}\) for \(r<j\le k\).
\end{lemma}

\begin{proof}
(a) With \(x=\min(j,n-j)\ge10^4\), \(U_y(j)-L_y(j)=10^3\log x+\Lambda
x\le2\Lambda x\). (b) As \(r\le n/2\), \(L_y(r)=y-\Lambda r\); with
\(y\le4r\) and \(10^3\log r\le r\) this gives \(-\Lambda r\le v-m(r)\le
5r\), and \(0\le m(r)\le r\). (c) Put \(x_j=v+\sum_{r<i\le j}u_i-m(j)\),
so \(x_r=v-m(r)\in[L_y(r),U_y(r)]\) and \(x_j\in[L_y(j)-1,U_y(j)+1]\) for
\(r<j\le k\). Now \(u_j=x_j-x_{j-1}+m(j)-m(j-1)\) with \(0\le
m(j)-m(j-1)\le1\), while \(L_y\) changes by at most \(\Lambda\) and
\(U_y\) by at most \(1\) between consecutive integers. So \(|u_j|\le
U_y(j)-L_y(j)+\Lambda+4\le3\Lambda\min(j,n-j)\).
\end{proof}

\subsection{Smooth indicators}
\cite[Lemma~7]{ABR1} holds for \(W\) with our barriers:
\begin{equation}\label{eq:indic}
 \mathbf 1\bigl(h\in B^{(k)}\cap C^{(k)},\ W_k(h)\in[w,w+1]\bigr)\le
 C\sum_{\substack{v\in\mathcal V_r\\
 \mathbf u\in\mathcal I_{r,k}(v,w)}}|\mathfrak D_{v,\mathbf u}(\tau+h)|^2,
\end{equation}
with \(C\) absolute, where \(\mathcal V_r\) is the set of
\(v\in m(r)+L_y(r)+\Delta_r^{-1}\mathbb Z_{\ge0}\) with \(v\le
m(r)+U_y(r)\), and \(u_j\in\Delta_j^{-1}\mathbb Z\). (We start the
grid for \(v\) at the lower barrier: the grid \(\Delta_r^{-1}\mathbb Z\)
of \cite{ABR1} can miss a strip of width less than \(\Delta_r^{-1}\)
just above it.) The proof splits the event according to the cells
\(W_r(h)\in[v,v+\Delta_r^{-1}]\), \(Y_j(h)\in[u_j,u_j+\Delta_j^{-1}]\);
as each partial sum \(v+\sum_{r<i\le j}u_i\) lies in
\([W_j(h)-\sum_{r\le i\le j}\Delta_i^{-1},W_j(h)]\) and
\(\sum_i\Delta_i^{-1}<1\), we have \(\bigl|v+\sum_{r<i\le k}u_i-w\bigr|\le1\) at the terminal level.
Thus the tuples that occur lie in
\(\mathcal I_{r,k}(v,w)\), as in \cite[(34)--(35)]{ABR1}. It bounds each
indicator by
\(|\mathcal D|^2(1+Ce^{-\Delta^{A-1}})\) \cite[(30)--(31)]{ABR1}. For the
latter it suffices to compare \(\mathcal D_{\Delta,A}(x)\) with
\(G_{\Delta,A}(x)\) for \(0\le x\le\Delta^{-1}\), where the indicator equals
\(1\); there the truncation error \cite[(33)]{ABR1} is at most
\((2\pi)^\nu\cdot2\Delta^{2A(\nu+1)}/\nu!\le e^{-\Delta^{4A}}\), whatever
the slope.

\subsection{Comparison with Gaussians}
We show, for \(r<j\le k\), \(|u|\le3\Lambda\Delta_j^{1/4}\) and
\(|v|\le(\Lambda+5)r\),
\begin{align}
 \mathbb E\,|\mathcal D_{\Delta_j,A}(\mathcal Y^\eps_j-u)|^2&\le
 \PP\bigl(\mathcal N_j\in[u,u+\Delta_j^{-1}]\bigr)
 \bigl(1+O(\Delta_j^{-A/4})\bigr),\label{eq:cmp1}\\
 \mathbb E\,|\mathcal D_{\Delta_r,A}(\mathcal S^\eps_r-v)|^2&\le
 C\,\PP\bigl(\mathcal G_r\in[v,v+\Delta_r^{-1}]\bigr),\label{eq:cmp2}
\end{align}
where \(\mathcal G_r\) is centred Gaussian with variance \((r-999)/2\),
the variable of \cite[(37)]{ABR1}. These are \cite[(39), (40)]{ABR1}.

The first step of their proof does not involve the slope:
\cite[(41)--(42)]{ABR1} and \cite[Lemma~6]{ABR1} give
\(\mathbb E|\mathcal D_{\Delta,A}(\mathcal Y-u)|^2\le
\PP(\mathcal Y\in[u-\delta,u+\Delta^{-1}+\delta])
+O(e^{-\Delta^{A-1}})+O(e^{-\Delta^{6A}/8})\) for \(\mathcal
Y=\mathcal Y^\eps_j\), \(\Delta=\Delta_j\), \(\delta=\delta_j\). It uses
the truncation bound on \(|\mathcal Y-u|\le\Delta^{6A}\), the bound
\(\mathbb Ee^{\lambda|\mathcal Y|}\le2e^{\lambda^2/2}\) from
\eqref{eq:laplace} for \(\lambda\) up to \(9\pi\Delta^{2A}\), and \(|u|\le\min(10^4\Delta^2,\frac12
\Delta^{6A})\), which holds for \(|u|\le3\Lambda\Delta^{1/4}\) once
\(j_0^7\ge3\Lambda\). The same holds for \(\mathcal S^\eps_r\), \(v\),
\(\Delta_r\), \(\delta_r\), using \eqref{eq:laplace} with
\(s_r^2\le r\le\Delta_r^{1/4}\).

\emph{Proof of \eqref{eq:cmp1}.} Let \(P_0\) be the right-hand
probability without the factor; \(\mathcal N_j\) has density
\(\pi^{-1/2}e^{-x^2}\). For \(x\) within \(2\Delta^{-1}\) of \(u\),
\(|x^2-u^2|\le(2|u|+2)2\Delta^{-1}\le1\) once \(j_0\) is large. Hence
\(P_0\ge e^{-1}\pi^{-1/2}\Delta^{-1}e^{-u^2}\) and
\(\PP(\mathcal N_j\in[u-\delta,u+\Delta^{-1}+\delta])\le
P_0(1+2e^2\Delta^{1-A/2})\). By Lemma~\ref{lem:model},
\(\PP(\mathcal Y^\eps_j\in[u-\delta,u+\Delta^{-1}+\delta])\) exceeds the
Gaussian probability by \(O(e^{-ce^{j/2}})\). Finally \(u^2\le
9\Lambda^2\Delta^{1/2}\le9\Lambda^2j^2\) and \(\Delta\le j^4\), so
\(e^{-ce^{j/2}}+e^{-\Delta^{A-1}}+e^{-\Delta^{6A}/8}\le
\Delta^{-A/4}P_0\) once \(j_0\) is large in terms of \(\Lambda\).

\emph{Proof of \eqref{eq:cmp2}.} By Lemma~\ref{lem:band}(b) and the
first step it suffices to prove the following lemma with
\(c=\Lambda+5\); it replaces \cite[Lemma~18]{ABR1}.

\begin{lemma}\label{lem:tilt}
For every \(c\ge1\) there are \(r_0\) and \(C\), depending only on \(c\),
such that for \(r_0\le r\le n/2\), \(|v|\le cr\), every \(h\), and
\(\Delta=r^4\), \(\delta=\Delta^{-A/2}\),
\[
 \PP\bigl(\mathcal S^\eps_r(h)\in[v-\delta,v+\Delta^{-1}+\delta]\bigr)
 +e^{-\Delta^{A-1}}+e^{-\Delta^{6A}/8}\le C\,
 \PP\bigl(\mathcal G_r\in[v,v+\Delta^{-1}]\bigr).
\]
\end{lemma}

\begin{proof}
Write \(\mathcal S=\mathcal S^\eps_r(h)\), \(s^2=\mathbb E\mathcal
S^2=\sum_{e^{1000}\le\log p\le e^r}(\frac1{2p}+\frac1{8p^2})\) and
\(g^2=(r-999)/2\). By Mertens' theorem in the form
\cite[(74)]{ABR1}, \(s^2=g^2+O(1)\); in particular \(s^2\ge r/3\) for
\(r\ge r_0\). The laws of \(\mathcal S\) and
\(\mathcal G_r\) are symmetric, and replacing \(v\) by
\(-v-\Delta^{-1}\) reflects both intervals, so we may assume
\(v\ge-\Delta^{-1}/2\) if we weaken the hypothesis to \(|v|\le
cr+\Delta^{-1}\); below only \(a\le cr+1\) and \(|v|+1\le cr+2\) are
used. Let \(J=[v-\delta,v+\Delta^{-1}+\delta]\),
\(\lambda=|J|\le2r^{-4}\), \(a=\max(v-\delta,0)\) and \(\sigma=a/s^2\le
3c+1\).

\emph{Tilting.} Put \(M(\sigma)=\mathbb Ee^{\sigma\mathcal S}\) and let
\(\PP_\sigma\) have density \(e^{\sigma\mathcal S}/M(\sigma)\). By
Lemma~\ref{lem:rm}(ii), \(M(\sigma)\le e^{\sigma^2s^2/2}\). As
\(\mathcal S\ge a\) on \(J\) when \(\sigma>0\),
\[
 \PP(\mathcal S\in J)=M(\sigma)\,\mathbb E_\sigma\bigl[e^{-\sigma\mathcal
 S}\mathbf 1_J(\mathcal S)\bigr]\le e^{\sigma^2s^2/2-\sigma a}
 \PP_\sigma(\mathcal S\in J)=e^{-a^2/(2s^2)}\PP_\sigma(\mathcal S\in J),
\]
and this holds trivially when \(\sigma=0\).

\emph{Local bound.} Under \(\PP_\sigma\) the \(X^\eps_p\) are still
independent. Let \(|t|\le r^5\) and \(z=\sigma+it\). For
\(p\ge P_t:=\max(\exp(e^{1000}),(|t|+3c+1)^8)\) we have \(|z|\le
p^{1/8}\), and with \(m_p=\mathbb E(X^\eps_p)^2\in[\frac1{2p},\frac1p]\),
\(\mathbb Ee^{zX^\eps_p}=1+\frac{z^2}2m_p+O(|z|^3p^{-3/2})\). Using
\(|1+w|\le1+\Re w+|w|^2\) for \(|w|\le\frac12\), this gives
\[
 \frac{|\mathbb Ee^{zX^\eps_p}|}{\mathbb Ee^{\sigma X^\eps_p}}\le
 \frac{1+\frac{\sigma^2-t^2}2m_p+Cp^{-9/8}}{1+\frac{\sigma^2}2m_p
 -Cp^{-9/8}}\le\exp\Bigl(-\frac{t^2}{8p}+C'p^{-9/8}\Bigr).
\]
For \(p<P_t\) we use the trivial bound \(1\). Since \(\log\log P_t\le
\max(1000,\log(41\log r))\le r/2-1\) for \(r\ge r_0\), Mertens' theorem
gives \(\sum_{P_t\le p\le\exp(e^r)}1/p\ge r/3\), so the characteristic
function of \(\mathcal S\) under \(\PP_\sigma\) satisfies
\(|\varphi_\sigma(t)|\le Ce^{-t^2r/24}\) for \(|t|\le r^5\). Let
\(g_J\ge\mathbf 1_J\) be Selberg's majorant of \(J\) from \cite[Corollary~12]{Vaaler85} with bandwidth \(1/\lambda\),
whose Fourier transform \(\widehat g_J(\xi)=\int g_J(x)e^{-2\pi
ix\xi}dx\) vanishes for \(|\xi|>1/\lambda\) and satisfies
\(|\widehat g_J|\le\widehat g_J(0)=2\lambda\) (as \(g_J\ge0\)). As \(2\pi/\lambda\le
2\pi r^4\le r^5\),
\[
 \PP_\sigma(\mathcal S\in J)\le\mathbb E_\sigma g_J(\mathcal S)
 =\int_{|\xi|\le1/\lambda}\widehat g_J(\xi)\varphi_\sigma(2\pi\xi)\,d\xi
 \le2\lambda C\int_{\mathbb R}e^{-4\pi^2\xi^2r/24}\,d\xi\ll r^{-9/2}.
\]

\emph{Comparison.} If \(v\ge\delta\) then \(a\ge|v|-1\); otherwise
\(|v|\le1\). In both cases \((|v|-2)_+\le a\le cr+1\). As
\(s^2=g^2+O(1)\) and \(s^2,g^2\ge r/3\),
\(a^2|(2s^2)^{-1}-(2g^2)^{-1}|=O(c^2)\), so
\(a^2/(2s^2)\ge(|v|-2)_+^2/(2g^2)-O(c^2)\). On the other hand
\[
 \PP\bigl(\mathcal G_r\in[v,v+\Delta^{-1}]\bigr)\ge\Delta^{-1}(2\pi
 g^2)^{-1/2}e^{-(|v|+1)^2/(2g^2)}\gg r^{-9/2}e^{-(|v|+1)^2/(2g^2)},
\]
and \(((|v|+1)^2-(|v|-2)_+^2)/(2g^2)\le(6|v|+9)/(r-999)\le14c\). With
the local bound this gives \(\PP(\mathcal S\in J)\le
e^{O(c^2)}\PP(\mathcal G_r\in[v,v+\Delta^{-1}])\). Finally \(e^{-\Delta^{A-1}}+e^{-\Delta^{6A}/8}
\le2e^{-r^{76}}\), which is at most \(r^{-5}e^{-(cr+2)^2/(r-999)}\) for
\(r\ge r_0\).
\end{proof}

\subsection{The ballot estimate}
By \eqref{eq:modelfactor}, \eqref{eq:cmp1}, \eqref{eq:cmp2} and
independence, and since \(\prod_j(1+O(\Delta_j^{-A/4}))\ll1\) by
\eqref{eq:j0},
\[
 \sum_{v,\mathbf u}\|\mathfrak D_{v,\mathbf u}\|^2\ll\sum_{v,\mathbf u}
 \PP\bigl(\mathcal G_r\in[v,v+\Delta_r^{-1}],\ \mathcal N_j\in[u_j,
 u_j+\Delta_j^{-1}]\ (r<j\le k)\bigr),
\]
the sums being as in \eqref{eq:indic}, with \(\mathcal N_j\)
independent of each other and of \(\mathcal G_r\). The events on the
right are disjoint up to null sets. As in \cite[(48)]{ABR1}, with
\(\mathcal G_j=\mathcal G_r+\sum_{r<i\le j}\mathcal N_i\) and
\(\sum_j\Delta_j^{-1}\le1\), each of them is contained in the event
\(\mathcal E\) that \(\mathcal G_r-m(r)\in[L_y(r),U_y(r)+1]\),
\(\mathcal G_j\le m(j)+U_y(j)+2\) for \(r<j\le k\), and \(|\mathcal
G_k-w|\le2\). The ballot theorem \cite[Proposition~4]{ABR1} assumes a
lower barrier of slope \(20\), so we deduce the bound for
\(\PP(\mathcal E)\) from \cite[Proposition~5]{ABR1} directly.

\begin{lemma}\label{lem:ballot}
Let \(L_y(k)\le\bar w\le U_y(k)\) and \(w=m(k)+\bar w\). Then
\[
 \PP(\mathcal E)\ll y\,(U_y(k)-\bar w+1)\,e^{-k-2\bar w-(w-k)^2/k}.
\]
\end{lemma}

\begin{proof}
Let \(\psi(t)=\log(t(n-t)/n)\) for \(0<t<n\). It is smooth and concave,
\(\log\min(t,n-t)-\log2\le\psi(t)\le\log\min(t,n-t)\),
\(|\psi'(t)|\le\min(t,n-t)^{-1}\) and \(|\psi''(t)|\le2\min(t,n-t)^{-2}\).
Put \(\bar U(t)=y+10^3\psi(t)+10^3\log2+3\) for \(0<t<n\); then \(\bar U(j)\ge U_y(j)+3\) for the integers
\(r\le j\le k\), which are the only levels at which the two are compared. Put \(K=k-r\ge
n/5\). Condition on \(\mathcal G_r=v'\), where
\(v'-m(r)\in[L_y(r),U_y(r)+1]\). The walk \(\mathcal G_{r+i}-v'\),
\(0\le i\le K\), has the law of \(\sum_{l\le i}\mathcal N_l\), and on
\(\mathcal E\) it stays below \(f(i)=m(r+i)+\bar U(r+i)-v'\) for
\(1\le i\le K\) and, almost surely, ends in
\((w+i_0-v',w+i_0-v'+1]\) for some \(i_0\in\{-2,-1,0,1\}\). Write \(f(t)=g(t)+\alpha t+y'\) with
\(y'=f(0)\), \(\alpha=(f(K)-f(0))/K\) and, since \(m\) is linear,
\(g(t)=10^3(\psi(r+t)-\psi(r)-t(\psi(k)-\psi(r))/K)\). Let
\(M(t)=\min(t+1,K-t+1)\) and \(b(t)=\min(r+t,n-r-t)\); then \(b(t)\ge
\max(M(t),j_0)\) by \eqref{eq:j0}, as \(r\ge1\) and \(n-k\ge1\). We
have \(1\le y'\le2\Lambda r\), \(|\alpha|\le2\), \(g(0)=g(K)=0\),
\(g''\le0\), and, as \(\log n/K\le5\log n/n\),
\[
 |g'(t)|\le10^3\Bigl(\frac1{b(t)}+\frac{5\log n}n\Bigr)\le2000M(t)^{-3/4},
 \qquad |g''(t)|\le\frac{2000}{b(t)^2}\le\frac{2000}{j_0^{1/4}}
 M(t)^{-7/4}.
\]
Let \(\theta=\frac14\) and \(c_1^{-1}=10\Lambda+2000\), and assume
\(j_0>(2000/c_1)^4\). Then \(|g'|<c_1^{-1}M^{\theta-1}\),
\(-c_1M^{\theta-2}<g''\le0\) and \(|\alpha|<c_1^{-1}\); also
\(0<y'\le2\Lambda r<c_1^{-1}K\). The endpoint \(x'=w+i_0-v'\)
satisfies \(f(K)-x'\ge\bar U(k)-U_y(k)-1>0\) and
\(x'\ge-\Lambda d-10^3\log r-7>-c_1^{-1}K\), as \(d\le3K\). These are
the hypotheses of \cite[Proposition~5]{ABR1}, which gives
\begin{align*}
 \PP(\mathcal E\mid\mathcal G_r=v')&\ll\sum_{i_0}(y'+1)\bigl(f(K)-x'+1
 \bigr)K^{-3/2}e^{-(w+i_0-v')^2/K}\\
 &\ll y\,(U_y(k)-\bar w+1)\,k^{-3/2}\sum_{i_0}e^{-(w+i_0-v')^2/K},
\end{align*}
as \(y'+1\le3\Lambda y\) and \(f(K)-x'+1\le U_y(k)-\bar w+710\). The
density of \(\mathcal G_r\) is \((\pi(r-999))^{-1/2}e^{-v'^2/(r-999)}\),
and integrating \(e^{-(x-v')^2/K}\) against it gives
\((K/(k-999))^{1/2}e^{-x^2/(k-999)}\le e^{-x^2/k}\). Since \(|w|\le
3\Lambda k\), \(e^{-(w+i_0)^2/k}\ll e^{-w^2/k}\). Finally, with
\(\beta=\frac34\log n/n\) we have \(w=k(1-\beta)+\bar w\), whence
\[
 \frac{w^2}{k}=k-2k\beta+2\bar w+\frac{(w-k)^2}{k}.
\]
Since \(k^{-3/2}e^{2k\beta}=k^{-3/2}n^{3k/(2n)}\le(n/k)^{3/2}\ll1\), the result follows.
\end{proof}

\subsection{Conclusion}
Let \(\mathcal Q\) be as in Proposition~\ref{prop:master}. Then
\(\mathcal Q(s_h)\) lies in \(\mathcal F_N\) and involves only primes
\(>\exp(e^k)\), while each \(\mathfrak D_{v,\mathbf u}\) involves only
primes \(\le\exp(e^k)\). By \eqref{eq:indic} and
Lemma~\ref{lem:trig}(b), (c) and (a), the left side of
Proposition~\ref{prop:master} (with \((w,w+1]\subset[w,w+1]\)) is at
most
\[
 C\sum_{v,\mathbf u}\mathbb E\sup_{|h|\le2}\bigl|\mathcal
 Q(s_h)\,\mathfrak D_{v,\mathbf u}(\tau+h)\bigr|^2
 \ll(1+\log N+\log H)\,\mathbb E|\mathcal Q(\tfrac12+i\tau)|^2
 \sum_{v,\mathbf u}\|\mathfrak D_{v,\mathbf u}\|^2 ,
\]
since \(\mathcal Q\,\mathfrak D_{v,\mathbf u}\in\mathcal F_{NH}\),
\(NH\le T^{1/50}\), and, by Lemma~\ref{lem:trig}(a) with \(N^2\le
T^{1/50}\), the squared norm \(\|\cdot\|^2\) of \(\mathcal Q(s_h)\) as a
function of \(\tau+h\) is at most \(2\,\mathbb E|\mathcal Q(\tfrac12+i\tau)|^2\). By the previous subsection
and Lemma~\ref{lem:ballot}, with \(\bar w=w-m(k)\),
\(\sum\|\mathfrak D_{v,\mathbf u}\|^2\ll\PP(\mathcal E)\ll
y(U_y(k)-\bar w+1)e^{-k-2\bar w-(w-k)^2/k}\). Since \(\log H\le20e^kd^{800}\),
\((1+\log N+\log H)e^{-k}\le e^{-k}\log N+21d^{800}\), and this is
Proposition~\ref{prop:master}.

\section{Proof of Proposition~\ref{prop:shift}}\label{app:shift}

We go through Appendix~\ref{app:master} for the shifted walk. Fix
\(\Lambda\ge20\), \(A=20\) and \(r=\lceil y/4\rceil\), and let
\(\Delta_j=\min(j,n'-j)^4\), \(\delta_j=\Delta_j^{-A/2}\) and
\(Y^\sharp_j(h)=W^\sharp_j(h)-W^\sharp_{j-1}(h)\), a sum over
\(e^{\omega+j-1}<\log p\le e^{\omega+j}\). The constant \(j_0\) is fixed
by the conditions of Appendix~\ref{app:master} and the condition
\(j_0\ge r_0\) for the constant \(r_0\) of Lemma~\ref{lem:tilt-shift}
below with \(c=\Lambda+5\); and \(y_1=4j_0\), \(j_1=j_0\). As \(y\le n'\),
\(n'\ge4j_0\), and \eqref{eq:j0} holds with \(n'\) in place of \(n\).
Lemma~\ref{lem:band}, the smoothing \eqref{eq:indic} (whose proof uses
the cells and the polynomials \(\mathcal D_{\Delta,A}\) but not the
primes) and Lemma~\ref{lem:ballot} (a statement about Gaussian
variables) involve only levels, and they hold for the shifted walk with
\(n'\) in place of \(n\), the indicator in \eqref{eq:indic} now being
that of \(h\in B^{\sharp(k)}\cap C^{\sharp(k)}\),
\(W^\sharp_k(h)\in[w,w+1]\), and \(\mathfrak D_{v,\mathbf u}\) being
replaced by \(\mathfrak D^\sharp_{v,\mathbf u}\) below.

\emph{Polynomials.} The increment \(Y^\sharp_j(h)\) is a polynomial in
\(p^{\pm i\tau}\), \(p^{\pm2i\tau}\) with \(e^{\omega+j-1}<\log p\le
e^{\omega+j}\), and \(W^\sharp_r(h)\) one with \(e^\omega<\log p\le
e^{\omega+r}\). So
\[
 \mathfrak D^\sharp_{v,\mathbf u}(\tau+h)=\mathcal D_{\Delta_r,A}
 (W^\sharp_r(h)-v)\prod_{r<j\le k}\mathcal D_{\Delta_j,A}(Y^\sharp_j(h)-u_j)
\]
involves only primes \(\exp(e^\omega)<p\le\exp(e^{\omega+k})\) and lies in
\(\mathcal F_H\) with \(\log H\le2\sum_{r\le j\le
k}e^{\omega+j}\Delta_j^{10A}\). This is \(e^\omega\) times the sum
estimated in Appendix~\ref{app:master} (with \(n'\)), so \(\log H\le
20e^{\omega+k}d^{800}\) with \(d=n'-k\), and \(\log H\le10^{-6}e^n\) by
\eqref{eq:lcs}, as \(k\le n^\sharp_{\ell+1}\) and \(d<n'-n^\sharp_\ell\).
The substitution sends \(\mathfrak D^\sharp_{v,\mathbf u}\) to the same
product with
\[
 \mathcal S^\sharp_r(h)=\sum_{e^\omega<\log p\le e^{\omega+r}}X^\eps_p(h),
 \qquad
 \mathcal Y^\sharp_j(h)=\sum_{e^{\omega+j-1}<\log p\le e^{\omega+j}}
 X^\eps_p(h)
\]
in place of \(W^\sharp_r(h)\), \(Y^\sharp_j(h)\); the remark after the
definition of \(\mathcal S^\eps_r\), \(\mathcal Y^\eps_j\) applies to them,
and \eqref{eq:modelfactor} holds for them by independence. By
\eqref{eq:mertens-shift},
\(\sum_{e^{\omega+j-1}<\log p\le e^{\omega+j}}m_p\le1\), so
\eqref{eq:laplace} holds for \(\mathcal Y^\sharp_j\) and \(\mathcal
S^\sharp_r\), with \(s_r^2=\sum_{e^\omega<\log p\le e^{\omega+r}}m_p\).

\begin{lemma}\label{lem:model-shift}
For every interval \(I\), \(\PP(\mathcal Y^\sharp_j\in I)=\PP(\mathcal
N_j\in I)+O(e^{-ce^{j/2}})\), with \(\mathcal N_j\) as in
Lemma~\ref{lem:model} and \(c>0\) absolute.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~20]{ABR1}. The \(X^\eps_p\) are
independent and centred with \(|X^\eps_p|\le2p^{-1/2}\), and by
\eqref{eq:mertens-shift} the variance
\(\beta=\sum_{e^{\omega+j-1}<\log p\le e^{\omega+j}}m_p\) satisfies
\(|\beta-\frac12|\ll e^{-c_0e^{(\omega+j-1)/2}}\). The Berry--Esseen bound
\cite[Lemma~19]{ABR1} compares \(\mathcal Y^\sharp_j\) with a centred
Gaussian of variance \(\beta\) up to \(\ll\beta^{-3/2}\sum
8p^{-3/2}\ll e^{-e^{\omega+j-1}/2}\), the sum being over \(\log
p>e^{\omega+j-1}\), and Pinsker's inequality compares that Gaussian with
\(\mathcal N_j\) in total variation up to \(\ll|\beta-\frac12|^{1/2}\).
As \(\omega\ge1000\), both are \(\ll e^{-ce^{j/2}}\).
\end{proof}

\emph{Comparison with Gaussians.} The proof of \eqref{eq:cmp1} uses
\eqref{eq:laplace}, Lemma~\ref{lem:model} and levels; with
Lemma~\ref{lem:model-shift} it gives \eqref{eq:cmp1} for \(\mathcal
Y^\sharp_j\). For \eqref{eq:cmp2} we keep the Gaussian \(\mathcal G_r\)
of variance \((r-999)/2\), and the first step of the proof (the
truncation and the exponential moments, which use \eqref{eq:laplace}
with \(s_r^2\le r\le\Delta_r^{1/4}\)) is as there. Lemma~\ref{lem:tilt}
is replaced by the following.

\begin{lemma}\label{lem:tilt-shift}
Lemma~\ref{lem:tilt} holds with \(\mathcal S^\sharp_r(h)\) in place of
\(\mathcal S^\eps_r(h)\) and \(r_0\le r\le n'/2\), uniformly in
\(\omega\ge1000\), with \(r_0\) and \(C\) depending only on \(c\).
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:tilt} uses the primes in two places. First,
by \eqref{eq:mertens-shift},
\(s^2=\mathbb E(\mathcal S^\sharp_r)^2=\frac r2+O(e^{-c_0e^{\omega/2}})\),
so \(|s^2-g^2|\le C_0\) with \(g^2=(r-999)/2\) and an absolute
constant \(C_0\), and \(s^2\ge r/3\). The
rest of the tilting step uses only Lemma~\ref{lem:rm}(ii) and \(s^2\),
and the comparison step uses only \(\mathcal G_r\), \(s^2,g^2\ge r/3\)
and \(|s^2-g^2|=O(1)\), through
\(a^2|(2s^2)^{-1}-(2g^2)^{-1}|\le(cr+1)^2\cdot9C_0/(2r^2)=O(c^2)\).
Second, in the local bound, the estimate for the characteristic
function needs \(\sum1/p\ge r/3\) over the primes \(p\ge P_t\) of the
walk. Here these are the primes with \(\max(\log\log P_t,\omega)<\log\log
p\le\omega+r\) (up to the endpoint), and since \(\log\log P_t\le r/2-1\),
\eqref{eq:mertens-shift} and \cite[(74)]{ABR1} give \(\sum1/p\ge
\min(r,\,r/2+1)-O(1)\ge r/3\) for \(r\ge r_0\). The bound for the
factors with \(p\ge P_t\), the trivial bound for the others and the
majorant step do not involve the range of the primes.
\end{proof}

\emph{Conclusion.} Let \(\mathcal Q\) and \(\mathcal A\) be as in
Proposition~\ref{prop:shift}. Then \(\mathcal A\), \(\mathfrak
D^\sharp_{v,\mathbf u}\) and \(\mathcal Q\) involve pairwise disjoint
sets of primes, so, as a function of \(\tau+h\), \(\mathcal
Q(s_h)\mathfrak D^\sharp_{v,\mathbf u}(\tau+h)\) lies in \(\mathcal
F_{NH}\) and has norm \(\|\mathcal Q\|\,\|\mathfrak D^\sharp_{v,\mathbf
u}\|\) by Lemma~\ref{lem:trig}(c); and \(H_{\mathcal A}NH\le T^{1/4}\).
By \eqref{eq:indic} for the shifted walk, and Lemma~\ref{lem:sup2} with
\(\delta=e^{-\omega}\), \(F=\mathcal A\) and \(G=\mathcal Q\mathfrak
D^\sharp_{v,\mathbf u}\), the left side of
Proposition~\ref{prop:shift} is at most
\[
 C\sum_{v,\mathbf u}\mathbb E\Bigl[\mathcal A^*\sup_{|h|\le2e^{-\omega}}
 \bigl|\mathcal Q(s_h)\mathfrak D^\sharp_{v,\mathbf u}(\tau+h)\bigr|^2\Bigr]
 \ll\Phi_{\mathcal A}\bigl(1+8e^{-\omega}(\log N+\log H)\bigr)
 \|\mathcal Q\|^2\sum_{v,\mathbf u}\|\mathfrak D^\sharp_{v,\mathbf u}\|^2 ,
\]
and \(\|\mathcal Q\|^2\le2\,\mathbb E|\mathcal Q(\tfrac12+i\tau)|^2\) as in
Appendix~\ref{app:master}. By the previous steps and
Lemma~\ref{lem:ballot}, \(\sum\|\mathfrak D^\sharp_{v,\mathbf u}\|^2\ll
y(U^\sharp_y(k)-\bar w+1)e^{-k}e^{-2\bar w}\) with \(\bar
w=w-m^\sharp(k)\), and since \(e^{-\omega}\log H\le20e^kd^{800}\),
\((1+8e^{-\omega}(\log N+\log H))e^{-k}\le8e^{-\omega-k}\log
N+161d^{800}\). This is Proposition~\ref{prop:shift}.

\section{Comparison with Gaussian walks}\label{app:two}

\subsection*{Setting}

Let \((Z_p)\) be independent random variables, uniformly distributed on the unit circle, indexed by the primes, and fix
\(\varpi\in\mathbb C\) with \(|\varpi|=1\) (\(\varpi=1\) gives real parts, \(\varpi=-i\) imaginary parts, \(\varpi=i\)
their negatives). For \(h\in\mathbb R\) and a prime \(p\) put
\[
 w_p(h)=Z_p\,p^{-1/2-ih}+\tfrac12Z_p^2\,p^{-1-2ih},\qquad X_p(h)=\Re\bigl(\varpi\,w_p(h)\bigr),
\]
and for integers \(j\ge1\) let \(B_j=\{p:e^{j-1}<\log p\le e^j\}\) and \(\mathcal Y_j(h)=\sum_{p\in B_j}X_p(h)\). Put
\[
 \mathfrak s_j^2=\sum_{p\in B_j}\Bigl(\frac1{2p}+\frac1{8p^2}\Bigr),\qquad
 \rho_j(\delta)=\sum_{p\in B_j}\Bigl(\frac{\cos(\delta\log p)}{2p}+\frac{\cos(2\delta\log p)}{8p^2}\Bigr),
 \qquad V_j=\begin{pmatrix}\mathfrak s_j^2&\rho_j\\ \rho_j&\mathfrak s_j^2\end{pmatrix},
\]
with \(\rho_j=\rho_j(h-h')\) when two points \(h,h'\) are given. We use the form of Mertens' theorem
\begin{equation}\label{eq:C-mertens}
 \sum_{a<p\le b}\frac1p=\log\log b-\log\log a+O\bigl(e^{-\kappa_{\mathrm M}\sqrt{\log a}}\bigr)\qquad(2\le a\le b),
\end{equation}
with an absolute \(\kappa_{\mathrm M}>0\) \cite[(74)]{ABR1}.

\begin{lemma}\label{lem:C-cov}
For all \(h,h'\) and every \(\varpi\): \(\mathbb E X_p(h)=0\) and
\(\mathbb E X_p(h)X_p(h')=\frac{\cos(\delta\log p)}{2p}+\frac{\cos(2\delta\log p)}{8p^2}\), \(\delta=h-h'\). Hence
\((\mathcal Y_j(h),\mathcal Y_j(h'))\) is a sum of independent centred random vectors with total covariance \(V_j\).
\end{lemma}

\begin{proof}
\(\mathbb EZ_p^m=0\) for \(m\ne0\) gives \(\mathbb E w_p=0\). Write \(w=w_p(h)\), \(w'=w_p(h')\). Since
\(\Re(\varpi w)\Re(\varpi w')=\frac12\Re(w\overline{w'})+\frac12\Re(\varpi^2ww')\), and since \(ww'\) is a combination of
\(Z_p^2,Z_p^3,Z_p^4\), we get \(\mathbb E X_p(h)X_p(h')=\frac12\Re\,\mathbb E\,w\overline{w'}
=\frac12\Re\bigl(p^{-1-i\delta}+\frac14p^{-2-2i\delta}\bigr)\).
\end{proof}

\begin{lemma}[Covariances and normal approximation]\label{lem:C-two}
There is an absolute \(j_0'\ge7\) such that for \(j\ge j_0'\), \(h\ne h'\in[-2,2]\) and \(\delta=|h-h'|\), with
\(c_1=1/(2e^2\pi^2)\):
\begin{enumerate}
\item[(i)] \(|\mathfrak s_j^2-\frac12|\le Ce^{-\kappa_{\mathrm M} e^{(j-1)/2}}\le\frac1{100}\), \(\ \mathfrak s_j^2+\rho_j\ge\frac17\) and
\(c_1\min(1,(\delta e^j)^2)\le\mathfrak s_j^2-\rho_j\le\frac12(\delta e^j)^2\); in particular the smallest eigenvalue
\(\lambda_j=\mathfrak s_j^2-|\rho_j|\) of \(V_j\) satisfies \(\lambda_j\ge c_1\min(1,(\delta e^j)^2)\);
\item[(ii)] for every measurable convex set \(C\subset\mathbb R^2\),
\[
 \Bigl|\mathbb P\bigl((\mathcal Y_j(h),\mathcal Y_j(h'))\in C\bigr)-\mathbb P\bigl(\mathcal N_j\in C\bigr)\Bigr|
 \le\exp\bigl(-e^j/6\bigr),
\]
where \(\mathcal N_j\) is a centred Gaussian vector with covariance \(V_j\);
\item[(iii)] \(|\rho_j|\le3(\delta e^j)^{-1}\);
\item[(iv)] for every interval \(I\subset\mathbb R\) and every \(|h|\le2\),
\(|\mathbb P(\mathcal Y_j(h)\in I)-\mathbb P(\mathcal N^{(1)}_j\in I)|\le\exp(-e^j/6)\), where
\(\mathcal N^{(1)}_j\sim\mathcal N(0,\mathfrak s_j^2)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \eqref{eq:C-mertens}, \(\sum_{p\in B_j}1/p=1+O(e^{-\kappa_{\mathrm M} e^{(j-1)/2}})\) and
\(\sum_{p\in B_j}p^{-2}\le2e^{-e^{j-1}}\), which give the bounds for \(\mathfrak s_j^2\) and
\(\sum_{p\in B_j}1/p\ge\frac12\) for large \(j\). Dropping the nonnegative terms \((1\pm\cos(2\delta\log p))/(8p^2)\),
\[
 \mathfrak s_j^2\pm\rho_j\ge\frac12\sum_{p\in B_j}\frac{1\pm\cos(\delta\log p)}p .
\]
In the other direction, \(1-\cos x\le x^2/2\) and \(\log p\le e^j\) give
\(\mathfrak s_j^2-\rho_j\le\frac14(\delta e^j)^2\sum_{p\in B_j}(p^{-1}+p^{-2})\le\frac12(\delta e^j)^2\).
For a function \(g\) of bounded variation on \(I_j=[e^{j-1},e^j]\), partial summation against \eqref{eq:C-mertens} gives
\begin{equation}\label{eq:C-ps}
 \sum_{p\in B_j}\frac{g(\log p)}p=\int_{I_j}g(x)\,\frac{dx}x
 +O\Bigl(\bigl(\|g\|_\infty+\mathrm{TV}_{I_j}(g)\bigr)e^{-\kappa_{\mathrm M} e^{(j-1)/2}}\Bigr).
\end{equation}
\emph{Case \(\delta e^j\le\pi\).} Since \(1-\cos x\ge(2/\pi^2)x^2\) for \(|x|\le\pi\) and
\(e^{j-1}<\log p\le e^j\),
\(\mathfrak s_j^2-\rho_j\ge\pi^{-2}(\delta e^{j-1})^2\sum_{p\in B_j}1/p\ge(\delta e^j)^2/(2e^2\pi^2)\).
For the other sign, \(1+\cos(\delta\log p)\ge1\) when \(\log p\le e^j/2\), so by \eqref{eq:C-mertens}
\(\mathfrak s_j^2+\rho_j\ge\frac12\sum_{e^{j-1}<\log p\le e^j/2}1/p=\frac12\log(e/2)+o(1)\ge0.15\).
\emph{Case \(\delta e^j>\pi\).} Apply \eqref{eq:C-ps} with \(g(x)=1\pm\cos(\delta x)\), for which
\(\|g\|_\infty+\mathrm{TV}(g)\le2+\delta e^j\le2+4e^j\), so the error is \(o(1)\). The main term is
\(1\pm G(\delta e^{j-1})\) with \(G(a)=\int_a^{ea}\cos z\,dz/z\). For every \(a>0\), integration by parts,
\(G(a)=[\sin z/z]_a^{ea}+\int_a^{ea}\sin z\,dz/z^2\), gives
\begin{equation}\label{eq:C-G}
 |G(a)|\le\frac1{ea}+\frac1a+\Bigl(\frac1a-\frac1{ea}\Bigr)=\frac2a ,
\end{equation}
which is at most \(\frac23\) for \(a\ge3\). On \([\pi/e,3]\), \(aG'(a)=\cos(ea)-\cos a\) vanishes only at
\(a=2\pi/(e+1)\), since \(\cos(ea)=\cos a\) forces \(a\in\frac{2\pi}{e-1}\mathbb Z\cup\frac{2\pi}{e+1}\mathbb Z\). So
the maximum of \(|G|\) over \([\pi/e,3]\) is attained at \(\pi/e\), \(2\pi/(e+1)\) or \(3\), where the values of \(G\) are
\(-0.3324\), \(-0.6646\) and \(-0.0014\), respectively, to within \(10^{-4}\).
Indeed, integrating the Taylor polynomial of \(\cos z\) through degree \(32\) against \(dz/z\)
gives \(1+\sum_{m=1}^{16}(-1)^m((ea)^{2m}-a^{2m})/(2m(2m)!)\)
with error at most \(9^{34}/(34\cdot34!)<10^{-6}\), since \(ea<9\). Hence \(|G(a)|<0.67\) for all \(a\ge\pi/e\). So \(\mathfrak s_j^2\pm\rho_j\ge\frac12(0.33-o(1))\ge0.15\).
In both cases \(\mathfrak s_j^2+\rho_j\ge0.15>\frac17\ge c_1\) and \(\mathfrak s_j^2-\rho_j\ge c_1\min(1,(\delta e^j)^2)\).

(ii) By (i), \(V_j\) is positive definite. The vectors \(x_p=V_j^{-1/2}(X_p(h),X_p(h'))\), \(p\in B_j\), are
independent and centred, and by Lemma~\ref{lem:C-cov} their covariances add up to the identity. The image of a convex
set under \(V_j^{-1/2}\) is convex, so the multivariate Berry--Esseen theorem of Rai\v{c} \cite[Theorem~1.1]{Raic}
bounds the left-hand side by \((42\cdot2^{1/4}+16)\sum_{p\in B_j}\mathbb E|x_p|^3\le66\sum_{p\in B_j}\mathbb E|x_p|^3\).
With \(e_\pm=(1,\pm1)/\sqrt2\), the eigenvectors of \(V_j\) for \(\mathfrak s_j^2\pm\rho_j\),
\[
 |x_p|^2=\frac{(X_p(h)+X_p(h'))^2}{2(\mathfrak s_j^2+\rho_j)}+\frac{(X_p(h)-X_p(h'))^2}{2(\mathfrak s_j^2-\rho_j)}.
\]
Now \(|X_p(h)|\le|w_p(h)|\le p^{-1/2}+\frac12p^{-1}\le1.36\,p^{-1/2}\), and, as \(|1-e^{ix}|\le\min(2,|x|)\),
\begin{align*}
 |X_p(h)-X_p(h')|&\le|w_p(h)-w_p(h')|\le p^{-1/2}\min(2,\delta\log p)+p^{-1}\min(1,\delta\log p)\\
 &\le2.71\,p^{-1/2}\min(1,\delta e^j)
\end{align*}
for \(p\in B_j\). With (i), \(|x_p|^2\le(3.72\cdot7+3.68/c_1)/p\le563/p\) deterministically, uniformly in
\(\delta\): the factor \(\min(1,\delta e^j)^2\) in the second numerator cancels the one in the lower bound for
\(\mathfrak s_j^2-\rho_j\). Hence the left-hand side is at most
\(66\cdot563^{3/2}\sum_{m>\exp(e^{j-1})}m^{-3/2}\le66\cdot13359\cdot2.1\,e^{-e^{j-1}/2}\le e^{-e^j/6}\) for
\(j\ge7\) (at \(j=7\) the ratio of the two sides is \(66\cdot13359\cdot2.1\,e^{-e^6/2+e^7/6}<0.012\), and it
decreases in \(j\)).

(iii) If \(\delta e^j\le3\), then \(|\rho_j|\le\mathfrak s_j^2\le1\le3(\delta e^j)^{-1}\). Otherwise apply
\eqref{eq:C-ps} with \(g(x)=\cos(\delta x)\), for which \(\|g\|_\infty+\mathrm{TV}(g)\le1+\delta e^j\le1+4e^j\). The main
term is \(G(\delta e^{j-1})\), so by \eqref{eq:C-G} and \(\sum_{p\in B_j}p^{-2}\le2e^{-e^{j-1}}\),
\[
 |\rho_j|\le\frac12\cdot\frac2{\delta e^{j-1}}+C(1+4e^j)e^{-\kappa_{\mathrm M} e^{(j-1)/2}}+\frac14e^{-e^{j-1}}
 \le\frac e{\delta e^j}+\frac1{100\,e^j}\le\frac3{\delta e^j},
\]
for \(j\ge j_0'\), since \(\delta\le4\) and \(3-e>4/100\).

(iv) The variables \(x_p=X_p(h)/\mathfrak s_j\), \(p\in B_j\), are independent and centred, their variances add up to
\(1\) (Lemma~\ref{lem:C-cov} with \(h'=h\)), and \(|x_p|\le1.36\,p^{-1/2}/0.7\le1.95\,p^{-1/2}\), as
\(\mathfrak s_j^2\ge0.49\) by (i). Rai\v{c}'s theorem in dimension \(1\), with constant \(42+16=58\), bounds the
left-hand side by \(58\cdot1.95^3\sum_{m>\exp(e^{j-1})}m^{-3/2}\le58\cdot7.42\cdot2.1\,e^{-e^{j-1}/2}\le e^{-e^j/6}\)
for \(j\ge7\).
\end{proof}

\subsection*{Cell sums}

The absolute constants \(n_*\) of Lemmas~\ref{lem:C-cells} and~\ref{lem:C-low} and of
Proposition~\ref{prop:C-comp} below may be taken equal; they are not the \(n_*\) of Section~\ref{sec:meso}.
Fix integers \(n_0<n_{\mathcal L}<n\) with \(n-n_{\mathcal L}\ge n_0\ge6\), and put
\(\Delta_j=(\min(j,n-j))^4\) for \(n_0<j\le n_{\mathcal L}\), as in \cite{ABR2}. Each value \(m=\min(j,n-j)\ge n_0\) is
taken for at most two \(j\), so, the sums being over \(n_0<j\le n_{\mathcal L}\),
\begin{equation}\label{eq:C-sums}
 \sum_j\Delta_j^{-1}\le2\sum_{m\ge n_0}m^{-4}\le n_0^{-3},\qquad \sum_j\Delta_j^{-2}\le n_0^{-7},\qquad
 \sum_j\Delta_j^{-3}\le n_0^{-11}.
\end{equation}
Let \(A=10\) and let \(D^\pm_j=\mathcal D^\pm_{\Delta_j,A}\) be the polynomials of \cite[Lemma~3]{ABR2}. As in the proof
of that lemma, \(D^\pm_j\) is the Taylor polynomial
\(\sum_{r\le\Delta_j^{10A}}\frac{(2\pi ix)^r}{r!}\int\xi^r\widehat{G^\pm}(\xi)\,d\xi\) of a function \(G^\pm\) with
\(\int|\xi|^r|\widehat{G^\pm}(\xi)|\,d\xi\le2\Delta_j^{2A(r+1)}\) (for \(D^+_j\) see \cite[(28), (29)]{ABR1}; for
\(D^-_j\), the proof of \cite[Lemma~3]{ABR2}); hence
\begin{equation}\label{eq:C-Dexp}
 |D^\pm_j(x)|\le2\Delta_j^{2A}\exp\bigl(2\pi\Delta_j^{2A}|x|\bigr)\qquad(x\in\mathbb R).
\end{equation}
These polynomials satisfy, for \(|x|\le\Delta_j^{6A}\),
\begin{gather}
 \begin{gathered}
 \mathbf 1(x\in[0,\Delta_j^{-1}])\le(1+Ce^{-\Delta_j^{A-1}})|D^+_j(x)|^2,\\
 |D^+_j(x)|^2\le\mathbf 1\bigl(x\in[-\Delta_j^{-A/2},\Delta_j^{-1}+\Delta_j^{-A/2}]\bigr)+Ce^{-\Delta_j^{A-1}},
 \end{gathered}
 \label{eq:C-Dplus}\\
 \begin{gathered}
 \mathbf 1(x\in[0,\Delta_j^{-1}])\ge|D^-_j(x)|^2-Ce^{-\Delta_j^{A-1}},\\
 |D^-_j(x)|^2\ge(1-Ce^{-\Delta_j^{A-1}})\,\mathbf 1\bigl(x\in[\Delta_j^{-A/2},\Delta_j^{-1}-\Delta_j^{-A/2}]\bigr).
 \end{gathered}
 \label{eq:C-Dminus}
\end{gather}
The first inequality in \eqref{eq:C-Dplus} and the second in \eqref{eq:C-Dminus} hold for all real \(x\), since
\(\mathbf 1(x\in[0,\Delta_j^{-1}])\) vanishes for \(|x|>\Delta_j^{6A}\).

Fix also \(d\in\{1,2\}\), an integer \(\ell\) with \(n_0<\ell\le n_{\mathcal L}\), and put \(J=\{j:n_0<j\le\ell\}\).
Let \(a_k\le b_k\) (\(k\in J\)) be real numbers with
\begin{equation}\label{eq:C-ubound}
 \max(|a_{n_0+1}|,|b_{n_0+1}|)\le100\Delta_{n_0+1}^{1/4},\qquad
 \max(|b_j-a_{j-1}|,|a_j-b_{j-1}|)\le100\Delta_j^{1/4}\quad(n_0+1<j\le\ell).
\end{equation}
For an offset \(\theta=(\theta^{(i)}_j)_{j\in J,\,i\le d}\in\Theta=\prod_{j\in J}[0,\Delta_j^{-1})^d\), let
\(I_\theta\) be the set of tuples \(u=(u^{(i)}_j)_{j\in J,\,i\le d}\) with
\(u^{(i)}_j\in\theta^{(i)}_j+\Delta_j^{-1}\mathbb Z\) and \(\sum_{n_0<j\le k}u^{(i)}_j\in[a_k,b_k]\) for all \(k\in J\)
and \(i\le d\). Since \(u^{(i)}_{n_0+1}\in[a_{n_0+1},b_{n_0+1}]\) and \(u^{(i)}_j\in[a_j-b_{j-1},\,b_j-a_{j-1}]\) for
\(j>n_0+1\), \eqref{eq:C-ubound} gives \(|u^{(i)}_j|\le100\Delta_j^{1/4}\) for all \(u\in I_\theta\). Let
\(h_1,\dots,h_d\in[-2,2]\), distinct if \(d=2\), write \(u_j=(u^{(1)}_j,\dots,u^{(d)}_j)\), and put
\[
 E_j(u_j)=\mathbb E\Bigl|\prod_{i\le d}D^+_j\bigl(\mathcal Y_j(h_i)-u^{(i)}_j\bigr)\Bigr|^2 .
\]
Finally let \(t_j=\Delta_j^{-3}\); let \(\sigma_j=\Delta_j^{-7/2}\) if \(d=2\) and \(|h_1-h_2|\le e^{-n_0}\), and
\(\sigma_j=0\) otherwise; and let \(V^{(1)}_j=\mathfrak s_j^2\) and \(V^{(2)}_j=V_j\), with \(\rho_j=\rho_j(h_1-h_2)\).

\begin{lemma}[Cell sums]\label{lem:C-cells}
There is an absolute \(n_*\) such that for \(n_0\ge n_*\), every \(\varpi\) and all data as above,
\[
 \frac1{|\Theta|}\int_\Theta\sum_{u\in I_\theta}\prod_{j\in J}E_j(u_j)\,d\theta
 \le\bigl(1+7n_0^{-7}\bigr)\,
 \mathbb P\bigl(\mathcal G^{(i)}_k\in[a_k-n_0^{-3},\,b_k+2n_0^{-3}]\text{ for all }k\in J,\ i\le d\bigr),
\]
where \(\mathcal G^{(i)}_k=\sum_{n_0<j\le k}\xi^{(i)}_j\), and the vectors \(\xi_j=(\xi^{(1)}_j,\dots,\xi^{(d)}_j)\),
\(j\in J\), are independent centred Gaussian with covariance \(V^{(d)}_j+\sigma_j^2I\).
\end{lemma}

\begin{proof}
\emph{Step 1 (one cell).} Let \(R_s(u_j)=\prod_{i\le d}[u^{(i)}_j-s,\,u^{(i)}_j+\Delta_j^{-1}+s]\subset\mathbb R^d\) and
\(s_j=\Delta_j^{-A/2}=\Delta_j^{-5}\). We follow \cite[(48), (49), (54)]{ABR2}. On the event
\(|\mathcal Y_j(h_i)-u^{(i)}_j|\le\Delta_j^{6A}\) (\(i\le d\)), \eqref{eq:C-Dplus} gives
\(\prod_i|D^+_j(\mathcal Y_j(h_i)-u^{(i)}_j)|^2\le\mathbf 1_{R_{s_j}(u_j)}+3Ce^{-\Delta_j^{A-1}}\). For every \(\varpi\),
\(\mathbb Ee^{\lambda\mathcal Y_j}\le e^{1.2\lambda^2}\) by Hoeffding's lemma, as \(X_p\) is centred with
\(|X_p|\le1.36p^{-1/2}\) and \(\sum_{p\in B_j}1/p\le\frac54\). With \eqref{eq:C-Dexp} and \(|u|\le100\Delta_j^{1/4}\)
this gives \(\mathbb E|D^+_j(\mathcal Y_j-u)|^6\le128\Delta_j^{12A}\exp(12\pi\Delta_j^{2A}|u|+1.2(12\pi)^2\Delta_j^{4A})
\le e^{\Delta_j^{5A}}\), and, taking \(\lambda=10\),
\(\mathbb P(|\mathcal Y_j-u|>\Delta_j^{6A})\le2e^{120+10|u|-10\Delta_j^{6A}}\le e^{-2\Delta_j^{6A}}\), for
\(\Delta_j\) large; this holds at each \(h_i\). By H\"older's inequality (exponents \(3,3,3\) if \(d=2\) and \(3,\frac32\)
if \(d=1\)), the complement of the event contributes at most \(e^{-\Delta_j^{6A}/2}\). So
\(E_j(u_j)\le\mathbb P((\mathcal Y_j(h_i))_{i\le d}\in R_{s_j}(u_j))+r_j\) with \(r_j\le C'e^{-\Delta_j^{A-1}}\).

\emph{Step 2 (Gaussian).} \(R_{s_j}\) is convex and \(j>n_0\ge j_0'\), so by Lemma~\ref{lem:C-two}(ii) if \(d=2\), and
(iv) if \(d=1\), \(E_j(u_j)\le\mathbb P(\mathcal N_j\in R_{s_j}(u_j))+r_j+e^{-e^j/6}\), where \(\mathcal N_j\) is centred
Gaussian with covariance \(V^{(d)}_j\).

\emph{Step 3 (perturbation).} Let \(Q_j(u_j)=\mathbb P(\xi_j\in R_{t_j}(u_j))\). If \(\sigma_j=0\) then
\(R_{s_j}\subset R_{t_j}\) gives \(\mathbb P(\mathcal N_j\in R_{s_j})\le Q_j\). If \(\sigma_j>0\) (so \(d=2\)), write
\(\xi_j=\mathcal N_j+\sigma_jG\) with \(G\) a standard Gaussian vector independent of \(\mathcal N_j\). Since
\(t_j-s_j\ge\frac12\sigma_j\Delta_j^{1/2}\) and \(\mathbb P(|G_1|>x)\le2e^{-x^2/2}\),
\[
 Q_j\ge\mathbb P\bigl(\mathcal N_j\in R_{s_j},\ |\sigma_jG_1|,|\sigma_jG_2|\le t_j-s_j\bigr)
 \ge\bigl(1-2e^{-\Delta_j/8}\bigr)^2\,\mathbb P(\mathcal N_j\in R_{s_j}).
\]

\emph{Step 4 (floor).} The covariance \(W_j=V^{(d)}_j+\sigma_j^2I\) has largest eigenvalue at most \(3\). Its smallest
eigenvalue \(\lambda(W_j)\) is at least \(0.49\) if \(d=1\); at least \(\sigma_j^2=\Delta_j^{-7}\) if \(\sigma_j>0\); and
equal to \(\lambda_j\ge c_1\) if \(d=2\) and \(\sigma_j=0\), since then \(|h_1-h_2|>e^{-n_0}\) and \(j\ge n_0+1\), so
\(\delta e^j>e\) in Lemma~\ref{lem:C-two}(i). Every point \(z\) of \(R_{t_j}(u_j)\) has
\(|z|^2\le d(101\Delta_j^{1/4})^2\le20402\,\Delta_j^{1/2}\), and the box has volume at least \(\Delta_j^{-d}\). Bounding
the Gaussian density from below on the box (\(c_1<0.98\)),
\[
 Q_j(u_j)\ge\frac{\Delta_j^{-2}}{6\pi}\exp\Bigl(-\frac{10201\,\Delta_j^{1/2}}{\lambda(W_j)}\Bigr)
 \ge\frac{\Delta_j^{-2}}{6\pi}\exp\bigl(-10201\max(\Delta_j^{15/2},\Delta_j^{1/2}/c_1)\bigr).
\]
Since \(\Delta_j\le j^4\), this is at least \(\Delta_j^{10}(r_j+e^{-e^j/6})\) once \(\Delta_j\) exceeds an absolute
constant and \(j\ge165\) (\(e^j/6\ge10201j^{30}+48\log j+5\) holds at \(j=165\), and for \(j\ge165\) the logarithmic derivative of
the right side is less than \(1\)). Steps~1--4 give
\[
 E_j(u_j)\le\bigl(1+5e^{-\Delta_j/8}+\Delta_j^{-10}\bigr)\,Q_j(u_j)\le\bigl(1+2\Delta_j^{-10}\bigr)\,Q_j(u_j),
\]
for all \(u_j\) with \(|u^{(i)}_j|\le100\Delta_j^{1/4}\), uniformly in the points, \(\varpi\) and the offset.

\emph{Step 5 (averaging the offsets).} For nonnegative \(F\) on \(\mathbb R\),
\(\Delta_j\int_0^{\Delta_j^{-1}}\sum_{u\in\theta+\Delta_j^{-1}\mathbb Z}F(u)\,d\theta=\Delta_j\int_{\mathbb R}F(u)\,du\).
Applying this in each of the \(d|J|\) coordinates (Fubini, all terms nonnegative) and writing \(\mathbf 1_I\) for the
constraint \(\sum_{n_0<j\le k}u^{(i)}_j\in[a_k,b_k]\) for all \(k\in J\), \(i\le d\),
\[
 \frac1{|\Theta|}\int_\Theta\sum_{u\in I_\theta}\prod_{j\in J}Q_j(u_j)\,d\theta
 =\mathbb E\Bigl[\int\mathbf 1_I(u)\prod_{j\in J}\Delta_j^d\prod_{i\le d}\mathbf 1\bigl(u^{(i)}_j\in J_j(\xi^{(i)}_j)\bigr)\,du\Bigr],
\]
with \(J_j(x)=[x-\Delta_j^{-1}-t_j,\,x+t_j]\), since \(\xi_j\in R_{t_j}(u_j)\) if and only if
\(u^{(i)}_j\in J_j(\xi^{(i)}_j)\) for all \(i\). If \(u^{(i)}_j\in J_j(\xi^{(i)}_j)\) for all \(j\) and
\(\sum_{j\le k}u^{(i)}_j\in[a_k,b_k]\), then
\(\mathcal G^{(i)}_k\in[a_k-\sum_jt_j,\,b_k+\sum_j(\Delta_j^{-1}+t_j)]\subset[a_k-n_0^{-3},b_k+2n_0^{-3}]\) by
\eqref{eq:C-sums}. Bounding \(\mathbf 1_I\) by this event and integrating out \(u\) gives at most
\(\prod_j\bigl(\Delta_j(\Delta_j^{-1}+2t_j)\bigr)^d\) times the probability in the lemma. Together with Step~4 the
left-hand side of the lemma is at most \(\prod_j(1+2\Delta_j^{-10})(1+2\Delta_j^{-2})^d\) times this probability, and
\(\sum_j(2\Delta_j^{-10}+4\Delta_j^{-2})\le6n_0^{-7}\) by \eqref{eq:C-sums}, so the product is at most
\(e^{6n_0^{-7}}\le1+7n_0^{-7}\).
\end{proof}

\begin{remark}
The offsets and the perturbation take the place of two steps at the end of the proof of
\cite[Proposition~8]{ABR2}, which treat one cell at a time: the removal of the overspill ``as in \cite[(40)]{ABR2}'',
which compares the Gaussian probability of the enlarged cell \(R_{s_j}(u_j)\) with that of the cell, and the
absorption of the additive error \(O(e^{-\Delta_j^{A-1}})\), which uses a lower bound for the Gaussian probability of
the cell. When \(|h_1-h_2|\le e^{-n_0}\) and \(j<\log|h_1-h_2|^{-1}\), the covariance \(V_j\) can be nearly degenerate:
writing \(\mathcal N_j=(N_1,N_2)\), the half-difference \(D=(N_2-N_1)/2\) has standard deviation
\(\tau_j\le|h_1-h_2|e^j/2\) by Lemma~\ref{lem:C-two}(i), which for the closest pairs of the grid of \cite{ABR2}
(\(|h_1-h_2|=e^{-(n-2n_0)}\)) and \(j=n_0+1\) is of order \(e^{-n+3n_0}\), while the half-sum \(B=(N_1+N_2)/2\) is
independent of \(D\) with variance of order \(1\). The Gaussian probabilities of a cell and of its enlargement are then
not comparable for cells near the diagonal, and are tiny for cells separated from the diagonal by a gap large compared
with \(\tau_j\). For example, with \(\epsilon=\Delta_j^{-1}\), the cell \([0,\epsilon]\times[\epsilon,2\epsilon]\)
forces \(|B-\epsilon|\le D\) and has probability \(O(\tau_j)\), while its enlargement contains
\(\{|B-\epsilon|\le s_j/2,\ |D|\le s_j/2\}\), of probability \(\gg s_j\) when \(\tau_j\le s_j\); and the cell
\([0,\epsilon]\times[1,1+\epsilon]\) forces \(D\ge(1-\epsilon)/2\), so its probability is at most
\(\exp(-(1-\epsilon)^2/(8\tau_j^2))\). Averaging over the offsets (Step~5) removes the need for the first comparison,
and the perturbation \(\sigma_j\) (Steps~3--4) supplies the lower bound needed for the second, at the price of replacing
\(\mathfrak s_j^2\) by \(\mathfrak s_j^2+\sigma_j^2\) in the comparison walk; Lemma~\ref{lem:C-case3} shows that the
second-moment bound for these pairs tolerates this. For \(|h_1-h_2|>e^{-n_0}\) no perturbation is made.
\end{remark}

For the lower bound we use the polynomials \(D^-_j\), in dimension \(d=1\). For \(j\in J\), \(|h|\le2\) and real \(u\)
put \(R_j=\Delta_j^{6A}\), \(q_j=\lceil R_j\rceil\), \(s_j=\Delta_j^{-A/2}\),
\[
 m_j(u)=\mathbb P\bigl(\mathcal N^{(1)}_j-u\in[s_j,\Delta_j^{-1}-s_j]\bigr),\qquad
 w_j(u)=\mathbb E\bigl|D^-_j(\mathcal Y_j(h)-u)\bigr|^2,
\]
\[
 \hat e_j(u)=Ce^{-\Delta_j^{A-1}}+\mathbb E\Bigl[\bigl|D^-_j(\mathcal Y_j(h)-u)\bigr|^2
 \Bigl(\frac{\mathcal Y_j(h)-u}{R_j}\Bigr)^{2q_j}\Bigr],
\]
with \(C\) as in \eqref{eq:C-Dminus}.

\begin{lemma}[Lower cell sums]\label{lem:C-low}
There is an absolute \(n_*\) such that the following holds for \(n_0\ge n_*\), every \(\varpi\), \(d=1\), \(|h|\le2\)
and data as above.
\begin{enumerate}
\item[(i)] For \(j\in J\) and \(|u|\le100\Delta_j^{1/4}\): \(w_j(u)\ge(1-\Delta_j^{-10})\,m_j(u)\) and
\(\hat e_j(u)\le\Delta_j^{-10}\,m_j(u)\).
\item[(ii)] \(\displaystyle\frac1{|\Theta|}\int_\Theta\sum_{u\in I_\theta}\prod_{j\in J}m_j(u_j)\,d\theta
\ge\bigl(1-n_0^{-15}\bigr)\,\mathbb P\bigl(\mathcal G_k\in[a_k+n_0^{-3},\,b_k]\text{ for all }k\in J\bigr)\), where
\(\mathcal G_k=\sum_{n_0<j\le k}\mathcal N^{(1)}_j\) with independent \(\mathcal N^{(1)}_j\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The interval \(u+[s_j,\Delta_j^{-1}-s_j]\) has length at least \(\Delta_j^{-1}/2\) and lies in
\([-101\Delta_j^{1/4},101\Delta_j^{1/4}]\), and \(\mathfrak s_j^2\in[0.49,0.51]\), so
\begin{equation}\label{eq:C-mfloor}
 m_j(u)\ge\frac{\Delta_j^{-1}}2\cdot\frac1{\sqrt{2\pi\cdot0.51}}\exp\Bigl(-\frac{10201\,\Delta_j^{1/2}}{0.98}\Bigr)
 \ge\exp\bigl(-10500\,\Delta_j^{1/2}\bigr)
\end{equation}
for \(\Delta_j\) large. By the second inequality of \eqref{eq:C-Dminus}, valid for all real \(x\),
\(w_j(u)\ge(1-Ce^{-\Delta_j^{A-1}})\,\mathbb P(\mathcal Y_j(h)-u\in[s_j,\Delta_j^{-1}-s_j])\), and by
Lemma~\ref{lem:C-two}(iv) this probability is at least \(m_j(u)-e^{-e^j/6}\). As \(\Delta_j\le j^4\),
\(e^{-e^j/6}\le\Delta_j^{-11}\exp(-10500\Delta_j^{1/2})\le\Delta_j^{-11}m_j(u)\) for \(j\ge20\); this gives the first
inequality. For the second, write \(x=\mathcal Y_j(h)-u\). By \eqref{eq:C-Dexp} and
\(\mathbb Ee^{\lambda|\mathcal Y_j|}\le2e^{1.2\lambda^2}\) (Step~1 of Lemma~\ref{lem:C-cells}),
\(\mathbb E|D^-_j(x)|^4\le32\Delta_j^{8A}e^{8\pi\Delta_j^{2A}|u|+1.2(8\pi)^2\Delta_j^{4A}}\le e^{\Delta_j^{5A}}\). The same
bound gives \(\mathbb E\mathcal Y_j^{2m}\le(2m)!\,\lambda^{-2m}\,2e^{1.2\lambda^2}\le2(13.1m)^m\) for integers
\(m\ge1\), taking \(\lambda^2=m/1.2\). With \(m=2q_j\le4R_j\),
\[
 \mathbb E\Bigl(\frac x{R_j}\Bigr)^{4q_j}\le\frac{2^{4q_j}}{R_j^{4q_j}}\Bigl(2(26.2q_j)^{2q_j}+(100\Delta_j^{1/4})^{4q_j}\Bigr)
 \le16^{q_j}\Bigl(2\Bigl(\frac{53}{R_j}\Bigr)^{2q_j}+\Bigl(\frac{100\Delta_j^{1/4}}{R_j}\Bigr)^{4q_j}\Bigr)\le e^{-2q_j}
\]
for \(\Delta_j\) large. By the Cauchy--Schwarz inequality,
\(\hat e_j(u)\le Ce^{-\Delta_j^{A-1}}+e^{\Delta_j^{5A}/2}e^{-q_j}\le2Ce^{-\Delta_j^{A-1}}\), which by
\eqref{eq:C-mfloor} is at most \(\Delta_j^{-10}m_j(u)\) for \(\Delta_j\) large.

(ii) By Fubini's theorem, as in Step~5 of Lemma~\ref{lem:C-cells}, the left-hand side equals
\[
 \mathbb E\Bigl[\int\mathbf 1_I(u)\prod_{j\in J}\Delta_j\,\mathbf 1\bigl(u_j\in\mathcal N^{(1)}_j-[s_j,\Delta_j^{-1}-s_j]\bigr)\,du\Bigr].
\]
If \(u_j\in\mathcal N^{(1)}_j-[s_j,\Delta_j^{-1}-s_j]\) for all \(j\), then
\(\sum_{j\le k}u_j\in[\mathcal G_k-\sum_j\Delta_j^{-1},\mathcal G_k]\subset[\mathcal G_k-n_0^{-3},\mathcal G_k]\) by
\eqref{eq:C-sums}. So on the event \(\mathcal G_k\in[a_k+n_0^{-3},b_k]\) for all \(k\in J\) we have \(\mathbf 1_I=1\)
on the whole box, and the integral equals \(\prod_j\Delta_j(\Delta_j^{-1}-2s_j)=\prod_j(1-2\Delta_j^{-4})\ge1-n_0^{-15}\),
by \eqref{eq:C-sums}-type summation \(\sum_j2\Delta_j^{-4}\le4\sum_{m\ge n_0}m^{-16}\le n_0^{-15}\).
\end{proof}

We also use the elementary inequality, for real \(b_j,e_j\ge0\) (\(j\) in a finite set),
\begin{equation}\label{eq:C-tele}
 \prod_j\max(0,b_j-e_j)\ge\prod_jb_j-\sum_ie_i\prod_{j\ne i}b_j .
\end{equation}
Indeed, if \(b_i<e_i\) for some \(i\), the right side is at most \((b_i-e_i)\prod_{j\ne i}b_j\le0\). Otherwise
\(c_j=b_j-e_j\in[0,b_j]\), and \(\prod_jb_j-\prod_jc_j=\sum_i\bigl(\prod_{j<i}c_j\bigr)e_i\bigl(\prod_{j>i}b_j\bigr)\le
\sum_ie_i\prod_{j\ne i}b_j\).

\subsection*{The arithmetic walk}

For \(\tau\) uniform on \([T,2T]\) let \(Y_j(h)=\Re\bigl(\varpi\sum_{p\in B_j}(p^{-1/2-i(\tau+h)}
+\frac12p^{-1-2i(\tau+h)})\bigr)\) and \(S_k(h)=\sum_{n_0<j\le k}Y_j(h)\). We use the mean-value input:
\textbf{(MV)} if \(F(t)=\sum_{(a,b)}c(a,b)(a/b)^{it}\), the sum over coprime \(a,b\le H\), then
\(\frac1T\int_T^{2T}|F|^2=(1+O(H^2/T))\sum|c(a,b)|^2\), and \(\sum|c(a,b)|^2=\mathbb E|F_Z|^2\), where \(F_Z\) is
obtained by \(p^{-it}\mapsto Z_p\) (a consequence of the mean value theorem of Montgomery and Vaughan, proved in the
main text). Barriers \(L_k\le U_k\) (\(n_0<k\le n_{\mathcal L}\)) are called \emph{admissible} if
\begin{equation}\label{eq:C-bar}
 \begin{gathered}
 \max(|L_{n_0+1}|,|U_{n_0+1}|)\le100\Delta_{n_0+1}^{1/4}-2,\\
 \max(|U_j-L_{j-1}|,|L_j-U_{j-1}|)\le100\Delta_j^{1/4}-2\quad(n_0+1<j\le n_{\mathcal L}).
 \end{gathered}
\end{equation}
Then \eqref{eq:C-ubound} holds, for every \(\ell\), for all \(a_k\in[L_k-1,L_k+1]\) and \(b_k\in[U_k-1,U_k+1]\).

\begin{proposition}[Comparison]\label{prop:C-comp}
There is an absolute \(n_*\) such that the following holds for \(n_0\ge n_*\), \(n=\lfloor\log\log T\rfloor\),
\(n-n_{\mathcal L}\ge n_0\), every \(\varpi\) and admissible barriers. Put \(\eta=2n_0^{-3}\), and let \(\mathcal G\)
be the walk of Lemma~\ref{lem:C-low}(ii) (independent steps \(\mathcal N(0,\mathfrak s_j^2)\), \(\mathcal G_{n_0}=0\)).
\begin{enumerate}
\item[(a)] For \(h\ne h'\in[-2,2]\), with \((\mathcal G^{(1)},\mathcal G^{(2)})\) the walk of
Lemma~\ref{lem:C-cells} for \(d=2\), \((h_1,h_2)=(h,h')\) and \(\ell=n_{\mathcal L}\),
\begin{multline*}
 \mathbb P\bigl(S_k(h),S_k(h')\in[L_k,U_k]\ \forall\,n_0<k\le n_{\mathcal L}\bigr)\\
 \le\bigl(1+8n_0^{-7}\bigr)\,
 \mathbb P\bigl(\mathcal G^{(1)}_k,\mathcal G^{(2)}_k\in[L_k-\eta,U_k+\eta]\ \forall\,n_0<k\le n_{\mathcal L}\bigr).
\end{multline*}
\item[(b)] Let \(|h|\le2\), \(n_0\le\ell\le n_{\mathcal L}\), and let \(\mathcal Q(s)=\sum_{m\le M}q_mm^{-s}\) be a
Dirichlet polynomial with \(M\le\exp(e^n/100)\), supported on integers all of whose prime factors exceed
\(\exp(e^\ell)\); put \(\|\mathcal Q\|^2=\sum_m|q_m|^2/m\) and \(s_h=\frac12+i(\tau+h)\). Then
\begin{multline*}
 \mathbb E\bigl[|\mathcal Q(s_h)|^2\,\mathbf 1\bigl(S_k(h)\in[L_k,U_k],\ n_0<k\le\ell\bigr)\bigr]\\
 \le\bigl(1+8n_0^{-7}\bigr)\,\|\mathcal Q\|^2\,\mathbb P\bigl(\mathcal G_k\in[L_k-\eta,U_k+\eta],\ n_0<k\le\ell\bigr),
\end{multline*}
where for \(\ell=n_0\) the indicator and the probability are \(1\).
\item[(c)] For \(|h|\le2\) and \(n_0<\ell\le n_{\mathcal L}\),
\[
 \mathbb P\bigl(S_k(h)\in[L_k,U_k],\ n_0<k\le\ell\bigr)
 \ge\bigl(1-n_0^{-7}\bigr)\,\mathbb P\bigl(\mathcal G_k\in[L_k+\eta,U_k-\eta],\ n_0<k\le\ell\bigr).
\]
\end{enumerate}
\end{proposition}

For the barriers of \cite[(4)--(6)]{ABR2} (\(n_0=\lfloor y\rfloor\), \(n_{\mathcal L}=n-n_0\), slope \(\alpha\le1\)),
\(|U_j-L_{j-1}|\) and \(|L_j-U_{j-1}|\) are at most \(10.1y+1+\Delta_j^{3/16}+10\log\Delta_j^{1/4}\),
\(|L_{n_0+1}|\le10y+1\) and \(|U_{n_0+1}|\le\frac y{10}+1\), while \(\Delta_j^{1/4}\ge n_0>y-1\); so they are
admissible for \(y\ge3\). Parts (b) and (c) are the analogues of the one-point comparison \cite[Proposition~7]{ABR2}, and part
(a) of the two-point comparison \cite[Proposition~8]{ABR2} for \(h\ne h'\), for every \(\varpi\); here the barriers of
the Gaussian walk are moved by \(\eta=2n_0^{-3}\), which exceeds the total rounding loss
\(\sum_j\Delta_j^{-1}+\sum_jt_j\le n_0^{-3}+n_0^{-11}\) of the cell decomposition, the factors are \(1+8n_0^{-7}\) and \(1-n_0^{-7}\), and the comparison walk is perturbed when
\(|h-h'|\le e^{-n_0}\). The second-moment argument in Section~\ref{sec:tight} uses that the barriers move only by
\(\eta\); see Lemma~\ref{lem:C-scale}(iv). All Gaussian walks start from \(0\) at time \(n_0\), as the arithmetic walk
\(S_k\) does (the sum in \cite[(9)]{ABR2} is printed from \(j=n_0\), while \(S_k\) and the proofs of
\cite[Propositions~7 and~8]{ABR2} use \(j>n_0\)). The diagonal \(h=h'\) of the second moment is covered by (b) with
\(\mathcal Q=1\).

\begin{proof}
\emph{Lengths.} Each \(Y_j(h)\), as a function of \(\tau\), is a combination of \((a/b)^{i\tau}\) with
\(a,b\le\exp(2e^j)\) supported on primes of \(B_j\). A polynomial of degree at most \(2\Delta_j^{10A}\) in
\(Y_j(h)\), times one in \(Y_j(h')\), is therefore a combination of \((a/b)^{i\tau}\) with \(a,b\le\exp(8e^j\Delta_j^{10A})\).
Now \(\sum_{n_0<j\le n/2}e^j\Delta_j^{10A}\le e^{n/2+1}n^{400}\), and
\(\sum_{n/2<j\le n_{\mathcal L}}e^j\Delta_j^{10A}\le e^n\sum_{m\ge n_0}e^{-m}m^{400}\), each \(m=n-j\) occurring once.
As \(n\ge2n_0\), every product over \(j\in J\) of such factors has length \(H_0\) with \(\log H_0\le e^n/100\) for
\(n_0\ge n_*\). With \(\mathcal Q\) as in (b) the length is at most \(H=MH_0\le\exp(e^n/50)\), so
\(H^2/T\le T^{-1/2}\), as \(e^n\le\log T\). Also \(T\ge\exp(e^{2n_0})\), so \(T^{-1/2}\le n_0^{-40}\).

(a) Fix \(\theta\in\Theta\) (\(d=2\), \(\ell=n_{\mathcal L}\)). The half-open cells \([u_j,u_j+\Delta_j^{-1})\),
\(u_j\in\theta_j+\Delta_j^{-1}\mathbb Z\), partition \(\mathbb R\). If \(S_k(h)\in[L_k,U_k]\) for all \(k\), let \(u_j\)
label the cell containing \(Y_j(h)\); then \(\sum_{i\le k}u_i\le S_k(h)\le U_k\) and
\(\sum_{i\le k}u_i\ge S_k(h)-\sum_i\Delta_i^{-1}\ge L_k-n_0^{-3}\) by \eqref{eq:C-sums}, and the same holds for \(h'\).
Let \(I_\theta\) be as in Lemma~\ref{lem:C-cells} with \(a_k=L_k-n_0^{-3}\), \(b_k=U_k\). So the event is contained in
the disjoint union over \((u,u')\in I_\theta\) of \(\{Y_j(h)-u_j,\,Y_j(h')-u'_j\in[0,\Delta_j^{-1})\ \forall j\}\), and by
\eqref{eq:C-Dplus} its probability is at most
\(\prod_j(1+Ce^{-\Delta_j^{A-1}})^2\sum_{(u,u')\in I_\theta}\mathbb E\,|F_{u,u'}(\tau)|^2\), where
\(F_{u,u'}=\prod_jD^+_j(Y_j(h)-u_j)D^+_j(Y_j(h')-u'_j)\). By (MV),
\(\mathbb E|F_{u,u'}(\tau)|^2=(1+O(T^{-1/2}))\,\mathbb E|(F_{u,u'})_Z|^2\), and
\((F_{u,u'})_Z=\prod_jD^+_j(\mathcal Y_j(h)-u_j)D^+_j(\mathcal Y_j(h')-u'_j)\) is a product of independent factors (the
blocks \(B_j\) are disjoint), so \(\mathbb E|(F_{u,u'})_Z|^2=\prod_jE_j(u_j,u'_j)\). This holds for every
\(\theta\); average over \(\theta\) and apply Lemma~\ref{lem:C-cells}, whose band is
\([a_k-n_0^{-3},b_k+2n_0^{-3}]\subset[L_k-\eta,U_k+\eta]\). The factors \((1+Ce^{-\Delta_j^{A-1}})^2\) and
\(1+O(T^{-1/2})\) are absorbed in \(1+8n_0^{-7}\).

(b) For \(\ell=n_0\) this is (MV). For \(\ell>n_0\) argue as in (a) with \(d=1\), the points \(k\le\ell\), and
\(F_u=\mathcal Q(s_h)\prod_{j\in J}D^+_j(Y_j(h)-u_j)\). The integers in \(\mathcal Q\) are coprime to those in the
other factors, so \(F_u\) has the form in (MV), and \((F_u)_Z=\mathcal Q_Z\prod_jD^+_j(\mathcal Y_j(h)-u_j)\) with
\(\mathcal Q_Z=\sum_mq_mm^{-1/2-ih}\prod_{p^\nu\|m}Z_p^\nu\) independent of the other factors and
\(\mathbb E|\mathcal Q_Z|^2=\|\mathcal Q\|^2\). So \(\mathbb E|(F_u)_Z|^2=\|\mathcal Q\|^2\prod_jE_j(u_j)\), and
Lemma~\ref{lem:C-cells} with \(d=1\) gives the claim.

(c) If \(U_k-L_k\le2\eta\) for some \(n_0<k\le\ell\), the right side of (c) is \(0\), as \(\mathcal G_k\) has a
density; so let \(U_k-L_k>2\eta\) for all such \(k\). Fix \(\theta\in\Theta\) (\(d=1\)) and let \(I_\theta\) be as in
Lemma~\ref{lem:C-cells} with \(a_k=L_k\le b_k=U_k-n_0^{-3}\). If \(u\in I_\theta\) and \(Y_j(h)-u_j\in[0,\Delta_j^{-1})\) for all \(j\in J\), then
\(S_k(h)\in[\sum_{i\le k}u_i,\sum_{i\le k}u_i+n_0^{-3}]\subset[L_k,U_k]\). These events are disjoint, so the
probability in (c) is at least \(\sum_{u\in I_\theta}\mathbb E\prod_{j\in J}I_j\), where
\(I_j=\mathbf 1(Y_j(h)-u_j\in[0,\Delta_j^{-1}])\); the closed and half-open cells differ by a null set, since
\(Y_j(h)\) is a nonconstant trigonometric polynomial in \(\tau\). Put \(x_j=Y_j(h)-u_j\), \(W_j=|D^-_j(x_j)|^2\) and
\(e_j=Ce^{-\Delta_j^{A-1}}+W_j(x_j/R_j)^{2q_j}\). Then \(I_j\ge\max(0,W_j-e_j)\) pointwise: for \(|x_j|\le R_j\) by
\eqref{eq:C-Dminus}, and for \(|x_j|>R_j\) because then \(W_j-e_j\le W_j-W_j(x_j/R_j)^{2q_j}\le0\). By
\eqref{eq:C-tele},
\[
 \prod_jI_j\ge\prod_jW_j-\sum_ie_i\prod_{j\ne i}W_j .
\]
Each of \(\prod_jW_j\), \(\prod_{j\ne i}W_j\) and \(W_ix_i^{2q_i}\prod_{j\ne i}W_j\) is \(|F|^2\) for an \(F\) of the
form in (MV), with \(F_Z\) a product of independent factors; the degree of \(x_i^{q_i}D^-_i(x_i)\) is at most
\(2\Delta_i^{10A}\). With the notation of Lemma~\ref{lem:C-low}, (MV) gives
\begin{align*}
 \mathbb E\prod_jI_j&\ge\bigl(1-CT^{-1/2}\bigr)\prod_jw_j(u_j)-\bigl(1+CT^{-1/2}\bigr)\sum_i\hat e_i(u_i)\prod_{j\ne i}w_j(u_j)\\
 &\ge\Bigl(1-CT^{-1/2}-3\sum_i\Delta_i^{-10}\Bigr)\prod_jw_j(u_j),
\end{align*}
by Lemma~\ref{lem:C-low}(i), which gives \(\hat e_i\le\Delta_i^{-10}m_i\le2\Delta_i^{-10}w_i\); its hypothesis
\(|u_j|\le100\Delta_j^{1/4}\) holds by admissibility. Using Lemma~\ref{lem:C-low}(i) once more,
\(\mathbb E\prod_jI_j\ge(1-n_0^{-30})\prod_jm_j(u_j)\). Summing over \(u\in I_\theta\), averaging over \(\theta\) and
applying Lemma~\ref{lem:C-low}(ii) gives the probability in (c) is at least
\((1-n_0^{-14})\,\mathbb P(\mathcal G_k\in[L_k+n_0^{-3},U_k-n_0^{-3}],\ k\in J)\), which is at least the right-hand side
of (c).
\end{proof}

\subsection*{The band probability}

In the rest of this appendix \(y\ge y_0\) for a large absolute constant \(y_0\), \(n_0=\lfloor y\rfloor\),
\(n_0^{10}\le n\), \(n_{\mathcal L}=n-n_0\) and \(N=n_{\mathcal L}-n_0\); the slope \(\alpha\), the barriers
\(L_k,U_k\) and \(G_0=[-\frac12,\frac12]\cap e^{-N}\mathbb Z\) are those of \cite[(4)--(7)]{ABR2}, and \(y_0\) is so
large that \(n_0\ge\max(j_0',n_*)\). Then \(|G_0|=2\lfloor e^N/2\rfloor+1\in[e^N-1,e^N+1]\) and \(N\ge n-2n^{1/10}\).
With \(\mathcal G\) the walk of Proposition~\ref{prop:C-comp}, for \(|a|\le1\) and \(n_0\le\ell\le n_{\mathcal L}\) put
\[
 p_\ell(a)=\mathbb P\bigl(\mathcal G_k\in[L_k-a,U_k+a],\ n_0<k\le\ell\bigr),\qquad p(a)=p_{n_{\mathcal L}}(a),\qquad
 B_N=e^{-N}y^2e^{20y},
\]
with \(p_{n_0}(a)=1\); \(B_N\) is a number, not one of the sets of primes \(B_j\).

\begin{lemma}\label{lem:C-kernel}
Let \(C_0\ge1\). There is \(C_1=C_1(C_0)\) such that the following holds. Let \(t\ge1\) be an integer,
\(\frac12\le\alpha\le1\), \(H\ge0\), and \(\Upsilon\) a walk with \(\Upsilon_0=0\) and independent centred Gaussian steps
\(\Upsilon_i-\Upsilon_{i-1}\), whose variances \(v_i\in[\frac1{15},2]\) satisfy \(|A_k-\frac k2|\le C_0\) for \(0\le k\le t\), where
\(A_k=\sum_{i\le k}v_i\). Then for \(x\le H\) and Borel sets \(Z\subset(-\infty,H]\),
\begin{multline}\label{eq:C-kernel}
 \mathbb P\bigl(x+\Upsilon_k-\alpha k\le H\ (0\le k\le t),\ x+\Upsilon_t-\alpha t\in Z\bigr)\\
 \le C_1\int_Z\frac{(1+H-x)(1+H-z)}{(1+t)^{3/2}}\,e^{-\alpha^2t+2\alpha(x-z)}\,dz .
\end{multline}
\end{lemma}

\begin{proof}
Let \(\mathbb Q\) have density \(\exp(2\alpha \Upsilon_t-2\alpha^2A_t)\) with respect to \(\mathbb P\). Under \(\mathbb Q\) the
steps are independent Gaussians with means \(2\alpha v_i\) and variances \(v_i\), so
\(\widetilde\Upsilon_k=\Upsilon_k-2\alpha A_k\) is a centred Gaussian walk with the same step variances. As
\(|\alpha k-2\alpha A_k|\le2C_0\), the event in \eqref{eq:C-kernel} is contained in
\(\{\widetilde\Upsilon_k\le a\ (0\le k\le t)\}\) with \(a=H-x+2C_0+1\). On \(\{x+\Upsilon_t-\alpha t=z\}\) we have
\(d\mathbb P/d\mathbb Q=\exp(-2\alpha(\alpha t+z-x)+2\alpha^2A_t)\le e^{2C_0}e^{-\alpha^2t+2\alpha(x-z)}\) and
\(\widetilde\Upsilon_t=w(z)=z-x+\alpha t-2\alpha A_t\). The \(\mathbb Q\)-density of \(\widetilde\Upsilon_t\) is at most
\((2\pi A_t)^{-1/2}\le C(1+t)^{-1/2}\), as \(A_t\ge t/15\). Given \(\widetilde\Upsilon_t=w(z)\), the process
\((a-\widetilde\Upsilon_k)_{k\le t}\) is a bridge of a centred Gaussian walk with step variances in \([\frac1{15},2]\), from
\(a\ge1\) to \(b=a-w(z)\), where \(H-z+1\le b\le H-z+4C_0+1\). For \(t\ge10\), \cite[Lemma~20]{ABR2} bounds the
probability that this bridge stays nonnegative by \(Cab/t\le C(C_0)(1+H-x)(1+H-z)/(1+t)\); for \(t<10\) we bound it by
\(1\). Integrating over \(z\in Z\) gives \eqref{eq:C-kernel}.
\end{proof}

\begin{lemma}[The band probability]\label{lem:C-scale}
There are absolute constants \(c,C>0\) such that for \(y\ge y_0\):
\begin{enumerate}
\item[(i)] \(|G_0|\,p_\ell(1)\le e^{C(y+n_{\mathcal L}-\ell)}\) for \(n_0\le\ell\le n_{\mathcal L}\);
\item[(ii)] \(p(1)\le CB_N\); more generally, if \(\mathcal G^+\) is a walk with \(\mathcal G^+_{n_0}=0\) and independent centred
Gaussian steps \(\mathcal G^+_j-\mathcal G^+_{j-1}\) whose variances \(v_j\in[\frac1{15},2]\) satisfy \(\sum_{n_0<j\le n_{\mathcal L}}|v_j-\frac12|\le C_0'\),
then \(\mathbb P(\mathcal G^+_k\in[L_k-1,U_k+1],\ n_0<k\le n_{\mathcal L})\le C(C_0')B_N\);
\item[(iii)] \(p(-1)\ge cB_N\);
\item[(iv)] \(a\mapsto\log p(a)\) is concave on \([-1,1]\), and \(p(\eta)\le(1+C\eta)\,p(-\eta)\) for
\(0\le\eta\le\frac12\).
\end{enumerate}
\end{lemma}

Part (iii) replaces the input that \cite[(77)]{ABR2} takes from \cite[Proposition~14]{ABR2}; we prove it directly, by
a change of measure and the reflection principle. Parts (iii) and (iv) together say that moving all barriers by
\(\eta\) changes \(p\) by a factor \(1+O(\eta)\); this is why Proposition~\ref{prop:C-comp} moves the barriers of the
Gaussian walk by \(\eta\) and not by a constant.

\begin{proof}
By Lemma~\ref{lem:C-two}(i), \(\sum_j|\mathfrak s_j^2-\frac12|\le C_0\) for an absolute \(C_0\ge1\), so the steps of
\(\mathcal G\), and those of \(\mathcal G^+\) with \(\max(C_0',1)\) in place of \(C_0\), satisfy the hypotheses of
Lemma~\ref{lem:C-kernel}. Put \(X_i=\mathcal G_{n_0+i}-\alpha i\) (\(0\le i\le N\)), and likewise for \(\mathcal G^+\).
The terms \(10\,\mathcal S_{\mathcal L}(\log)(k)\) and \(\mathcal S_{\mathcal L}(x\mapsto x^{3/4})(k)\) in
\cite[(5), (6)]{ABR2} are nonnegative, vanish at \(k=n_{\mathcal L}\), and are at most \(10\log\max(r,1)\) and \(r^{3/4}\),
where \(r=\min(k-n_0,n_{\mathcal L}-k)\). So on the event in \(p_\ell(1)\), with \(t=\ell-n_0\ge1\),
\(X_i\le H:=\frac y{10}+1\) for \(0\le i\le t\), and \(X_t\ge-B\) with \(B=10y+1+D^{3/4}\),
\(D=\min(\ell-n_0,n_{\mathcal L}-\ell)\). Lemma~\ref{lem:C-kernel} with \(x=0\) and \(Z=[-B,H]\) gives, as
\(\alpha\ge\frac12\),
\begin{equation}\label{eq:C-pl}
 p_\ell(1)\le C_1\int_{-B}^H\frac{(1+H)(1+H-z)}{(1+t)^{3/2}}e^{-\alpha^2t-2\alpha z}\,dz
 \le C_1\frac{(1+H)(1+H+B)}{(1+t)^{3/2}}e^{-\alpha^2t+2\alpha B}.
\end{equation}
Since \(1-\alpha^2\le2(1-\alpha)=\frac32\frac{\log n}n\), and \(t\mapsto\log(1+t)-\frac tn\log n\) is concave on
\([0,n]\), vanishes at \(0\) and is positive at \(n\),
\begin{equation}\label{eq:C-conc}
 e^{(1-\alpha^2)t}\le n^{3t/(2n)}\le(1+t)^{3/2}\qquad(0\le t\le n).
\end{equation}

(i) For \(\ell=n_0\) the claim holds as \(|G_0|\le e^{N+1}\). For \(\ell>n_0\), \(N-t=n_{\mathcal L}-\ell\) and
\(D\le n_{\mathcal L}-\ell\), so \eqref{eq:C-pl} and \eqref{eq:C-conc} give
\(|G_0|p_\ell(1)\le2C_1(2+y)(13y+3+n_{\mathcal L}-\ell)\,e^{n_{\mathcal L}-\ell+20y+2+2(n_{\mathcal L}-\ell)}\le
e^{C(y+n_{\mathcal L}-\ell)}\).

(ii) Take \(\ell=n_{\mathcal L}\), so \(t=N\), \(D=0\) and \(B=10y+1\). By \eqref{eq:C-pl}, \eqref{eq:C-conc} and
\(\alpha\le1\), \(p(1)\le C_1(2+\frac y{10})(12y+3)e^{-N+20y+2}\le CB_N\). The same computation applies to
\(\mathcal G^+\), with \(C_1(\max(C_0',1))\).

(iii) Let \(A_k=\sum_{n_0<j\le k}\mathfrak s_j^2\), so \(|A_{n_0+i}-\frac i2|\le C_0\), and put \(D_0=2C_0\). Let
\(\mathbb Q\) have density \(\exp(2\alpha\mathcal G_{n_{\mathcal L}}-2\alpha^2A_{n_{\mathcal L}})\) with respect to
\(\mathbb P\). Under \(\mathbb Q\) the steps are independent with means \(2\alpha\mathfrak s_j^2\) and variances
\(\mathfrak s_j^2\), so \(W_i=\mathcal G_{n_0+i}-2\alpha A_{n_0+i}\) is a centred Gaussian walk, and
\(X_i=W_i+\alpha(2A_{n_0+i}-i)\) with \(|\alpha(2A_{n_0+i}-i)|\le D_0\). Let \(E_-\) be the event in \(p(-1)\) and
\(D'\ge0\) a constant chosen below. On \(E_-\cap\{X_N\le-10y+D'\}\) we have
\(\mathcal G_{n_{\mathcal L}}\le-10y+D'+\alpha N\), and \(2A_{n_{\mathcal L}}\ge N-2C_0\), so
\(d\mathbb P/d\mathbb Q=\exp(-2\alpha\mathcal G_{n_{\mathcal L}}+2\alpha^2A_{n_{\mathcal L}})\ge e^{-2D'-2C_0}
e^{20\alpha y-\alpha^2N}\) there, and
\begin{equation}\label{eq:C-tilt}
 p(-1)\ge e^{-2D'-2C_0}\,e^{20\alpha y-\alpha^2N}\,\mathbb Q\bigl(E_-\cap\{X_N\le-10y+D'\}\bigr).
\end{equation}
Under \(\mathbb Q\), \((W_i)_{0\le i\le N}\) has the law of \((\beta(A_{n_0+i}))_{0\le i\le N}\) for a standard Brownian
motion \(\beta\). Fix \(K=30\), put \(H_0=\frac y{10}-1-D_0-D_1\), with a constant \(D_1\ge0\) chosen below, and
\(V(\tau)=(H_0-\beta(K^2\tau))/K\) for \(0\le\tau\le\sigma:=A_{n_{\mathcal L}}/K^2\), a standard Brownian motion started at
\(a:=H_0/K\) (in this proof \(a\) denotes this starting point). With \(\tau_i=A_{n_0+i}/K^2\), \(r_i=\min(i,N-i)\) and \(\mu(\tau)=\min(\tau,\sigma-\tau)\), put
\[
 Y=\frac{H_0+10y-1-D_0-D_2}K,\qquad u(\tau)=\mu(\tau)^{1/4},\qquad v(\tau)=Y+\mu(\tau)^{0.55},
\]
with \(D_2=(4C_0)^{0.55}\), and let \(b_0\ge1\) be a constant chosen below, \(D'=1+2D_0+D_2+K(b_0+1)\) and
\(D_1=60+10\log(8C_0+1)\). We claim that the event
\[
 \mathcal E=\bigl\{u(\tau)\le V(\tau)\le v(\tau)\text{ for }0\le\tau\le\sigma\bigr\}\cap
 \bigl\{V(\sigma)\in[Y-b_0-1,Y-b_0]\bigr\}
\]
implies \(E_-\cap\{X_N\le-10y+D'\}\). Note \(V(\tau_i)=(H_0-W_i)/K\) and
\((r_i/2-2C_0)/K^2\le\mu(\tau_i)\le(r_i+4C_0)/K^2\).
The upper barrier of \(E_-\) at time \(n_0+i\), \(X_i\le\frac y{10}-1-10\,\mathcal S_{\mathcal L}(\log)(n_0+i)\), follows
from \(V(\tau_i)\ge(10\,\mathcal S_{\mathcal L}(\log)(n_0+i)-D_1)/K\), and
\(\mathcal S_{\mathcal L}(\log)(n_0+i)=\log r_i\) for \(0<i<N\) and \(0\) for \(i=N\). If \(r_i<8C_0+1\) (this includes \(i=N\), where \(r_N=0\)) the
right side is at most \(0\le u(\tau_i)\). If \(r_i\ge8C_0+1\), then \(\mu(\tau_i)\ge r_i/(4K^2)\), and
\(K(r_i/(4K^2))^{1/4}=\sqrt{15}\,r_i^{1/4}\ge10\log r_i-54\ge10\log r_i-D_1\), since
\(\max_{r\ge1}(10\log r-\sqrt{15}\,r^{1/4})<54\); so again \(u(\tau_i)\) is at least the right side. The lower
barrier, \(X_i\ge-10y+1-\mathcal S_{\mathcal L}(x^{3/4})(n_0+i)\), follows from
\(V(\tau_i)\le Y+(\mathcal S_{\mathcal L}(x^{3/4})(n_0+i)+D_2)/K\). For \(i=N\) this is implied by \(V(\sigma)\le Y\);
for \(0<i<N\), \(\mu(\tau_i)^{0.55}\le(r_i+4C_0)^{0.55}/900^{0.55}\le(r_i^{3/4}+(4C_0)^{0.55})/42\), which is at most
\((r_i^{3/4}+D_2)/K\). Finally \(X_N\le-10y+D'\) follows from \(V(\sigma)\ge(H_0+10y-D'+D_0)/K=Y-b_0-1\). This proves the
claim.

Write \(\mathbb P_{(0,a)}^{(\sigma,b)}\) for the law of the Brownian bridge \(V\) from \(a\) at time \(0\) to \(b\) at
time \(\sigma\), and \(\varphi_s\) for the \(\mathcal N(0,s)\) density. Then
\(\mathbb Q(E_-\cap\{X_N\le-10y+D'\})\ge\int_{Y-b_0-1}^{Y-b_0}\varphi_\sigma(b-a)\,
\mathbb P_{(0,a)}^{(\sigma,b)}(u\le V\le v\text{ on }[0,\sigma])\,db\). Let \(b\in[Y-b_0-1,Y-b_0]\). For \(y\ge y_0\)
(\(y_0\) is chosen after \(b_0\)), \(a\ge y/(20K)\), \(b\ge y/K\) and \(Y-a=(10y-1-D_0-D_2)/K\), so
\(d=\min(a,b,Y-a,Y-b)\ge b_0\); for large \(y\), \(d=Y-b\le b_0+1\), so the conditions below are on \(b_0\)
alone. Moreover \(Y\le10.1y/K\le0.4\,n^{1/10}\), as \(y\le n_0+1\le n^{1/10}+1\) and \(n_0\ge6\), and
\(\sigma\ge(N/2-C_0)/K^2\ge n/1820\), so \(2Y^2\le\sigma\). We show that, if \(b_0\) is large,
\begin{equation}\label{eq:C-bridge}
 \mathbb P_{(0,a)}^{(\sigma,b)}(u\le V\le v\text{ on }[0,\sigma])\ge\tfrac12\,
 \mathbb P_{(0,a)}^{(\sigma,b)}(V\ge0\text{ on }[0,\sigma])=\tfrac12\bigl(1-e^{-2ab/\sigma}\bigr)\ge\frac{ab}{2\sigma}.
\end{equation}
The equality is the reflection principle \cite[Lemma~15]{ABR2}, and the last step holds as \(1-e^{-x}\ge x/2\) for
\(0\le x\le1\) and \(2ab/\sigma\le2Y^2/\sigma\le1\).

Let \(\gamma\) be a Brownian motion started at \(a\), with law \(\mathbb P_a\), let \(\vartheta\) be its hitting time of
\(0\), and let \(k_s(x,z)=\varphi_s(z-x)(1-e^{-2xz/s})\) (\(x,z>0\)) be its transition density killed at \(0\). For a
stopping time \(S\), the strong Markov property gives
\[
 \mathbb P_{(0,a)}^{(\sigma,b)}\bigl(S\le\tfrac\sigma2\bigm|V\ge0\text{ on }[0,\sigma]\bigr)
 =\frac{\mathbb E_a\bigl[k_{\sigma-S}(\gamma_S,b);\,S\le\frac\sigma2,\ S<\vartheta\bigr]}{k_\sigma(a,b)}
 \le\frac8a\,\mathbb E_a\bigl[\gamma_S;\,S\le\tfrac\sigma2,\ S<\vartheta\bigr],
\]
because \(k_{\sigma-S}(x,b)\le(\pi\sigma)^{-1/2}\,4xb/\sigma\) for \(S\le\sigma/2\), while
\(k_\sigma(a,b)\ge(2\pi\sigma)^{-1/2}e^{-1/4}ab/\sigma\), as \((b-a)^2\le Y^2\le\sigma/2\) and \(2ab/\sigma\le1\), and
\(4\sqrt2e^{1/4}<8\).

\emph{Lower barrier.} On \([0,\sigma/2]\), \(u(s)=s^{1/4}\). Let \(S=\inf\{s:\gamma_s\le s^{1/4}\}\); then
\(\gamma_S=S^{1/4}\) and \(S<\vartheta\). So \(\mathbb E_a[\gamma_S;S\le d^2]\le d^{1/2}\), and for \(L\ge d^2\), by the
reflection principle, \(\mathbb E_a[\gamma_S;L<S\le2L]\le(2L)^{1/4}\,\mathbb P_a(\vartheta>L)\le(2L)^{1/4}a\,(2/(\pi
L))^{1/2}\le aL^{-1/4}\). Summing over \(L=2^md^2\) (\(m\ge0\)) and using \(a\ge d\), we get
\(\frac8a\mathbb E_a[\gamma_S;S\le\frac\sigma2]\le8\bigl(1+(1-2^{-1/4})^{-1}\bigr)d^{-1/2}\le60\,d^{-1/2}\).

\emph{Upper barrier.} On \([0,\sigma/2]\), \(v(s)=Y+s^{0.55}\). Let \(S'=\inf\{s:\gamma_s\ge Y+s^{0.55}\}\) and
\(\lambda=Y-a\ge d\). For an integer \(k\ge0\), on \(\{k<S'\le k+1\}\) we have \(\gamma_{S'}\le Y+(k+1)^{0.55}\) and
\(\max_{[0,k+1]}\gamma\ge Y+k^{0.55}\). By the reflection principle, \(Y=a+\lambda\) and \(a\ge1\),
\[
 \frac1a\,\mathbb E_a\bigl[\gamma_{S'};\,k<S'\le k+1\bigr]\le\bigl(1+\lambda+(k+1)^{0.55}\bigr)
 \exp\Bigl(-\frac{(\lambda+k^{0.55})^2}{2(k+1)}\Bigr).
\]
For \(k\ge1\) the exponent is at most \(-(\lambda^2+k^{1.1})/(4k)\le-(\lambda^{2/11}+k^{0.1})/8\) (consider \(k\le \lambda^{20/11}\) and
\(k>\lambda^{20/11}\)); the term \(k=0\) is at most \((2+\lambda)e^{-\lambda^2/2}\le(2+\lambda)e^{-\lambda^{2/11}/8}\), as
\(\lambda\ge1\). Summing over \(k\ge0\),
\(\frac8a\mathbb E_a[\gamma_{S'};S'\le\frac\sigma2]\le\varepsilon(\lambda):=C(1+\lambda)e^{-\lambda^{2/11}/8}\), with \(C\) absolute.

\emph{Second half.} Under \(\mathbb P_{(0,a)}^{(\sigma,b)}\), the reversed path \(V(\sigma-\cdot)\) has the law
\(\mathbb P_{(0,b)}^{(\sigma,a)}\), and \(u\), \(v\) and the event \(\{V\ge0\text{ on }[0,\sigma]\}\) are invariant under
\(s\mapsto\sigma-s\). So the same bounds hold on \([\sigma/2,\sigma]\) with \(a\) and \(b\) exchanged; here \(b\ge d\) and
\(Y-b\ge d\). Hence, given \(V\ge0\) on \([0,\sigma]\), the event \(\{u\le V\le v\text{ on }[0,\sigma]\}\) fails with
probability at most \(120\,d^{-1/2}+2\sup_{\lambda\ge d}\varepsilon(\lambda)\), which is at most \(\frac12\) if \(b_0\) is large.
This proves \eqref{eq:C-bridge}. As \(|b-a|\le Y\le\sqrt\sigma\),
\(\varphi_\sigma(b-a)\ge(2\pi e\sigma)^{-1/2}\). With \(a\ge y/(20K)\), \(b\ge y/K\) and \(\sigma\le N\), this gives
\(\mathbb Q(E_-\cap\{X_N\le-10y+D'\})\ge cy^2N^{-3/2}\), and by \eqref{eq:C-tilt},
\(p(-1)\ge cy^2N^{-3/2}e^{20\alpha y-\alpha^2N}\). Finally \(20(1-\alpha)y=15y\frac{\log n}n\le1\), and
\((1-\alpha^2)N\ge\frac32\frac Nn\log n-N\bigl(\frac{\log n}n\bigr)^2\ge\frac32\log N-1\), because
\(N\ge n-2n^{1/10}\); hence \(e^{20\alpha y-\alpha^2N}N^{-3/2}\ge e^{-2}e^{20y-N}\), and \(p(-1)\ge cB_N\).

(iv) The set \(\mathcal C=\{(a,g)\in\mathbb R\times\mathbb R^N:L_k-a\le\sum_{n_0<j\le k}g_j\le U_k+a,\ n_0<k\le
n_{\mathcal L}\}\) is convex, so \((a,g)\mapsto\mathbf 1_{\mathcal C}(a,g)\prod_j\varphi_j(g_j)\), with \(\varphi_j\) the
\(\mathcal N(0,\mathfrak s_j^2)\) density, is logarithmically concave on \(\mathbb R^{1+N}\). By Pr\'ekopa's theorem
\cite[Theorem~6]{Prekopa}, its integral over \(g\), which is \(p(a)\), is a logarithmically concave function of \(a\).
By (ii) and (iii), \(f=\log p\) is finite, concave and nondecreasing on \([-1,1]\). For \(0<\eta\le\frac12\) the slopes
of the chords of \(f\) decrease, so
\[
 f(\eta)-f(-\eta)\le\frac{2\eta}{1-\eta}\bigl(f(-\eta)-f(-1)\bigr)\le4\eta\bigl(f(1)-f(-1)\bigr)\le4\eta\log\frac Cc ,
\]
and \(p(\eta)\le e^{4\eta\log(C/c)}p(-\eta)\le(1+C'\eta)p(-\eta)\).
\end{proof}

\subsection*{Close pairs in the second moment}

For \(h\ne h'\in G_0\) with \(|h-h'|\le e^{-n_0}\), let \((\mathcal G,\mathcal G')\) be the walk of
Lemma~\ref{lem:C-cells} for \(d=2\), \((h_1,h_2)=(h,h')\) and \(\ell=n_{\mathcal L}\) (so \(\sigma_j=\Delta_j^{-7/2}\)), and
\[
 \mathfrak S(h,h')=\bigl\{\mathcal G_k,\mathcal G'_k\in[L_k-1,U_k+1]\ \text{for all }n_0<k\le n_{\mathcal L}\bigr\}.
\]

\begin{lemma}\label{lem:C-case3}
For \(y\ge y_0\),
\[
 \sum_{\substack{h\ne h'\in G_0\\|h-h'|\le e^{-n_0}}}\mathbb P\bigl(\mathfrak S(h,h')\bigr)\le e^{-y/2}\,(e^NB_N)^2 .
\]
\end{lemma}

This sum is the contribution of distinct close pairs; each probability is estimated with its own two-point law,
and no common realization across the different distance ranges is needed. For the unperturbed walk, the corresponding bound in \cite[proof of Proposition~6]{ABR2} is derived from
\cite[Proposition~14]{ABR2}, which is stated for \(10\le y\le t^{1/10}\), where \(t\) is the length of the segment. We use
only Lemma~\ref{lem:C-kernel}, which places no condition on the lengths of the segments relative to the heights of the
barriers. Since \(e^NB_N=y^2e^{20y}\) and \(|G_0|\,p(-1)\ge\frac c2e^NB_N\) by Lemma~\ref{lem:C-scale}(iii), the
right side is \(O(e^{-y/2})\,(|G_0|\,p(-1))^2\).

\begin{proof}
Fix a pair. Put \(\delta=|h-h'|\), \(j^*=\lfloor\log\delta^{-1}\rfloor\), \(r=j^*-n_0\) and
\(l=n_{\mathcal L}-j^*=N-r\). Since \(e^{-N}\le\delta\le e^{-n_0}\), we have \(0\le r\le N-n_0\) and \(l\ge n_0\).
Constants \(C\) are absolute.

\emph{Step variances.} For \(n_0<j\le j^*\) let \(\bar v_j=\frac12(\mathfrak s_j^2+\sigma_j^2+\rho_j)\), the variance
of \((\xi_j+\xi'_j)/2\). For \(j>j^*\) let \(v_j=\mathfrak s_j^2+\sigma_j^2+|\rho_j|\). Then
\(\bar v_j\in[\frac1{14},1]\), \(v_j\in[\frac12-\frac1{100},2]\), and
\begin{equation}\label{eq:C-varsum}
 \sum_{n_0<j\le j^*}|\bar v_j-\tfrac12|+\sum_{j^*<j\le n_{\mathcal L}}\bigl(|v_j-\tfrac12|+|\rho_j|\bigr)\le C_0
\end{equation}
for an absolute \(C_0\ge1\). Indeed \(\bar v_j-\frac12=(\mathfrak s_j^2-\frac12)+\frac12\sigma_j^2-\frac12(\mathfrak s_j^2-\rho_j)\)
and \(v_j-\frac12=(\mathfrak s_j^2-\frac12)+\sigma_j^2+|\rho_j|\). By Lemma~\ref{lem:C-two}(i),
\(\sum_j|\mathfrak s_j^2-\frac12|\le C\) and \(0\le\mathfrak s_j^2-\rho_j\le\frac12(\delta e^j)^2\), and
\(\sum_{j\le j^*}(\delta e^j)^2\le(1-e^{-2})^{-1}\) since \(\delta e^{j^*}\le1\). By \eqref{eq:C-sums},
\(\sum_j\sigma_j^2\le\sum_j\Delta_j^{-2}\le1\). For \(j>j^*\) we have \(\delta e^j\ge\delta e^{j^*+1}>1\), so
\(|\rho_j|\le3(\delta e^j)^{-1}\) by Lemma~\ref{lem:C-two}(iii), and therefore \(\sum_{j>j^*}|\rho_j|\le C\). The ranges
follow from \(\mathfrak s_j^2+\rho_j\ge\frac17\), \(|\rho_j|\le\mathfrak s_j^2\le\frac12+\frac1{100}\) and
\(\sigma_j^2\le\frac1{100}\).

\emph{Residual coordinates.} Put \(X_k=\mathcal G_{n_0+k}-\alpha k\) and \(X'_k=\mathcal G'_{n_0+k}-\alpha k\) for
\(0\le k\le N\), and \(H=\frac y{10}+1\), \(M=10y+1\). The terms \(10\,\mathcal S_{\mathcal L}(\log)(k)\) and
\(\mathcal S_{\mathcal L}(x\mapsto x^{3/4})(k)\) in \cite[(5), (6)]{ABR2} are nonnegative and vanish at
\(k=n_{\mathcal L}\). Hence on \(\mathfrak S(h,h')\) we have \(X_k,X'_k\le H\) for all \(k\le N\), and
\(X_N,X'_N\in[-M,H]\).

\emph{After the split.} Let \(\mathcal F\) be the \(\sigma\)-algebra generated by \((\xi_j,\xi'_j)_{j\le j^*}\), and let
\(x=\frac12(X_r+X'_r)\) and \(q=\frac12(X_r-X'_r)\). The steps \((\xi_j,\xi'_j)\), \(j>j^*\), are independent of
\(\mathcal F\). Apply \cite[Lemma~7]{ABR2} for each \(j>j^*\), with \(\mathfrak s_j^2+\sigma_j^2\) in place of
\(\mathfrak s^2\); this is allowed because \(\mathfrak s_j^2-|\rho_j|\ge c_1\) by Lemma~\ref{lem:C-two}(i), as
\(\delta e^j>1\). It shows that the law of \((\xi_j,\xi'_j)_{j>j^*}\) is at most
\(\prod_{j>j^*}(1+2|\rho_j|/c_1)^{1/2}\le e^{C_0/c_1}\) times the law of two independent families of independent
centred Gaussians with variances \(v_j\). Indeed, as the inequality of \cite[Lemma~7]{ABR2} holds for every measurable
\(A\subset\mathbb R^2\), the density of \((\xi_j,\xi'_j)\) is at most the factor times that of \(\mathcal N(0,v_jI_2)\),
and these densities multiply over the independent \(j>j^*\). Apply Lemma~\ref{lem:C-kernel} with \(t=l\) to each family,
started at time \(j^*\) from \(x\pm q\), with \(Z=[-M,H]\); its hypotheses hold by \eqref{eq:C-varsum}, and the event
in question is a product of one event for each family. If \(x+q>H\) or \(x-q>H\), the event \(\mathfrak S(h,h')\) fails, so
\(\mathbb P(\mathfrak S(h,h')\mid\mathcal F)=0\). Otherwise
\begin{align*}
 \mathbb P(\mathfrak S(h,h')\mid\mathcal F)
 &\le C\prod_\pm\Bigl(\frac{1+H-x\mp q}{(1+l)^{3/2}}\,e^{-\alpha^2l+2\alpha(x\pm q)}
 \int_{-M}^H(1+H-z)e^{-2\alpha z}dz\Bigr)\\
 &\le Cy^2e^{4\alpha M}\,\frac{(1+H-x)^2}{(1+l)^3}\,e^{-2\alpha^2l+4\alpha x},
\end{align*}
since the integral is at most \((1+H+M)e^{2\alpha M}\le12y\,e^{2\alpha M}\) and
\((1+H-x-q)(1+H-x+q)\le(1+H-x)^2\). The difference \(q\) has dropped out.

\emph{Before the split.} If \(r=0\) (where Lemma~\ref{lem:C-kernel}, which needs \(t\ge1\), is not used before the
split), then \(x=q=0\), and the last bound with \(l=N\) bounds \(\mathbb P(\mathfrak S(h,h'))\). If \(r\ge1\), then on
\(\mathfrak S(h,h')\) the averaged walk \(\bar X_k=\frac12(X_k+X'_k)\) satisfies \(\bar X_k\le H\) for \(0\le k\le r\),
an \(\mathcal F\)-measurable event, on which \(\mathbb P(\mathfrak S(h,h')\mid\mathcal F)\) is at most the last bound
(it vanishes where \(x+q>H\) or \(x-q>H\)). Here \(\bar X_k=\bar{\mathcal G}_k-\alpha k\), where
\(\bar{\mathcal G}_k=\frac12(\mathcal G_{n_0+k}+\mathcal G'_{n_0+k})\) has independent centred Gaussian steps with variances
\(\bar v_j\). Since \eqref{eq:C-kernel} holds for every Borel \(Z\subset(-\infty,H]\), Lemma~\ref{lem:C-kernel} applied to
\(\bar{\mathcal G}\) with \(t=r\) and starting point \(0\) shows that the measure
\(Z\mapsto\mathbb P(\bar X_k\le H\ (k\le r),\ \bar X_r\in Z)\) has a density at most
\(C(1+H)(1+H-z)(1+r)^{-3/2}e^{-\alpha^2r-2\alpha z}\) on \((-\infty,H]\). Taking the expectation of the last bound on
this event,
\begin{align*}
 \mathbb P(\mathfrak S(h,h'))&\le Cy^2e^{4\alpha M}\frac{e^{-2\alpha^2l}}{(1+l)^3}\,
 \mathbb E\bigl[(1+H-\bar X_r)^2e^{4\alpha\bar X_r};\ \bar X_k\le H\ (k\le r)\bigr]\\
 &\le Cy^3e^{4\alpha M}\frac{e^{-\alpha^2(r+2l)}}{(1+r)^{3/2}(1+l)^3}\int_{-\infty}^H(1+H-z)^3e^{2\alpha z}dz,
\end{align*}
and the last integral is \(e^{2\alpha H}\int_0^\infty(1+u)^3e^{-2\alpha u}du\le16e^{2\alpha H}\). In both cases,
since \(1+H\le y\) and \(r+2l=2N-r\),
\begin{equation}\label{eq:C-pair}
 \mathbb P(\mathfrak S(h,h'))\le Cy^4e^{4\alpha M+2\alpha H}\,\frac{e^{-\alpha^2(2N-r)}}{(1+r)^{3/2}(1+l)^3}.
\end{equation}

\emph{Summation.} Fix \(h\) and \(r\). The points \(h'\in G_0\) with \(\lfloor\log|h-h'|^{-1}\rfloor=n_0+r\) satisfy
\(|h-h'|\le e^{-n_0-r}\), so there are at most \(3e^{N-n_0-r}\) of them; also \(|G_0|\le2e^N\). Since
\(1-\alpha^2\le2(1-\alpha)=\frac32\frac{\log n}n\) and \(2N-r=N+l\), \eqref{eq:C-pair} gives
\[
 \sum_{\substack{h\ne h'\in G_0\\|h-h'|\le e^{-n_0}}}\mathbb P(\mathfrak S(h,h'))
 \le Cy^4e^{4\alpha M+2\alpha H-n_0}\sum_{r=0}^{N-n_0}\frac{n^{3(N+l)/(2n)}}{(1+r)^{3/2}(1+l)^3}.
\]
Here \(N\ge n-2n^{1/10}\ge\frac23n\). If \(r\le N/2\), then \(l\ge N/2\ge n/3\) and \(n^{3(N+l)/(2n)}\le n^3\), so the
term is at most \(C(1+r)^{-3/2}\). If \(r>N/2\), then \((1+r)^{-3/2}\le Cn^{-3/2}\), \(n^{3N/(2n)}\le n^{3/2}\), and
\(n^{l/n}\le1+l\) by \eqref{eq:C-conc}; so the term is at most \(C(1+l)^{-3/2}\). Hence the sum over \(r\) is at most
\(C\). Since \(4\alpha M+2\alpha H\le40y+\frac y5+6\) and \(n_0\ge y-1\), the left side is at most
\(Cy^4e^{40y+7-4y/5}\le e^{-y/2}y^4e^{40y}=e^{-y/2}(e^NB_N)^2\) for \(y\ge y_0\).
\end{proof}

\section{Comparison including the small primes}\label{app:right}

In this appendix we use the setting and notation of Appendix~\ref{app:two} (the variables \(X_p(h)\), the blocks
\(B_j\), \(\mathcal Y_j\), \(\mathfrak s_j^2\), \(\rho_j\), the polynomials \(D^\pm_j\), the arithmetic walk \(S_k\)),
with two changes: the terminal gap \(n-n_{\mathcal L}\) may be smaller than \(n_0\), and the primes \(p\) with
\(\log\log p\le n_0\) are kept, as one block, in the random model. As in Appendix~\ref{app:two}, \(n\) denotes the
integer \(\lfloor\log\log T\rfloor\).

\subsection*{Unequal cutoffs}

Let \(n_0<n_{\mathcal L}<n\) be integers with \(n\ge2n_0\), and put \(m_0=\min(n_0,n-n_{\mathcal L})\). Define \(\Delta_j\),
the cell sums and the walks as in Appendix~\ref{app:two}, for \(n_0<j\le n_{\mathcal L}\). Every such \(j\) has
\(\min(j,n-j)\ge m_0\), and each value \(m=\min(j,n-j)\) is taken for at most two \(j\); hence, if \(m_0\ge6\), \eqref{eq:C-sums}, and
its variant \(\sum_j2\Delta_j^{-4}\le n_0^{-15}\) in the proof of Lemma~\ref{lem:C-low}(ii), hold with \(m_0\) in place of
\(n_0\) on the right-hand sides:
\begin{equation}\label{eq:D-sums}
 \sum_j\Delta_j^{-1}\le m_0^{-3},\qquad\sum_j\Delta_j^{-2}\le m_0^{-7},\qquad\sum_j\Delta_j^{-3}\le m_0^{-11},\qquad
 \sum_j2\Delta_j^{-4}\le m_0^{-15}.
\end{equation}

\begin{lemma}\label{lem:D-cutoffs}
There is an absolute \(m_*\) such that the following holds for \(n_0\ge n_*\) and \(m_0\ge m_*\), with \(n_*\) the constant
of Lemmas~\ref{lem:C-cells}, \ref{lem:C-low} and Proposition~\ref{prop:C-comp}. These three statements hold with the
hypothesis \(n-n_{\mathcal L}\ge n_0\) replaced by \(n\ge2n_0\), and with every power \(n_0^{-r}\) in them replaced by
\(m_0^{-r}\); in particular the barriers of the Gaussian walks are moved by \(2m_0^{-3}\) in place of \(\eta\). The
threshold \(e^{-n_0}\) for the perturbation \(\sigma_j\), and the start of all walks at time \(n_0\), are unchanged.
\end{lemma}

\begin{proof}
The hypothesis \(n-n_{\mathcal L}\ge n_0\) enters the proofs in Appendix~\ref{app:two} in three ways.

\emph{(1) Through \eqref{eq:C-sums}.} Every power of \(n_0\) in the statements and proofs of
Lemmas~\ref{lem:C-cells}, \ref{lem:C-low} and Proposition~\ref{prop:C-comp}, other than \(T^{-1/2}\le n_0^{-40}\), arises
from \eqref{eq:C-sums} or its variant above, or from \(\sum_i\Delta_i^{-10}\): namely the factors \(1+7n_0^{-7}\),
\(1-n_0^{-15}\), \(1+8n_0^{-7}\), \(1-n_0^{-7}\), \(1-n_0^{-30}\), \(1-n_0^{-14}\), the rounding losses \(n_0^{-3}\) and
\(2n_0^{-3}\), and \(\eta\). By \eqref{eq:D-sums} each holds with \(m_0\) in place of \(n_0\); and
\(T^{-1/2}\le n_0^{-40}\le m_0^{-40}\), as \(m_0\le n_0\).

\emph{(2) Through the size of \(\Delta_j\).} Steps~1, 3 and~4 of the proof of Lemma~\ref{lem:C-cells} and the proof of
Lemma~\ref{lem:C-low}(i) require \(\Delta_j\) to exceed an absolute constant; this holds as \(\Delta_j\ge m_0^4\) and
\(m_0\ge m_*\). The conditions \(j\ge j_0'\), \(j\ge7\), \(j\ge20\) and \(j\ge165\) used there, and \(\Delta_j\le j^4\), concern
\(j>n_0\ge n_*\) and are unchanged.

\emph{(3) Lengths.} In the proof of Proposition~\ref{prop:C-comp} the second sum becomes
\(\sum_{n/2<j\le n_{\mathcal L}}e^j\Delta_j^{10A}\le e^n\sum_{m\ge m_0}e^{-m}m^{400}\), each \(m=n-j\) occurring once.
For \(m_0\ge3300\) the ratio of successive terms is at most \(e^{-1+400/3300}<1/2\), so
\(\sum_{m\ge m_0}e^{-m}m^{400}\le 2e^{-3300}3300^{400}<e^{-58}\). Thus \(\log H_0\le e^n/100\) as before once \(m_*\ge3300\) and
\(n_0\ge n_*\). The inequalities \(n\ge2n_0\) and \(T\ge\exp(e^{2n_0})\) used there are now the hypothesis and its
consequence.

The perturbation threshold \(|h_1-h_2|\le e^{-n_0}\) and the inequality \(\delta e^j>e\) in Step~4 use only \(j\ge n_0+1\),
and admissibility \eqref{eq:C-bar} is a condition on the barriers alone.
\end{proof}

\subsection*{The small primes}

For \(|h|\le2\) put
\[
 \Lambda(h)=\Re\Bigl(\varpi\sum_{\log\log p\le n_0}\bigl(p^{-1/2-i(\tau+h)}+\tfrac12p^{-1-2i(\tau+h)}\bigr)\Bigr),\qquad
 \Lambda_Z(h)=\sum_{\log\log p\le n_0}X_p(h),
\]
so that \(\Lambda_Z\) is obtained from \(\Lambda\) by \(p^{-i\tau}\mapsto Z_p\), and \((\Lambda_Z(h))_h\) is independent
of \((\mathcal Y_j(h))_{j>n_0,\,h}\). The variables \(X_p(h)\) are centred with \(|X_p(h)|\le b_p=p^{-1/2}+(2p)^{-1}\le1\),
and \(\sum_{\log\log p\le n_0}b_p^2\le1.84(n_0+1)\), by \(pb_p^2\le1.84\) and the bound
\(\sum_{p\le w}p^{-1}<\log\log w+0.993\) (\(w\ge4\)) in the proof of Lemma~\ref{lem:T-easy}. So Hoeffding's lemma gives
\begin{equation}\label{eq:D-hoeff}
 \mathbb Ee^{\lambda\Lambda_Z(h)}\le e^{\lambda^2(n_0+1)},\qquad\mathbb Ee^{\lambda|\Lambda_Z(h)|}\le2e^{\lambda^2(n_0+1)}
 \qquad(\lambda\ge0),
\end{equation}
for every \(h\) and \(\varpi\). For the block of small primes we use cells of width \(\Delta_\circ^{-1}\), where
\[
 \Delta_\circ=n^4,\qquad D^\pm_\circ=\mathcal D^\pm_{\Delta_\circ,A}\ (A=10),\qquad s_\circ=\Delta_\circ^{-A/2},\qquad
 R_\circ=\Delta_\circ^{6A},\qquad q_\circ=\lceil R_\circ\rceil.
\]
Their width depends on \(n\), not on \(n_0\) (it is at most \(1/16\) of that of any block \(j>n_0\), as
\(\Delta_j\le(n/2)^4\)), so the additive errors \(O(e^{-\Delta_\circ^{A-1}})\) of
\eqref{eq:C-Dplus} and \eqref{eq:C-Dminus} are \(O(e^{-n^{36}})\) and can be summed over all cells and all pairs of
points; the price is the degree \(\Delta_\circ^{10A}=n^{400}\), which the length budget absorbs because the block
involves only primes \(p\le\exp(e^{n_0})\).

Let barriers \(L_k\le U_k\) be given for \(n_0\le k\le n_{\mathcal L}\). We call them \emph{admissible from \(n_0\)}
if \(\max(|L_{n_0}|,|U_{n_0}|)\le n\) and, for every \(x\in[L_{n_0}-1,U_{n_0}+1]\), the barriers \(L_k-x\le U_k-x\)
(\(n_0<k\le n_{\mathcal L}\)) are admissible in the sense of \eqref{eq:C-bar}. For \(x\in\mathbb R\), \(|a'|\le1\) and
\(n_0\le\ell\le n_{\mathcal L}\) put
\[
 F_\ell(x;a')=\mathbf 1\bigl(x\in[L_{n_0}-a',U_{n_0}+a']\bigr)\,
 \mathbb P\bigl(x+\mathcal G_k\in[L_k-a',U_k+a'],\ n_0<k\le\ell\bigr),
\]
with \(\mathcal G\) the walk of Proposition~\ref{prop:C-comp}; and for \(h\ne h'\) let \(F^{(2)}(x,x';a')\) be the
analogous quantity for the pair walk \((\mathcal G,\mathcal G')\) of Lemma~\ref{lem:C-cells} (\(d=2\),
\((h_1,h_2)=(h,h')\), \(\ell=n_{\mathcal L}\)), started at \((x,x')\), with both coordinates constrained.

\begin{proposition}\label{prop:D-comp}
There is an absolute \(n_{**}\ge\max(n_*,m_*,3555)\) such that the following holds for \(n_0\ge n_{**}\), \(m_0\ge n_{**}\),
\(n\ge2n_0\), \(n=\lfloor\log\log T\rfloor\), every \(\varpi\) and barriers admissible from \(n_0\). Put
\(\eta_1=3m_0^{-3}\) and \(\widehat S_k(h)=\Lambda(h)+S_k(h)\) (\(n_0\le k\le n_{\mathcal L}\), with \(S_{n_0}=0\)).
\begin{enumerate}
\item[(a)] For \(h\ne h'\in[-2,2]\),
\[
 \mathbb P\bigl(\widehat S_k(h),\widehat S_k(h')\in[L_k,U_k]\ \forall\,n_0\le k\le n_{\mathcal L}\bigr)
 \le\bigl(1+9m_0^{-7}\bigr)\,\mathbb E\,F^{(2)}\bigl(\Lambda_Z(h),\Lambda_Z(h');\eta_1\bigr)+e^{-n^{30}}.
\]
\item[(b)] Let \(|h|\le2\), \(n_0\le\ell\le n_{\mathcal L}\), and let \(\mathcal Q\) be as in
Proposition~\ref{prop:C-comp}(b) (length at most \(\exp(e^n/100)\), supported on integers all of whose prime factors
exceed \(\exp(e^\ell)\)). Then
\[
 \mathbb E\bigl[|\mathcal Q(s_h)|^2\,\mathbf 1\bigl(\widehat S_k(h)\in[L_k,U_k],\ n_0\le k\le\ell\bigr)\bigr]
 \le\bigl(1+9m_0^{-7}\bigr)\,\|\mathcal Q\|^2\Bigl(\mathbb E\,F_\ell\bigl(\Lambda_Z(h);\eta_1\bigr)+e^{-n^{30}}\Bigr).
\]
\item[(c)] For \(|h|\le2\) and \(n_0\le\ell\le n_{\mathcal L}\),
\[
 \mathbb P\bigl(\widehat S_k(h)\in[L_k,U_k],\ n_0\le k\le\ell\bigr)
 \ge\bigl(1-m_0^{-7}\bigr)\,\mathbb E\,F_\ell\bigl(\Lambda_Z(h);-\eta_1\bigr)-e^{-n^{30}}.
\]
\end{enumerate}
\end{proposition}

So the small primes are compared with the random model, not with a Gaussian walk: the block \(\Lambda\) need not be
close to Gaussian (it contains the primes \(2,3,5,\dots\)), and for close pairs \(h,h'\) the vector
\((\Lambda_Z(h),\Lambda_Z(h'))\) may be nearly degenerate. Neither matters, because no lower bound for a cell
probability of this block is used.

\begin{proof}
\emph{Lengths.} \(\Lambda(h)\) is a combination of \((a/b)^{i\tau}\) with \(a,b\le\exp(2e^{n_0})\), supported on primes
\(p\le\exp(e^{n_0})\). A polynomial of degree at most \(2\Delta_\circ^{10A}\) in \(\Lambda(h)\), times one in
\(\Lambda(h')\), is a combination with \(a,b\le\exp(8e^{n_0}n^{400})\), and \(8e^{n_0}n^{400}\le e^n/100\) as \(n_0\le n/2\)
and \(n\ge2n_{**}\ge7110\) (\(800n^{400}\le e^{n/2}\) for \(n\ge7109\)). With the lengths in the proof of
Proposition~\ref{prop:C-comp} (and item~(3) of the proof of Lemma~\ref{lem:D-cutoffs}),
and \(\mathcal Q\) in (b), every Dirichlet polynomial below has length \(H\) with \(\log H\le3e^n/100\), so
\(H^2/T\le T^{-1/2}\).

\emph{The block of small primes.} Let \(|u|\le n+2\). By \eqref{eq:C-Dexp} and \eqref{eq:D-hoeff},
\[
 \mathbb E|D^\pm_\circ(\Lambda_Z(h)-u)|^6\le128\,\Delta_\circ^{12A}e^{12\pi\Delta_\circ^{2A}|u|}\,
 e^{(12\pi)^2\Delta_\circ^{4A}(n_0+1)}\le e^{\Delta_\circ^{5A}},
\]
as \(n_0+1\le n\le\Delta_\circ^{1/4}\); and, with \(\lambda=10\),
\(\mathbb P(|\Lambda_Z(h)-u|>R_\circ)\le2e^{100(n_0+1)+10|u|-10R_\circ}\le e^{-2R_\circ}\). Hence, exactly as in Step~1 of
the proof of Lemma~\ref{lem:C-cells}, for \(d\in\{1,2\}\), points \(h_1,\dots,h_d\) and \(u_\circ\in\mathbb R^d\) with
coordinates in \([-n-2,n+2]\),
\begin{equation}\label{eq:D-E0}
 E_\circ(u_\circ):=\mathbb E\Bigl|\prod_{i\le d}D^+_\circ\bigl(\Lambda_Z(h_i)-u^{(i)}_\circ\bigr)\Bigr|^2
 \le Q_\circ(u_\circ)+\rho_\circ,\qquad
 Q_\circ(u_\circ)=\mathbb P\bigl((\Lambda_Z(h_i))_{i\le d}\in R_{s_\circ}(u_\circ)\bigr),
\end{equation}
where \(R_s(u_\circ)=\prod_i[u^{(i)}_\circ-s,u^{(i)}_\circ+\Delta_\circ^{-1}+s]\) and \(\rho_\circ=C'e^{-n^{36}}\).
Similarly, put
\[
 w_\circ(u)=\mathbb E|D^-_\circ(\Lambda_Z(h)-u)|^2,\qquad
 \hat e_\circ(u)=Ce^{-\Delta_\circ^{A-1}}+\mathbb E\Bigl[|D^-_\circ(x)|^2\Bigl(\frac x{R_\circ}\Bigr)^{2q_\circ}\Bigr]\quad
 (x=\Lambda_Z(h)-u),
\]
and \(m_\circ(u)=\mathbb P(\Lambda_Z(h)-u\in[s_\circ,\Delta_\circ^{-1}-s_\circ])\). The second inequality of
\eqref{eq:C-Dminus} gives \(w_\circ(u)\ge(1-Ce^{-\Delta_\circ^{A-1}})m_\circ(u)\). Moreover \(\hat e_\circ(u)\le\rho_\circ\):
\eqref{eq:D-hoeff} with \(\lambda^2=m/(n_0+1)\) and \(t^{2m}\le(2m)!\lambda^{-2m}e^{\lambda|t|}\) give
\(\mathbb E\Lambda_Z^{2m}\le2(4e(n_0+1)m)^m\), so with \(m=2q_\circ\le4R_\circ\),
\[
 \mathbb E\Bigl(\frac x{R_\circ}\Bigr)^{4q_\circ}\le2^{4q_\circ}\Bigl(2\Bigl(\frac{16e(n_0+1)}{R_\circ}\Bigr)^{2q_\circ}
 +\Bigl(\frac{n+2}{R_\circ}\Bigr)^{4q_\circ}\Bigr)\le e^{-2q_\circ},
\]
while \(\mathbb E|D^-_\circ(x)|^4\le e^{\Delta_\circ^{5A}}\) as above, and the Cauchy--Schwarz inequality gives
\(\hat e_\circ(u)\le Ce^{-\Delta_\circ^{A-1}}+e^{\Delta_\circ^{5A}/2-q_\circ}\le\rho_\circ\) (enlarging \(C'\)).

The labels below range over a translate of \(\Delta_\circ^{-1}\mathbb Z\), or of \(\Delta_\circ^{-1}\mathbb Z^2\), in
\([L_{n_0}-1,U_{n_0}+1]\) or its square, so there are at most \(\mathcal N_\circ\le(\Delta_\circ(2n+2)+2)^2\le n^{11}\) of
them.

\emph{(a).} Fix offsets \(\theta_\circ\in[0,\Delta_\circ^{-1})^2\) and \(\theta\in\Theta\) (Lemma~\ref{lem:C-cells},
\(d=2\), \(\ell=n_{\mathcal L}\)), and write \((h_1,h_2)=(h,h')\). On the event in (a), let
\(u_\circ\in\theta_\circ+\Delta_\circ^{-1}\mathbb Z^2\) label the cells \([u^{(i)}_\circ,u^{(i)}_\circ+\Delta_\circ^{-1})\)
containing \(\Lambda(h_i)\), and \(u_j\) the cells of the \(Y_j(h_i)\) as in the proof of
Proposition~\ref{prop:C-comp}(a). Then \(u^{(i)}_\circ\in(L_{n_0}-\Delta_\circ^{-1},U_{n_0}]\) and, for \(n_0<k\le n_{\mathcal L}\),
\[
 \textstyle\sum_{n_0<j\le k}u^{(i)}_j\in\bigl[a^{(i)}_k,b^{(i)}_k\bigr],\qquad
 a^{(i)}_k=L_k-u^{(i)}_\circ-\Delta_\circ^{-1}-m_0^{-3},\quad b^{(i)}_k=U_k-u^{(i)}_\circ,
\]
since \(\Lambda(h_i)-u^{(i)}_\circ\in[0,\Delta_\circ^{-1})\) and \(S_k(h_i)-\sum_{n_0<j\le k}u^{(i)}_j\in[0,m_0^{-3}]\) by
\eqref{eq:D-sums}. By admissibility from \(n_0\) (with \(x=u^{(i)}_\circ\)) these bands satisfy \eqref{eq:C-ubound}; the
proof of Lemma~\ref{lem:C-cells} is unchanged when the bands depend on the coordinate \(i\). Let \(I_\theta(u_\circ)\) be
the corresponding set of Lemma~\ref{lem:C-cells}. The event in (a) is contained in the disjoint union, over \(u_\circ\)
and \(u\in I_\theta(u_\circ)\), of the events that every block lies in its cell. By the first inequality of
\eqref{eq:C-Dplus} for each block, (MV), and the independence of the blocks in the model, its probability is at most
\((1+CT^{-1/2})(1+Ce^{-\Delta_\circ^{A-1}})^2\prod_j(1+Ce^{-\Delta_j^{A-1}})^2\) times
\[
 \sum_{u_\circ}E_\circ(u_\circ)\sum_{u\in I_\theta(u_\circ)}\prod_{n_0<j\le n_{\mathcal L}}E_j(u_j).
\]
Average over \(\theta\): by Lemma~\ref{lem:C-cells} (with Lemma~\ref{lem:D-cutoffs}) the inner sum becomes at most
\((1+7m_0^{-7})\Phi(u_\circ)\), where
\[
 \Phi(u_\circ)=\mathbb P\bigl(u^{(i)}_\circ+\mathcal G^{(i)}_k\in[L_k-\Delta_\circ^{-1}-2m_0^{-3},\,U_k+2m_0^{-3}],\
 n_0<k\le n_{\mathcal L},\ i\le2\bigr)\le1 .
\]
By \eqref{eq:D-E0}, the contribution of \(\rho_\circ\) is at most \(2\rho_\circ\mathcal N_\circ\). For the contribution
of \(Q_\circ\), average over \(\theta_\circ\): by the identity of Step~5 of the proof of Lemma~\ref{lem:C-cells}, which
uses only Fubini's theorem and not the law of the block,
\[
 \Delta_\circ^2\!\int_{[0,\Delta_\circ^{-1})^2}\sum_{u_\circ}Q_\circ(u_\circ)\Phi(u_\circ)\mathbf 1_\circ(u_\circ)\,d\theta_\circ
 =\mathbb E\Bigl[\Delta_\circ^2\!\int_{\mathbb R^2}\prod_{i\le2}\mathbf 1\bigl(\Lambda_Z(h_i)-v^{(i)}\in J_\circ\bigr)
 \Phi(v)\mathbf 1_\circ(v)\,dv\Bigr],
\]
where \(J_\circ=[-s_\circ,\Delta_\circ^{-1}+s_\circ]\) and \(\mathbf 1_\circ(v)\) is the constraint
\(v^{(i)}\in(L_{n_0}-\Delta_\circ^{-1},U_{n_0}]\) (\(i\le2\)). Let \(\Lambda_Z(h_i)-v^{(i)}\in J_\circ\) for \(i\le2\). Then
\(\mathbf 1_\circ(v)=1\) implies \(\Lambda_Z(h_i)\in[L_{n_0}-2\Delta_\circ^{-1},U_{n_0}+2\Delta_\circ^{-1}]\), and \(\Phi(v)\) is
at most the conditional probability, given \(\Lambda_Z\), that
\(\Lambda_Z(h_i)+\mathcal G^{(i)}_k\in[L_k-2\Delta_\circ^{-1}-2m_0^{-3},U_k+2\Delta_\circ^{-1}+2m_0^{-3}]\) for all \(k\) and
\(i\). As \(2\Delta_\circ^{-1}+2m_0^{-3}\le\eta_1\) and the \(v\)-integral has mass \((1+2\Delta_\circ s_\circ)^2\le1+5n^{-16}\),
the main term is at most \((1+5n^{-16})\,\mathbb EF^{(2)}(\Lambda_Z(h),\Lambda_Z(h');\eta_1)\). Collecting the factors,
\((1+CT^{-1/2})(1+Ce^{-n^{36}})^2\prod_j(1+Ce^{-\Delta_j^{A-1}})^2(1+7m_0^{-7})(1+5n^{-16})\le\min(2,1+9m_0^{-7})\) for
\(n_0,m_0\ge n_{**}\), and \(4\rho_\circ\mathcal N_\circ\le4C'n^{11}e^{-n^{36}}\le e^{-n^{30}}\).

\emph{(b).} The same, with \(d=1\), the indices \(n_0<j\le\ell\), and the factor \(\mathcal Q\) treated as in the proof of
Proposition~\ref{prop:C-comp}(b): the integers in \(\mathcal Q\) are coprime to those of all blocks, and
\(\mathcal Q_Z\) is independent of them with \(\mathbb E|\mathcal Q_Z|^2=\|\mathcal Q\|^2\). For \(\ell=n_0\) there are no
blocks \(j\), and \(\Phi=1\).

\emph{(c).} If \(U_k-L_k<2\eta_1\) for some \(n_0\le k\le\ell\), the right side of (c) is negative, as
\(F_\ell(\cdot;-\eta_1)=0\); so assume the contrary. Fix offsets \(\theta_\circ\in[0,\Delta_\circ^{-1})\) and
\(\theta\in\Theta\) (\(d=1\)). For \(u_\circ\in\theta_\circ+\Delta_\circ^{-1}\mathbb Z\) with
\(u_\circ\in[L_{n_0},U_{n_0}-\Delta_\circ^{-1}]\), let \(I_\theta(u_\circ)\) be the set of Lemma~\ref{lem:C-cells} for the bands
\(a_k=L_k-u_\circ\le b_k=U_k-u_\circ-\Delta_\circ^{-1}-m_0^{-3}\), which satisfy \eqref{eq:C-ubound} by admissibility from
\(n_0\). If \(\Lambda(h)-u_\circ\in[0,\Delta_\circ^{-1}]\), \(u\in I_\theta(u_\circ)\) and \(Y_j(h)-u_j\in[0,\Delta_j^{-1}]\) for
all \(j\), then \(\widehat S_{n_0}(h)\in[L_{n_0},U_{n_0}]\) and
\(\widehat S_k(h)\in[u_\circ+\sum_{n_0<j\le k}u_j,\,u_\circ+\sum_{n_0<j\le k}u_j+\Delta_\circ^{-1}+m_0^{-3}]\subset[L_k,U_k]\). Up to null sets these events are disjoint, so the probability in (c) is at least
\(\sum_{u_\circ}\sum_{u\in I_\theta(u_\circ)}\mathbb E\,I_\circ\prod_jI_j\), with \(I_\circ=\mathbf 1(\Lambda(h)-u_\circ\in
[0,\Delta_\circ^{-1}])\) and \(I_j\) as in the proof of Proposition~\ref{prop:C-comp}(c). Define \(W_\circ\) and
\(e_\circ\) from \(D^-_\circ\), \(R_\circ\), \(q_\circ\) as \(W_j\) and \(e_j\) are defined there, so that
\(I_\circ\ge\max(0,W_\circ-e_\circ)\). For \(j\in J\), Lemma~\ref{lem:C-low}(i) with
Lemma~\ref{lem:D-cutoffs} gives \(\hat e_j\le2\Delta_j^{-10}w_j\) and \(w_j\ge(1-\Delta_j^{-10})m_j\).
For the initial block we use the additive estimate \(\hat e_\circ\le\rho_\circ\) proved above.
Applying \eqref{eq:C-tele} to all the blocks and then (MV) gives
\begin{align*}
 \mathbb E\,I_\circ\prod_jI_j&\ge\bigl(1-CT^{-1/2}\bigr)w_\circ\prod_jw_j
 -\bigl(1+CT^{-1/2}\bigr)\Bigl(\hat e_\circ\prod_jw_j+w_\circ\sum_i\hat e_i\prod_{j\ne i}w_j\Bigr)\\
 &\ge\bigl(1-m_0^{-30}\bigr)\,m_\circ(u_\circ)\prod_jm_j(u_j)-2\rho_\circ\prod_jw_j(u_j).
\end{align*}
For the error term: on \(|x|\le\Delta_j^{6A}\) the first inequality of \eqref{eq:C-Dminus} gives
\(|D^-_j(x)|^2\le\mathbf 1(x\in[0,\Delta_j^{-1}])+Ce^{-\Delta_j^{A-1}}\), and \eqref{eq:C-Dexp} holds for \(D^-_j\); so
Steps~1--4 of the proof of Lemma~\ref{lem:C-cells}, with \(D^-_j\) in place of \(D^+_j\), give
\(w_j(u_j)\le(1+2\Delta_j^{-10})Q_j(u_j)\), and Step~5 gives
\(\frac1{|\Theta|}\int_\Theta\sum_{u\in I_\theta(u_\circ)}\prod_jw_j(u_j)\,d\theta\le\prod_j(1+2\Delta_j^{-10})(1+2\Delta_j^{-2})\le2\).
Summed over the at most \(\mathcal N_\circ\) labels \(u_\circ\), the error is at most \(4\rho_\circ\mathcal N_\circ\le
e^{-n^{30}}\). For the main term, Lemma~\ref{lem:C-low}(ii) gives, after averaging over \(\theta\), at least
\((1-m_0^{-15})\Psi(u_\circ)\), with \(\Psi(x)=\mathbb P(x+\mathcal G_k\in[L_k+m_0^{-3},\,U_k-\Delta_\circ^{-1}-m_0^{-3}],\
n_0<k\le\ell)\). Averaging over \(\theta_\circ\) as in (a),
\begin{multline*}
 \Delta_\circ\!\int_0^{\Delta_\circ^{-1}}\sum_{u_\circ}m_\circ(u_\circ)\Psi(u_\circ)\mathbf 1^-_\circ(u_\circ)\,d\theta_\circ
 =\mathbb E\Bigl[\Delta_\circ\!\int\mathbf 1\bigl(\Lambda_Z(h)-v\in[s_\circ,\Delta_\circ^{-1}-s_\circ]\bigr)\Psi(v)
 \mathbf 1^-_\circ(v)\,dv\Bigr]\\
 \ge\bigl(1-2n^{-16}\bigr)\,\mathbb EF_\ell\bigl(\Lambda_Z(h);-\eta_1\bigr),
\end{multline*}
where \(\mathbf 1^-_\circ(v)\) is the constraint \(v\in[L_{n_0},U_{n_0}-\Delta_\circ^{-1}]\). Indeed, if
\(\Lambda_Z(h)-v\in[s_\circ,\Delta_\circ^{-1}-s_\circ]\) and \(\Lambda_Z(h)\in[L_{n_0}+\eta_1,U_{n_0}-\eta_1]\), the constraint
holds, and \(\Psi(v)\ge\mathbb P(\Lambda_Z(h)+\mathcal G_k\in[L_k+\eta_1,U_k-\eta_1],\ n_0<k\le\ell)\) given \(\Lambda_Z\), as
\(\Delta_\circ^{-1}+m_0^{-3}\le\eta_1\). Collecting the factors gives (c) for \(n_0,m_0\ge n_{**}\). For \(\ell=n_0\) there
are no blocks \(j\): \(I_\theta(u_\circ)\) consists of the empty tuple, the products over \(j\) are empty, \(\Psi=1\), the
error is \(2\rho_\circ\) per label, and Lemma~\ref{lem:C-low} is not used.
\end{proof}

\subsection*{The law of the small primes}

Put \(V_\circ=\sum_{\log\log p\le n_0}\bigl(\frac1{2p}+\frac1{8p^2}\bigr)\), the variance of \(\Lambda_Z(h)\)
(Lemma~\ref{lem:C-cov}). For \(|h|,|h'|\le2\) put \(\bar\Lambda=\frac12(\Lambda_Z(h)+\Lambda_Z(h'))\), and let \(\bar V\) be
its variance; by Lemma~\ref{lem:C-cov} and the Cauchy--Schwarz inequality, \(\bar V\le V_\circ\).

\begin{lemma}\label{lem:D-tilt}
There is an absolute \(C\) such that for \(n_0\ge1\), \(|h|,|h'|\le2\), every \(\varpi\) and real \(|\lambda|\le4\), the
following hold, where \((\Lambda^\flat,V^\flat)\) is either \((\Lambda_Z(h),V_\circ)\) or \((\bar\Lambda,\bar V)\):
\begin{enumerate}
\item[(i)] \(|V_\circ-\frac{n_0}2|\le C\);
\item[(ii)] \(\bigl|\log\mathbb Ee^{\lambda\Lambda^\flat}-\frac{\lambda^2}2V^\flat\bigr|\le C\);
\item[(iii)] under the probability \(\mathbb Q_\lambda\) with density \(e^{\lambda\Lambda^\flat}/\mathbb Ee^{\lambda\Lambda^\flat}\)
with respect to \(\mathbb P\), \(|\mathbb E_{\mathbb Q_\lambda}\Lambda^\flat-\lambda V^\flat|\le C\) and
\(|\operatorname{Var}_{\mathbb Q_\lambda}\Lambda^\flat-V^\flat|\le C\).
\end{enumerate}
In particular \(\mathbb E_{\mathbb Q_\lambda}|\Lambda^\flat|\le\bigl(\mathbb E_{\mathbb Q_\lambda}(\Lambda^\flat)^2\bigr)^{1/2}
\le\bigl((4V_\circ+C)^2+V_\circ+C\bigr)^{1/2}\le4V_\circ+C+\frac12\le2n_0+5C+1\).
\end{lemma}

\begin{proof}
(i) is Mertens' theorem \eqref{eq:C-mertens} (\(\log\log\exp(e^{n_0})=n_0\)) and \(\sum_pp^{-2}<1\). For (ii) and (iii),
\(\Lambda^\flat\) is the sum of the independent variables \(X_p\), where \(X_p=X_p(h)\) or
\(X_p=\frac12(X_p(h)+X_p(h'))\); in both cases \(X_p\) is centred and \(|X_p|\le b_p\). So the three quantities are the
sums over \(p\) of \(\psi_p(\lambda)\), \(\psi_p'(\lambda)\) and \(\psi_p''(\lambda)\), where
\(\psi_p=\log\mathbb Ee^{\lambda X_p}\). Let \(v_p=\mathbb EX_p^2\le b_p^2\), so that \(\sum_pv_p=V^\flat\). As \(\mathbb EX_p=0\) and \(|X_p|\le b_p\le1\), Taylor's formula gives, for \(|\lambda|\le4\)
and \(r=0,1,2\), \(\bigl|\mathbb E X_p^re^{\lambda X_p}-\mathbb E X_p^r(1+\lambda X_p+\frac12\lambda^2X_p^2)\bigr|\le
\frac{64}6e^4b_p^3\); hence \(\mathbb Ee^{\lambda X_p}=1+\frac12\lambda^2v_p+O(b_p^3)\),
\(\mathbb EX_pe^{\lambda X_p}=\lambda v_p+O(b_p^3)\) and \(\mathbb EX_p^2e^{\lambda X_p}=v_p+O(b_p^3)\), with absolute
constants. Since \(\mathbb Ee^{\lambda X_p}\ge1\) by Jensen's inequality, and \(v_p\le b_p^2\),
\(\psi_p(\lambda)=\frac12\lambda^2v_p+O(b_p^3)\), \(\psi_p'(\lambda)=\lambda v_p+O(b_p^3)\) and
\(\psi_p''(\lambda)=v_p+O(b_p^3)\). Summing over \(p\), with \(\sum_pb_p^3\le1.84^{3/2}\sum_pp^{-3/2}<\infty\), gives (ii)
and (iii). The last assertion follows from (iii), \(\mathbb E_{\mathbb Q_\lambda}(\Lambda^\flat)^2=(\mathbb E_{\mathbb Q_\lambda}
\Lambda^\flat)^2+\operatorname{Var}_{\mathbb Q_\lambda}\Lambda^\flat\), \(V^\flat\le V_\circ\), the inequality
\((a^2+w)^{1/2}\le a+w/(2a)\) with \(a=4V_\circ+C\ge w=V_\circ+C\), and (i).
\end{proof}

\subsection*{The right-tail setting}

In the rest of this appendix \(n=\lfloor\log\log T\rfloor\) and \(\alpha=1-\frac34\frac{\log n}n\).
Fix \(B\ge1\). Choose \(b_0\ge1\) sufficiently large in terms of \(B\), then a large integer \(g\) in terms of
\(b_0\), and finally \(y_0\) sufficiently large in terms of \(B,b_0,g\). These choices precede that of the lower
threshold for \(T\). Let \(y_0\le y\le B\sqrt n\), \(T\) be sufficiently large, and put
\[
 n_0=\lfloor y/50\rfloor,\quad n_{\mathcal L}=n-g,\quad N=n_{\mathcal L}-n_0,\quad r_k=\min(k,n-k),\quad
 \bar U=y+\alpha n_0,
\]
and, for \(n_0\le k\le n_{\mathcal L}\),
\[
 U_k=y+\alpha k-10\log r_k,\qquad L_k=-10+\Bigl(\alpha+\frac y{n_{\mathcal L}}\Bigr)k-r_k^{3/4}.
\]
The \emph{starred} barriers are \(L^*_k=L_k\), \(U^*_k=U_k\) for \(k<n_{\mathcal L}\), and
\(L^*_{n_{\mathcal L}}=U_{n_{\mathcal L}}-b_0-1\), \(U^*_{n_{\mathcal L}}=U_{n_{\mathcal L}}-b_0\). We take
\(g\ge n_{**}\), and \(y_0\ge b_0\) so large that \(n_0\ge\max(g,j_0')\). Then \(m_0=g\), so \(\eta_1=3g^{-3}\le\frac14\) is a
constant. We have \(n_0\le B\sqrt n/50\), \(n\ge2n_0\), \(N\ge2n/3\) and
\[
 \frac{yn_0^{1/4}}{n_{\mathcal L}}\ll_B n^{-3/8},\quad
 yn_{\mathcal L}^{-3/4}\ll_B n^{-1/4},\quad
 2(1-\alpha)y\ll_B n^{-1/2}\log n .
\]
In particular \(yn_0/n_{\mathcal L}\le n_0^{3/4}/4\).
The hypotheses of Proposition~\ref{prop:D-comp} on \(n_0,m_0,n\) hold.
The restriction \(n_0^{10}\le n\) used for the band in Appendix~\ref{app:two} does not enter the
unequal-cutoff comparison, Lemma~\ref{lem:C-kernel} or \eqref{eq:C-conc}.
We prove the lower bound for the band here. From the proof of Lemma~\ref{lem:C-scale}(iii)
we use only estimates for stopped Brownian motion.
Constants \(C,c\) may depend on \(B,b_0,g\) unless called absolute. Let \(C_0\ge1\) be an absolute
constant such that \(\sum_{j>n_0}|\mathfrak s_j^2-\frac12|\le C_0\) (Lemma~\ref{lem:C-two}(i)) and such that
\eqref{eq:C-varsum} holds for every pair \(h,h'\) with \(e^{-n_{\mathcal L}}\le|h-h'|\le e^{-n_0}\), with the present \(n_0\) and
\(n_{\mathcal L}\) (its proof in Lemma~\ref{lem:C-case3} uses only \(j>n_0\ge j_0'\) and \eqref{eq:D-sums}).

\emph{Admissibility.} Both families of barriers are admissible from \(n_0\), and \(L_k<U_k\) for all \(k\). Indeed
\(|U_{n_0}|\le y+n_0\le n\) and \(|L_{n_0}|\le11+n_0+n_0^{3/4}\le n\), and
\(U_k-L_k=10+y(n_{\mathcal L}-k)/n_{\mathcal L}+r_k^{3/4}-10\log r_k>0\) as \(r_k\ge g\). For
\(n_0<j\le n_{\mathcal L}\) let \(r=r_j\); then \(r\ge\min(n_0+1,g)=g\), \(r_{j-1}\le r+1\), \(\Delta_j^{1/4}=r\), and
\begin{gather*}
 U_j-L_{j-1}=\frac{y(n_{\mathcal L}-j+1)}{n_{\mathcal L}}+\alpha+10-10\log r+r_{j-1}^{3/4},\\
 L_j-U_{j-1}=-\frac{y(n_{\mathcal L}-j)}{n_{\mathcal L}}+\alpha-10-r^{3/4}+10\log r_{j-1},
\end{gather*}
so both are at most \(y(n_{\mathcal L}-j+1)/n_{\mathcal L}+11+(r+1)^{3/4}+10\log(r+1)\) in absolute value. If
\(j\le n/2\), then \(r=j>n_0\) and \(y\le50(n_0+1)\le50r\); if \(j>n/2\), then \(r=n-j=g+n_{\mathcal L}-j\) and
\(y(n_{\mathcal L}-j+1)/n_{\mathcal L}\le yr/n_{\mathcal L}\le r\). In both cases the bound is at most
\(100r-b_0-6\), as \(r\ge g\). For the starred family only \(j=n_{\mathcal L}\) changes:
\(|U^*_{n_{\mathcal L}}-L_{n_{\mathcal L}-1}|\le|U_{n_{\mathcal L}}-L_{n_{\mathcal L}-1}|+b_0\) and
\(|L^*_{n_{\mathcal L}}-U_{n_{\mathcal L}-1}|\le b_0+1+|U_{n_{\mathcal L}}-U_{n_{\mathcal L}-1}|\le b_0+3\). Finally, for \(x\in[L_{n_0}-1,U_{n_0}+1]\),
the numbers \(|U_{n_0+1}-x|\) and \(|L_{n_0+1}-x|\) are at most \(1\) plus the largest of
\(|U_{n_0+1}-L_{n_0}|\), \(|L_{n_0+1}-U_{n_0}|\), \(|U_{n_0+1}-U_{n_0}|\le1\) and \(|L_{n_0+1}-L_{n_0}|\le3\), hence at most
\(100(n_0+1)-2=100\Delta_{n_0+1}^{1/4}-2\). This is \eqref{eq:C-bar} for the barriers \(L_k-x\le U_k-x\).

We write \(F_\ell(x;a')\) for the function of Proposition~\ref{prop:D-comp} with the barriers \((L_k,U_k)\), and
\(F_*(x;a')\), \(F^{(2)}_*(x,x';a')\) for the functions with the starred barriers and \(\ell=n_{\mathcal L}\). If
\(\mathcal G\) is replaced by another walk \(\mathcal G^+\) with \(\mathcal G^+_{n_0}=0\) and independent centred Gaussian
steps, we write \(F^+_\ell\) and \(F^+_*\). Put
\begin{gather*}
 \Gamma_\ell=\frac{y(n_{\mathcal L}-\ell)}{n_{\mathcal L}}+11+r_\ell^{3/4},\\
 Z_*=\bigl[\bar U-10\log g-b_0-2,\ \bar U-10\log g-b_0+1\bigr],\qquad
 \mathcal X_0=\bigl[L_{n_0}+\tfrac12n_0^{3/4},\ \bar U-\tfrac y2\bigr].
\end{gather*}
Since \(U_{n_0+i}-\alpha i=\bar U-10\log r_{n_0+i}\) and
\(L_{n_0+i}-\alpha i=\bar U-10-y(N-i)/n_{\mathcal L}-r_{n_0+i}^{3/4}\) for \(0\le i\le N\), the walk
\(x+\mathcal G_{n_0+i}-\alpha i\) stays below \(\bar U\) up to the logarithmic indentation, and the barriers fix its
distance below \(\bar U\) at time \(n_{\mathcal L}\) to \(10\log g+b_0+O(1)\) (starred) or to at most \(\Gamma_\ell\) at
time \(\ell\).

\begin{lemma}\label{lem:D-band}
\begin{enumerate}
\item[(i)] Let \(\mathcal G^+\) have step variances \(v_j\in[\frac1{15},2]\) with
\(\sum_{n_0<j\le n_{\mathcal L}}|v_j-\frac12|\le C_0'\). There is \(C=C(C_0',b_0,g)\) such that for real \(x\le\bar U+1\),
\(n_0<\ell\le n_{\mathcal L}\) and \(t=\ell-n_0\),
\begin{align*}
 F^+_\ell(x;1)&\le C\,(2+\bar U-x)\,(2+\Gamma_\ell)^2\,(1+t)^{-3/2}\,e^{-\alpha^2t-2\alpha(\bar U-x)+2\alpha\Gamma_\ell},\\
 F^+_*(x;1)&\le C\,(2+\bar U-x)\,(1+N)^{-3/2}\,e^{-\alpha^2N-2\alpha(\bar U-x)},
\end{align*}
and both vanish for \(x>\bar U+1\).
\item[(ii)] There is a \(c>0\) depending only on \(B\) such that for \(x\in\mathcal X_0\),
\[
 F_*(x;-\eta_1)\ge c\,(\bar U-x)\,(1+N)^{-3/2}\,e^{-\alpha^2N-2\alpha(\bar U-x)}.
\]
\item[(iii)] For \(|h|\le2\) and \(n_0<\ell\le n_{\mathcal L}\),
\begin{gather*}
 \mathbb EF_\ell\bigl(\Lambda_Z(h);\eta_1\bigr)\le C\,y\,(2+\Gamma_\ell)^2\,(1+\ell-n_0)^{-3/2}\,
 e^{-\alpha^2\ell-2\alpha y+2\alpha\Gamma_\ell},\\
 c\,y\,(1+N)^{-3/2}e^{-\alpha^2n_{\mathcal L}-2\alpha y}\le\mathbb EF_*\bigl(\Lambda_Z(h);-\eta_1\bigr),\\
 \mathbb EF_*\bigl(\Lambda_Z(h);\eta_1\bigr)\le C\,y\,(1+N)^{-3/2}e^{-\alpha^2n_{\mathcal L}-2\alpha y},
\end{gather*}
with \(c>0\) depending only on \(B\).
\end{enumerate}
\end{lemma}

Parts (i) and (iii) are the right-tail analogue of \eqref{eq:C-pl}, and (ii) of Lemma~\ref{lem:C-scale}(iii). In
(iii) the small primes enter through their tilted law (Lemma~\ref{lem:D-tilt}): the factor
\(\mathbb Ee^{2\alpha\Lambda_Z}=e^{\alpha^2n_0+O(1)}\) turns the factor \(e^{-2\alpha^2n_0}\) coming from
\(e^{-2\alpha\bar U}\) into \(e^{-\alpha^2n_0}\), which completes \(e^{-\alpha^2t}\) to \(e^{-\alpha^2\ell}\); the
tilted mean and variance control the linear weight and, in the lower bound, the probability of \(\mathcal X_0\). Here
both directions of Lemma~\ref{lem:D-tilt}(ii) are needed: \eqref{eq:D-hoeff} would lose a factor of order \(e^{3n_0}\) in the
upper bound and gives no lower bound.

\begin{proof}
(i) Let \(C_1=C_1(\max(C_0',1))\) be the constant of Lemma~\ref{lem:C-kernel}; its hypotheses hold for \(\mathcal G^+\),
as \(|\sum_{n_0<j\le n_0+k}v_j-\frac k2|\le C_0'\). Put \(X_i=x+\mathcal G^+_{n_0+i}-\alpha i\) (\(0\le i\le t\)) and
\(H=\bar U+1\). On the event in \(F^+_\ell(x;1)\), \(X_0=x\le U_{n_0}+1\le H\), \(X_i\le U_{n_0+i}+1-\alpha i\le H\) for
\(i\le t\) (as \(\log r_k\ge0\)), and \(X_t\ge L_\ell-1-\alpha t=\bar U-\Gamma_\ell\), since \(N-t=n_{\mathcal L}-\ell\).
So Lemma~\ref{lem:C-kernel} with \(Z=[\bar U-\Gamma_\ell,H]\) gives
\begin{align*}
 F^+_\ell(x;1)&\le C_1\frac{2+\bar U-x}{(1+t)^{3/2}}e^{-\alpha^2t}\int_Z(1+H-z)e^{2\alpha(x-z)}\,dz\\
 &\le C_1\frac{(2+\bar U-x)(2+\Gamma_\ell)^2}{(1+t)^{3/2}}e^{-\alpha^2t-2\alpha(\bar U-x)+2\alpha\Gamma_\ell}.
\end{align*}
For \(F^+_*\) take \(\ell=n_{\mathcal L}\), so \(t=N\); now \(X_N\in[U_{n_{\mathcal L}}-b_0-2-\alpha N,\,
U_{n_{\mathcal L}}-b_0+1-\alpha N]=Z_*\), as \(U_{n_{\mathcal L}}-\alpha N=\bar U-10\log g\). Lemma~\ref{lem:C-kernel} with
\(Z=Z_*\) and \(\int_{Z_*}(1+H-z)e^{2\alpha(x-z)}dz\le3(10\log g+b_0+4)e^{2(10\log g+b_0+2)}e^{-2\alpha(\bar U-x)}\)
give the second bound. Both functions vanish for \(x>U_{n_0}+1\), and \(U_{n_0}\le\bar U\).

(ii) Let \(A_k=\sum_{n_0<j\le k}\mathfrak s_j^2\), so that \(|A_{n_0+i}-\frac i2|\le C_0\), and put \(D_0=2C_0\),
\(\sigma=A_{n_{\mathcal L}}\), \(\tau_i=A_{n_0+i}\) and \(\chi_i=\alpha(2\tau_i-i)\), so \(|\chi_i|\le D_0\). Fix
\(x\in\mathcal X_0\) and put \(d_0=\bar U-x\). Then \(y/2\le d_0\le\bar U-L_{n_0}-\frac12n_0^{3/4}
=10+yN/n_{\mathcal L}+\frac12n_0^{3/4}\), and \(x\in[L_{n_0}+\eta_1,U_{n_0}-\eta_1]\), as \(y/2\ge10\log n_0+1\). Let
\(E_-\) be the event in \(F_*(x;-\eta_1)\), and let \(\mathbb Q\) have density
\(\exp(2\alpha\mathcal G_{n_{\mathcal L}}-2\alpha^2\sigma)\) with respect to \(\mathbb P\). Under \(\mathbb Q\) the steps
of \(\mathcal G\) are independent with means \(2\alpha\mathfrak s_j^2\) and variances \(\mathfrak s_j^2\), so
\((\mathcal G_{n_0+i}-2\alpha\tau_i)_{0\le i\le N}\) has the law of \((\beta(\tau_i))_{0\le i\le N}\) for a standard
Brownian motion \(\beta\), and
\[
 x+\mathcal G_{n_0+i}-\alpha i=\bar U-V(\tau_i)+\chi_i,\qquad V(s)=d_0-\beta(s)\quad(0\le s\le\sigma).
\]
On \(E_-\), \(x+\mathcal G_{n_{\mathcal L}}\le U_{n_{\mathcal L}}-b_0\le\bar U+\alpha N\), so
\(\mathcal G_{n_{\mathcal L}}\le d_0+\alpha N\); as \(2\sigma\ge N-2C_0\),
\(d\mathbb P/d\mathbb Q=\exp(-2\alpha\mathcal G_{n_{\mathcal L}}+2\alpha^2\sigma)\ge e^{-2C_0}e^{-\alpha^2N-2\alpha d_0}\)
there. By the formulas for \(U_{n_0+i}-\alpha i\) and \(L_{n_0+i}-\alpha i\) above, and \(\eta_1\le\frac14\), \(E_-\)
contains the event \(E_V\) that \(V(\sigma)\in\mathcal J:=[10\log g+b_0+\eta_1+\chi_N,\,10\log g+b_0+1-\eta_1+\chi_N]\), an
interval of length at least \(\frac12\), and
\[
 10\log r_{n_0+i}+1+D_0\le V(\tau_i)\le R_i:=9-D_0+\frac{y(N-i)}{n_{\mathcal L}}+r_{n_0+i}^{3/4}\qquad(0<i<N).
\]
Hence \(F_*(x;-\eta_1)\ge e^{-2C_0}e^{-\alpha^2N-2\alpha d_0}\,\mathbb Q(E_V)\).

\emph{Continuous barriers.} In this proof let \(D_1=1+D_0+\sup_{m\ge0}\bigl(10\log(1+m)-((m/2-D_0)_+)^{1/4}\bigr)\), an
absolute constant, and put \(f_1=10\log n_0+D_1\), \(f_2=10\log g+D_1\), \(b_*=10\log g+b_0+D_0+1\),
\(\lambda_{\mathrm i}=\frac14n_0^{3/4}\), \(\lambda_{\mathrm f}=b_0+\frac14g^{3/4}\), and
\begin{alignat*}{2}
 u(s)&=f_1+s^{1/4},&\quad v(s)&=d_0+\lambda_{\mathrm i}+s^{0.55}\qquad(s\le\tfrac\sigma2),\\
 u(s)&=f_2+(\sigma-s)^{1/4},&\quad v(s)&=b_*+\lambda_{\mathrm f}+(\sigma-s)^{0.55}\qquad(s>\tfrac\sigma2).
\end{alignat*}
We claim that \(\{u\le V\le v\text{ on }[0,\sigma]\}\cap\{V(\sigma)\in\mathcal J\}\subset E_V\). Let \(0<i<N\) and
\(m=N-i\). We use \(r_{n_0+i}\le n_0+i\), \(r_{n_0+i}\le n-n_0-i=g+m\), \(i/2-C_0\le\tau_i\le i/2+C_0\) and
\(m/2-D_0\le\sigma-\tau_i\le m/2+D_0\); the inequality \((w_1+w_2)^{3/4}\ge2^{-1/4}(w_1^{3/4}+w_2^{3/4})\) (\(w_1,w_2\ge0\));
\(yi/n_{\mathcal L}\le i^{3/4}\,yn_{\mathcal L}^{-3/4}\le0.04\,i^{3/4}\); and
\((w/2+D_0)^{0.55}\le0.69\,w^{0.55}+D_0\le0.8\,w^{3/4}+1+D_0\) for \(w\ge0\).

\emph{Floor.} If \(\tau_i\le\sigma/2\), then \(10\log r_{n_0+i}+1+D_0\le10\log n_0+10\log(1+i)+1+D_0\le
f_1+((i/2-D_0)_+)^{1/4}\le u(\tau_i)\). If \(\tau_i>\sigma/2\), then likewise
\(10\log r_{n_0+i}+1+D_0\le10\log g+10\log(1+m)+1+D_0\le f_2+((m/2-D_0)_+)^{1/4}\le u(\tau_i)\).

\emph{Ceiling, \(\tau_i\le\sigma/2\).} Then \(i/2-C_0\le\sigma/2\le N/4+C_0/2\), so \(n_0+i\le(n_0+n_{\mathcal L})/2+3C_0\).
If \(n_0+i\le n/2\), then \(r_{n_0+i}=n_0+i\) and, by the bound for \(d_0\),
\begin{align*}
 R_i-d_0&\ge-1-D_0-\frac{yi}{n_{\mathcal L}}+2^{-1/4}\bigl(n_0^{3/4}+i^{3/4}\bigr)-\tfrac12n_0^{3/4}\\
 &\ge0.34\,n_0^{3/4}-1-D_0+0.8\,i^{3/4}\ge\lambda_{\mathrm i}+0.8\,i^{3/4}+1+D_0,
\end{align*}
for \(y\ge y_0\), and \(v(\tau_i)-d_0=\lambda_{\mathrm i}+\tau_i^{0.55}\le\lambda_{\mathrm i}+(i/2+D_0)^{0.55}\), which is
at most the right side. If \(n_0+i>n/2\), then \(r_{n_0+i}=n-n_0-i\ge(n+g-n_0)/2-3C_0\ge n/3\), and
\(R_i-d_0\ge(n/3)^{3/4}-1-D_0-y-\frac12n_0^{3/4}\ge\lambda_{\mathrm i}+(n+D_0)^{0.55}\ge v(\tau_i)-d_0\) for \(T\) large.

\emph{Ceiling, \(\tau_i>\sigma/2\).} Then \(i/2+C_0>\sigma/2\ge N/4-C_0/2\), so \(m<N/2+3C_0\) and
\(n_0+i>(n_0+n_{\mathcal L})/2-3C_0\). If \(n_0+i\ge n/2\), then \(r_{n_0+i}=g+m\) and
\[
 R_i-b_*\ge8-2D_0-10\log g-b_0+2^{-1/4}\bigl(g^{3/4}+m^{3/4}\bigr)\ge\lambda_{\mathrm f}+0.8\,m^{3/4}+1+D_0,
\]
because \(0.59\,g^{3/4}-10\log g\ge2b_0+3D_0\) for \(g\) large depending on \(b_0\); and
\(v(\tau_i)-b_*\le\lambda_{\mathrm f}+(m/2+D_0)^{0.55}\) is at most the right side. If \(n_0+i<n/2\), then
\(r_{n_0+i}=n_0+i>(n_0+n_{\mathcal L})/2-3C_0\ge n/3\), and
\(R_i-b_*\ge(n/3)^{3/4}-2D_0-10\log g-b_0\ge\lambda_{\mathrm f}+(n+D_0)^{0.55}\ge v(\tau_i)-b_*\) for \(T\) large. This
proves the claim.

\emph{The bridge.} Write \(\mathbb P^{(\sigma,b)}_{(0,d_0)}\) for the law of the Brownian bridge \(V\) from \(d_0\) at
time \(0\) to \(b\) at time \(\sigma\), and \(\varphi_s\) for the \(\mathcal N(0,s)\) density. Then
\[
 \mathbb Q(E_V)\ge\int_{\mathcal J}\varphi_\sigma(b-d_0)\,
 \mathbb P^{(\sigma,b)}_{(0,d_0)}\bigl(u\le V\le v\text{ on }[0,\sigma]\bigr)\,db .
\]
Fix \(b\in\mathcal J\) and put \(a_1=d_0-f_2\) and \(b_1=b-f_2\), the heights of the endpoints above the level \(f_2\);
note \(f_2\le f_1\) (as \(n_0\ge g\)), so \(u\ge f_2\). For \(y\ge y_0\), \(d_0/2\le a_1\le2y\) (as
\(d_0\ge y/2\ge2f_2\) and \(d_0\le10+y+\frac12n_0^{3/4}\)), and \(b_0/2\le b_1\le2b_0\le2y\) for \(b_0\) large, as
\(b_1\in[b_0-D_0-D_1,\,b_0+1+D_0-D_1]\). Since \(N=n-g-n_0=n-O_{B,g}(\sqrt n)\), we have \(n/3\le N/2-C_0\le\sigma\le n\). Thus
\[
 \frac{(b_1-a_1)^2}{2\sigma}\le\frac{2y^2}{\sigma}\le6B^2,\qquad
 \frac{2a_1b_1}{\sigma}\le\frac{8yb_0}{\sigma}\le\frac{24Bb_0}{\sqrt n}\le1
\]
for \(T\) large. By the reflection principle \cite[Lemma~15]{ABR2},
\[
 \mathbb P^{(\sigma,b)}_{(0,d_0)}\bigl(V\ge f_2\text{ on }[0,\sigma]\bigr)=1-e^{-2a_1b_1/\sigma}\ge\frac{a_1b_1}\sigma .
\]
Let \(\gamma\) be a Brownian motion started at \(z>0\), with law \(\mathbb P_z\), and \(\vartheta\) its hitting time of
\(0\). Put \(D_B=e^{6B^2}\). For the killed density \(k_s(z,b_1)=\varphi_s(b_1-z)(1-e^{-2zb_1/s})\),
the preceding estimates give
\[
 k_\sigma(a_1,b_1)\ge\frac{a_1b_1}{D_B\sigma\sqrt{2\pi\sigma}},\qquad
 k_{\sigma-s}(z,b_1)\le\frac{4zb_1}{\sigma\sqrt{\pi\sigma}}\quad(0\le s\le\sigma/2).
\]
Applying the strong Markov property as in Lemma~\ref{lem:C-scale}(iii), for a stopping time \(S\) of
\(\gamma=V-f_2\) we obtain
\[
 \mathbb P^{(\sigma,b)}_{(0,d_0)}\bigl(S\le\tfrac\sigma2\bigm|V\ge f_2\text{ on }[0,\sigma]\bigr)
 \le\frac{8D_B}{a_1}\,\mathbb E_{a_1}\bigl[\gamma_S;\,S\le\tfrac\sigma2,\ S<\vartheta\bigr].
\]
Under \(\mathbb P^{(\sigma,b)}_{(0,d_0)}\) the reversed path \(V(\sigma-\cdot)\) has the law
\(\mathbb P^{(\sigma,d_0)}_{(0,b)}\), and \(\{V\ge f_2\text{ on }[0,\sigma]\}\) is invariant under \(s\mapsto\sigma-s\);
since the two inequalities are symmetric in \((a_1,b_1)\), the same bound holds for the reversed path with \(a_1\)
replaced by \(b_1\). Let \(u_{\mathrm f}(s)=f_2+(\sigma-s)^{1/4}\) and \(v_{\mathrm f}(s)=b_*+\lambda_{\mathrm f}+(\sigma-s)^{0.55}\) for
\(s\in[\sigma/2,\sigma]\), the second-half formulas extended to \(s=\sigma/2\); as \(u=u_{\mathrm f}\) and \(v=v_{\mathrm f}\) on
\((\sigma/2,\sigma]\), the complement of \(\{u\le V\le v\text{ on }[0,\sigma]\}\) is contained in the union of
\(\{V<u\text{ somewhere on }[0,\sigma/2]\}\), \(\{V>v\text{ somewhere on }[0,\sigma/2]\}\),
\(\{V<u_{\mathrm f}\text{ somewhere on }[\sigma/2,\sigma]\}\) and \(\{V>v_{\mathrm f}\text{ somewhere on }[\sigma/2,\sigma]\}\). We show that,
given \(V\ge f_2\) on \([0,\sigma]\), each of these four events has conditional probability at most \(\frac18\).
It suffices to bound each stopped expectation, multiplied by \(8/a_1\) or \(8/b_1\), by \(1/(8D_B)\).
In addition to the preceding requirements, take \(b_0\ge\max\{1200D_B,2(D_0+D_1+1)\}\) so large that \(60(2/b_0)^{1/2}\) and
\(\sup_{\lambda\ge b_0}\varepsilon(\lambda)\) are both at most \(1/(8D_B)\), where
\(\varepsilon\) is the function in the proof of Lemma~\ref{lem:C-scale}(iii).
These conditions depend only on \(B\) and precede the choices of \(g\) and \(y_0\).

\emph{First half, floor.} Here \(u-f_2=\Delta_f+s^{1/4}\) with \(\Delta_f=f_1-f_2=10\log(n_0/g)\in[0,10\log y]\). Let
\(S=\inf\{s:\gamma_s\le\Delta_f+s^{1/4}\}\); then \(0<S<\vartheta\) and \(\gamma_S=\Delta_f+S^{1/4}\). Put
\(L_0=b_0^4(1+\Delta_f)^2\). Then \(\mathbb E_{a_1}[\gamma_S;S\le L_0]\le\Delta_f+L_0^{1/4}\), and for \(L\ge L_0\), by the
reflection principle, \(\mathbb E_{a_1}[\gamma_S;L<S\le2L]\le(\Delta_f+(2L)^{1/4})\,\mathbb P_{a_1}(\vartheta>L)\le
(\Delta_f+(2L)^{1/4})\,a_1(2/(\pi L))^{1/2}\). Summing over \(L=2^mL_0\) (\(m\ge0\)),
\[
 \frac8{a_1}\mathbb E_{a_1}\bigl[\gamma_S;S\le\tfrac\sigma2\bigr]\le\frac{8(\Delta_f+L_0^{1/4})}{a_1}
 +24\,\Delta_fL_0^{-1/2}+48\,L_0^{-1/4}\le\frac{8(\Delta_f+L_0^{1/4})}{a_1}+\frac{72}{b_0},
\]
which is at most \(1/(8D_B)\) for \(b_0\ge1200D_B\) and \(y\ge y_0\), since \(a_1\ge y/4\) and
\(\Delta_f+L_0^{1/4}\le10\log y+b_0(1+10\log y)^{1/2}\).

\emph{First half, ceiling.} Here \(v-f_2=a_1+\lambda_{\mathrm i}+s^{0.55}\): this is the ceiling of the proof of
Lemma~\ref{lem:C-scale}(iii), with \(Y=a_1+\lambda_{\mathrm i}\), \(\lambda=\lambda_{\mathrm i}\ge1\) and the starting
point \(a_1\ge1\). That argument gives \(\frac8{a_1}\mathbb E_{a_1}[\gamma_{S'};S'\le\frac\sigma2]\le\varepsilon(\lambda_{\mathrm i})
=C(1+\lambda_{\mathrm i})e^{-\lambda_{\mathrm i}^{2/11}/8}\) for \(S'=\inf\{s:\gamma_s\ge a_1+\lambda_{\mathrm i}+s^{0.55}\}\),
with \(C\) absolute, and \(\varepsilon(\lambda_{\mathrm i})\le1/(8D_B)\) for \(y\ge y_0\).

\emph{Second half.} For the reversed path, started at height \(b_1\) above \(f_2\), the floor on \([0,\sigma/2]\) is
\(f_2+s^{1/4}\) and the ceiling is \(b_*+\lambda_{\mathrm f}+s^{0.55}=f_2+b_1+\lambda'+s^{0.55}\) with
\(\lambda'=b_*+\lambda_{\mathrm f}-b\ge\lambda_{\mathrm f}\ge b_0\). For the floor, the argument of the proof of
Lemma~\ref{lem:C-scale}(iii) with \(d=b_1\) and starting point \(b_1\) gives the bound \(60\,b_1^{-1/2}\le60(2/b_0)^{1/2}\);
for the ceiling it gives \(\varepsilon(\lambda')\le\sup_{\lambda\ge b_0}\varepsilon(\lambda)\). Both are at most
\(1/(8D_B)\) for \(b_0\) sufficiently large in terms of \(B\).

Hence \(\mathbb P^{(\sigma,b)}_{(0,d_0)}(u\le V\le v\text{ on }[0,\sigma])\ge a_1b_1/(2\sigma)\ge d_0b_0/(8\sigma)\). As
\(|b-d_0|=|b_1-a_1|\), we have \(\varphi_\sigma(b-d_0)\ge1/(D_B\sqrt{2\pi\sigma})\).
With \(|\mathcal J|\ge\frac12\), \(b_0\ge1\) and \(\sigma\le N+1\), this gives
\(\mathbb Q(E_V)\gg_B d_0(1+N)^{-3/2}\), proving (ii).

(iii) The walk \(\mathcal G\) satisfies the hypotheses of (i) with \(C_0'=C_0\). By (i), as \(F_\ell(x;\eta_1)\le
F_\ell(x;1)\) vanishes for \(x>\bar U+1\),
\[
 \mathbb EF_\ell\bigl(\Lambda_Z(h);\eta_1\bigr)\le C\frac{(2+\Gamma_\ell)^2}{(1+t)^{3/2}}
 e^{-\alpha^2t-2\alpha\bar U+2\alpha\Gamma_\ell}\,\mathbb E\bigl[(2+\bar U+|\Lambda_Z(h)|)\,e^{2\alpha\Lambda_Z(h)}\bigr].
\]
By Lemma~\ref{lem:D-tilt} with \(\lambda=2\alpha\), the last expectation is
\(\mathbb Ee^{2\alpha\Lambda_Z}\cdot\mathbb E_{\mathbb Q_{2\alpha}}(2+\bar U+|\Lambda_Z|)\le e^{2\alpha^2V_\circ+C}(2+\bar U+2n_0+C)
\le Cye^{\alpha^2n_0}\), as \(\bar U\le2y\), \(n_0\le y\) and \(2V_\circ\le n_0+2C\). Since
\(-2\alpha\bar U+\alpha^2n_0=-2\alpha y-\alpha^2n_0\) and \(t+n_0=\ell\), this is the first bound; the upper bound for
\(F_*\) follows in the same way from the second bound of (i). For the lower bound, (ii) and \(\bar U-x\ge y/2\) on
\(\mathcal X_0\) give
\[
 \mathbb EF_*\bigl(\Lambda_Z(h);-\eta_1\bigr)\ge\frac{cy}2(1+N)^{-3/2}e^{-\alpha^2N-2\alpha\bar U}\,
 \mathbb Ee^{2\alpha\Lambda_Z(h)}\cdot\mathbb Q_{2\alpha}\bigl(\Lambda_Z(h)\in\mathcal X_0\bigr).
\]
By Lemma~\ref{lem:D-tilt}(i), (iii), under \(\mathbb Q_{2\alpha}\) the mean of \(\Lambda_Z(h)\) is \(\alpha n_0+O(1)\) and
its variance is at most \(n_0/2+C\). Since \(L_{n_0}+\frac12n_0^{3/4}=\alpha n_0-10+yn_0/n_{\mathcal L}-\frac12n_0^{3/4}\),
\(yn_0/n_{\mathcal L}\le n_0^{3/4}/4\) and \(\frac14n_0^{3/4}\le y/2\), the interval \(\mathcal X_0\) contains
\([\alpha n_0-\frac14n_0^{3/4},\alpha n_0+\frac14n_0^{3/4}]\), so Chebyshev's inequality gives
\(\mathbb Q_{2\alpha}(\Lambda_Z(h)\in\mathcal X_0)\ge1-64(n_0/2+C)n_0^{-3/2}\ge\frac12\) for \(y\ge y_0\). With
\(\mathbb Ee^{2\alpha\Lambda_Z}\ge e^{2\alpha^2V_\circ-C}\ge ce^{\alpha^2n_0}\), this gives the lower bound.
\end{proof}

\subsection*{Good points exist}

Let \(G_0=[-\frac12,\frac12]\cap e^{-n_{\mathcal L}}\mathbb Z\), so \(|G_0|\in[e^{n_{\mathcal L}}-1,e^{n_{\mathcal L}}+1]\), and
\[
 G_*=\bigl\{h\in G_0:\ \widehat S_k(h)\in[L^*_k,U^*_k]\text{ for }n_0\le k\le n_{\mathcal L}\bigr\}.
\]

\begin{proposition}\label{prop:D-exists}
For every \(\varpi\), \(y_0\le y\le B\sqrt n\) and \(T\) large, \(\PP(G_*\ne\emptyset)\ge c\,ye^{-2y}\) and
\(\mathbb E\#G_*\le C\,ye^{-2y}\).
\end{proposition}

\begin{proof}
We use \eqref{eq:C-conc}, \(e^{(1-\alpha^2)t}\le(1+t)^{3/2}\) for \(0\le t\le n\), and \(2(1-\alpha)y\le1\). Also
\((1-\alpha^2)n_{\mathcal L}\ge2(1-\alpha)n_{\mathcal L}-(1-\alpha)^2n\ge\frac32\log n-2\ge\frac32\log(1+N)-2\).

\emph{First moment.} By Proposition~\ref{prop:D-comp}(c) for the starred barriers and Lemma~\ref{lem:D-band}(iii),
\[
 \mathbb E\,\#G_*\ge|G_0|\Bigl(\bigl(1-g^{-7}\bigr)\,cy(1+N)^{-3/2}e^{-\alpha^2n_{\mathcal L}-2\alpha y}-e^{-n^{30}}\Bigr)
 \ge cye^{-2y},
\]
as \(e^{-\alpha^2n_{\mathcal L}}(1+N)^{-3/2}\ge e^{-2}e^{-n_{\mathcal L}}\), \(e^{-2\alpha y}\ge e^{-2y}\), and
\(|G_0|e^{-n^{30}}\le e^{-n}\), which is small compared with \(ye^{-2y}\ge e^{-2B\sqrt n}\).

\emph{Diagonal.} By Proposition~\ref{prop:D-comp}(b) with \(\mathcal Q=1\) and Lemma~\ref{lem:D-band}(iii),
\(\sum_{h\in G_0}\PP(h\in G_*)\le2|G_0|\bigl(Cy(1+N)^{-3/2}e^{-\alpha^2n_{\mathcal L}-2\alpha y}+e^{-n^{30}}\bigr)\le Cye^{-2y}\),
since \(e^{(1-\alpha^2)n_{\mathcal L}}\le(1+n_{\mathcal L})^{3/2}\le3(1+N)^{3/2}\).

\emph{Pairs.} By Proposition~\ref{prop:D-comp}(a), \(\PP(h,h'\in G_*)\le2\,\mathbb EF^{(2)}_*(\Lambda_Z(h),\Lambda_Z(h');\eta_1)
+e^{-n^{30}}\), and the terms \(e^{-n^{30}}\) add up to at most \(e^{-n}\). Fix \(h\ne h'\in G_0\), let
\(\delta=|h-h'|\in[e^{-n_{\mathcal L}},1]\) and \(j^*=\lfloor\log\delta^{-1}\rfloor\in[0,n_{\mathcal L}]\), and let
\((\mathcal G,\mathcal G')\), with steps \((\xi_j,\xi'_j)\), be the walk in \(F^{(2)}_*\), realised on a product space, so that it is independent of \(\Lambda_Z\). Put \(H=\bar U+1\), and recall
\(\bar\Lambda=\frac12(\Lambda_Z(h)+\Lambda_Z(h'))\) (Lemma~\ref{lem:D-tilt}). On the event in \(F^{(2)}_*(x,x';\eta_1)\), the processes
\(X_k=x+\mathcal G_{n_0+k}-\alpha k\) and \(X'_k=x'+\mathcal G'_{n_0+k}-\alpha k\) satisfy \(X_k,X'_k\le H\) for
\(0\le k\le N\) and \(X_N,X'_N\in Z_*\), as in the proof of Lemma~\ref{lem:D-band}(i). Let \(\mathcal E\) be this event (upper
barriers and terminal window only) with \((x,x')=(\Lambda_Z(h),\Lambda_Z(h'))\), so that
\(\mathbb EF^{(2)}_*(\Lambda_Z(h),\Lambda_Z(h');\eta_1)\le\PP(\mathcal E)\); it is used in the case \(j^*>n_0\).

\emph{Case \(j^*\le n_0\).} Then \(\delta e^j\ge\delta e^{n_0+1}>1\) for \(j>n_0\), so \(\mathfrak s_j^2-|\rho_j|\ge c_1\)
and \(|\rho_j|\le3(\delta e^j)^{-1}\le3e^{n_0+1-j}\) by Lemma~\ref{lem:C-two}(i), (iii). As in the proof of
Lemma~\ref{lem:C-case3}, \cite[Lemma~7]{ABR2} (with \(\mathfrak s_j^2+\sigma_j^2\) in place of \(\mathfrak s^2\)) shows that
the law of \((\xi_j,\xi'_j)_{j>n_0}\) is at most \(\prod_j(1+2|\rho_j|/c_1)^{1/2}\le e^{5/c_1}\) times that of two
independent copies of a walk \(\mathcal G^+\) with step variances \(v_j=\mathfrak s_j^2+\sigma_j^2+|\rho_j|\in[\frac1{15},2]\),
where \(\sum_j|v_j-\frac12|\le C_0+1+5\). So \(F^{(2)}_*(x,x';\eta_1)\le e^{5/c_1}F^+_*(x;1)F^+_*(x';1)\), and by
Lemma~\ref{lem:D-band}(i) and \((2+\bar U-x)(2+\bar U-x')\le(2+\bar U-\frac{x+x'}2)^2\) (both factors are positive where
the right side of (i) is used),
\begin{align*}
 \mathbb EF^{(2)}_*\bigl(\Lambda_Z(h),\Lambda_Z(h');\eta_1\bigr)&\le C(1+N)^{-3}e^{-2\alpha^2N-4\alpha\bar U}\,
 \mathbb E\bigl[(2+\bar U+|\bar\Lambda|)^2e^{4\alpha\bar\Lambda}\bigr]\\
 &\le Cy^2(1+N)^{-3}e^{-2\alpha^2N-4\alpha y},
\end{align*}
by Lemma~\ref{lem:D-tilt} for \(\bar\Lambda\) with \(\lambda=4\alpha\): \(\mathbb Ee^{4\alpha\bar\Lambda}\le
e^{8\alpha^2\bar V+C}\le Ce^{4\alpha^2n_0}\) and \(\mathbb E_{\mathbb Q_{4\alpha}}(2+\bar U+|\bar\Lambda|)^2\le Cy^2\). There are
at most \(|G_0|^2\le4e^{2n_{\mathcal L}}\) pairs, so these pairs contribute at most
\(Cy^2e^{2n_0}e^{2(1-\alpha^2)N}(1+N)^{-3}e^{-4\alpha y}\le Cy^2e^{2n_0-4y}\le ye^{-2y}\) for \(y\ge y_0\), as
\(n_0\le y/50\).

\emph{Case \(j^*>n_0\).} Then \(\delta\le e^{-n_0-1}\), so \(\sigma_j=\Delta_j^{-7/2}\); let \(r=j^*-n_0\in[1,N]\) and
\(l=n_{\mathcal L}-j^*=N-r\ge0\), and let \(\bar v_j\), \(v_j\) be as in the proof of Lemma~\ref{lem:C-case3}, so that
\eqref{eq:C-varsum} holds. Let \(\mathcal F\) be generated by \(\Lambda_Z\) and \((\xi_j,\xi'_j)_{j\le j^*}\), and put
\(\bar x=\frac12(X_r+X'_r)\), \(q=\frac12(X_r-X'_r)\). If \(l\ge1\), the argument after the split in the proof of
Lemma~\ref{lem:C-case3} (\cite[Lemma~7]{ABR2} for \(j>j^*\), then Lemma~\ref{lem:C-kernel} with \(t=l\) and \(Z=Z_*\) for
each of the two families) gives, where \(X_r,X'_r\le H\),
\begin{align*}
 \PP(\mathcal E\mid\mathcal F)&\le C\prod_\pm\Bigl(\frac{1+H-\bar x\mp q}{(1+l)^{3/2}}e^{-\alpha^2l+2\alpha(\bar x\pm q)}
 \int_{Z_*}(1+H-z)e^{-2\alpha z}dz\Bigr)\\
 &\le C\frac{(1+H-\bar x)^2}{(1+l)^3}e^{-2\alpha^2l+4\alpha\bar x-4\alpha\bar U},
\end{align*}
since \(\int_{Z_*}(1+H-z)e^{-2\alpha z}dz\le Ce^{-2\alpha\bar U}\). If \(l=0\), then \(\PP(\mathcal E\mid\mathcal F)\le
\mathbf 1(X_N,X'_N\in Z_*)\le\mathbf 1(\bar x\in Z_*)\le e^{4(10\log g+b_0+2)}e^{4\alpha(\bar x-\bar U)}\), so the same bound
holds. Before the split, the averaged process \(\bar X_k=\frac12(X_k+X'_k)=\bar\Lambda+\bar{\mathcal G}_{n_0+k}-\alpha k\)
(\(0\le k\le r\)), with \(\bar{\mathcal G}=\frac12(\mathcal G+\mathcal G')\) independent of \(\Lambda_Z\), satisfies
\(\bar X_k\le H\) on the event; by Lemma~\ref{lem:C-kernel} for \(\bar{\mathcal G}\) (step variances \(\bar v_j\)), with
\(t=r\) and starting point \(\bar\Lambda\le H\), the measure \(Z\mapsto\PP(\bar X_k\le H\ (k\le r),\ \bar X_r\in Z\mid
\Lambda_Z)\) has density at most \(C(1+H-\bar\Lambda)(1+H-z)(1+r)^{-3/2}e^{-\alpha^2r+2\alpha(\bar\Lambda-z)}\) on
\((-\infty,H]\). Taking the expectation of the bound after the split against this density, and using
\(\int_{-\infty}^H(1+H-z)^3e^{2\alpha z}dz\le16e^{2\alpha H}\),
\[
 \mathbb EF^{(2)}_*\bigl(\Lambda_Z(h),\Lambda_Z(h');\eta_1\bigr)\le C\frac{e^{-\alpha^2(r+2l)-2\alpha\bar U}}{(1+r)^{3/2}(1+l)^3}
 \,\mathbb E\bigl[(1+H-\bar\Lambda)_+e^{2\alpha\bar\Lambda}\bigr]
 \le Cy\frac{e^{-\alpha^2(n_{\mathcal L}+l)-2\alpha y}}{(1+r)^{3/2}(1+l)^3},
\]
by Lemma~\ref{lem:D-tilt} for \(\bar\Lambda\) with \(\lambda=2\alpha\) (\(\mathbb Ee^{2\alpha\bar\Lambda}\le Ce^{\alpha^2n_0}\),
\(\mathbb E_{\mathbb Q_{2\alpha}}|\bar\Lambda|\le2n_0+C\)), \(-2\alpha\bar U+\alpha^2n_0=-2\alpha y-\alpha^2n_0\) and
\(n_0+r+2l=n_{\mathcal L}+l\). For fixed \(h\) and \(r\) there are at most \(3e^{n_{\mathcal L}-j^*}=3e^l\) points \(h'\),
so these pairs contribute at most
\[
 Cye^{-2\alpha y}\sum_{r=1}^N\frac{e^{(1-\alpha^2)(n_{\mathcal L}+l)}}{(1+r)^{3/2}(1+l)^3}
 \le Cye^{-2y}\sum_{r=1}^N\frac{n^{3(n_{\mathcal L}+l)/(2n)}}{(1+r)^{3/2}(1+l)^3}\le Cye^{-2y},
\]
exactly as in the summation step of the proof of Lemma~\ref{lem:C-case3}: for \(r\le N/2\), \(l\ge N/2\ge n/3\) and the
term is at most \(27(1+r)^{-3/2}\); for \(r>N/2\), \((1+r)^{-3/2}\le8n^{-3/2}\), \(n^{3n_{\mathcal L}/(2n)}\le n^{3/2}\) and
\(n^{3l/(2n)}\le(1+l)^{3/2}\), so the term is at most \(8(1+l)^{-3/2}\).

So \(\mathbb E(\#G_*)^2\le Cye^{-2y}\), and the Paley--Zygmund inequality
\(\PP(G_*\ne\emptyset)\ge(\mathbb E\#G_*)^2/\mathbb E(\#G_*)^2\) gives the first claim; the second is the diagonal bound,
as \(\mathbb E\#G_*=\sum_{h\in G_0}\PP(h\in G_*)\).
\end{proof}


\begin{thebibliography}{99}

\bibitem{Alpoge}
L. Alp\"oge, announcement and accompanying Lean formalization of the
Riemann hypothesis and the generalized Riemann hypothesis for Dirichlet
\(L\)-functions, 20 November 2026. \url{https://alpo.ge/remark.pdf}.

\bibitem{AB22}
L.-P. Arguin and E. Bailey, \emph{Large deviation estimates of
Selberg's central limit theorem and applications}, Int. Math. Res. Not. IMRN \textbf{2023}, no.~23,
20574--20612; arXiv:2202.06799.

\bibitem{ABR2026}
L.-P. Arguin, E. Bailey and A. Roberts,
\emph{Conditional upper bounds for large deviations and moments of the
Riemann zeta function}, arXiv:2604.25579v1, 28 April 2026.

\bibitem{ABR1}
L.-P. Arguin, P. Bourgade and M. Radziwi\l\l,
\emph{The Fyodorov--Hiary--Keating conjecture.~I}, arXiv:2007.00988v2
(9 October 2020). Lemma, proposition and equation numbers refer to this
version, whose numbering is global.

\bibitem{ABR2}
L.-P. Arguin, P. Bourgade and M. Radziwi\l\l,
\emph{The Fyodorov--Hiary--Keating conjecture.~II}, arXiv:2307.00982v1
(3 July 2023).

\bibitem{AH24}
L.-P. Arguin and J. Hamdan, \emph{The Fyodorov--Hiary--Keating
conjecture on mesoscopic intervals}, Ann. Probab. \textbf{54} (2026), no.~5,
2173--2215, \href{https://doi.org/10.1214/25-AOP1783}{doi:10.1214/25-AOP1783}.
Numbering follows arXiv:2405.06474v2 (25 May 2026).

\bibitem{AOR21}
L.-P. Arguin, F. Ouimet and M. Radziwi\l\l, \emph{Moments of the
Riemann zeta function on short intervals of the critical line}, Ann.
Probab. \textbf{49} (2021), 3106--3141.

\bibitem{CMN18}
R. Chhaibi, T. Madaule and J. Najnudel, \emph{On the maximum of the
C\(\beta\)E field}, Duke Math. J. \textbf{167} (2018), 2243--2345;
arXiv:1607.00243.

\bibitem{FHK12}
Y. V. Fyodorov, G. A. Hiary and J. P. Keating, \emph{Freezing transition, characteristic polynomials of random
matrices, and the Riemann zeta function}, Phys. Rev. Lett. \textbf{108} (2012), 170601.

\bibitem{FK14}
Y. V. Fyodorov and J. P. Keating, \emph{Freezing transitions and extreme values: random matrix theory,
\(\zeta(\frac12+it)\) and disordered landscapes}, Philos. Trans. R. Soc. A \textbf{372} (2014), 20120503.

\bibitem{Hughes2611}
S. D. Hughes, \emph{Sharp tails for arguments of Dirichlet
\(L\)-functions}, arXiv:2611.29424, 2026.

\bibitem{MV74}
H. L. Montgomery and R. C. Vaughan, \emph{Hilbert's inequality},
J. London Math. Soc. (2) \textbf{8} (1974), 73--82.

\bibitem{Najnudel18}
J. Najnudel, \emph{On the extreme values of the Riemann zeta function on
random intervals of the critical line}, Probab. Theory Related Fields \textbf{172} (2018), 387--452;
arXiv:1611.05562.

\bibitem{OAI384}
OpenAI, \emph{The extended Riemann hypothesis for Dedekind zeta functions},
11 December 2026, \href{https://github.com/openai/math/blob/main/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{manuscript}
and \href{https://github.com/openai/math/blob/main/lean/docs/384.md}{Lean formalization} (family 384).

\bibitem{Prekopa}
A. Pr\'ekopa, \emph{On logarithmic concave measures and functions}, Acta Sci.
Math. (Szeged) \textbf{34} (1973), 335--343.

\bibitem{Raic}
M. Rai\v{c}, \emph{A multivariate Berry--Esseen theorem with explicit constants},
Bernoulli \textbf{25} (2019), 2824--2853.

\bibitem{RS62}
J. B. Rosser and L. Schoenfeld, \emph{Approximate formulas for some
functions of prime numbers}, Illinois J. Math. \textbf{6} (1962),
64--94.

\bibitem{Sound09}
K. Soundararajan, \emph{Moments of the Riemann zeta function}, Ann. of
Math. (2) \textbf{170} (2009), 981--993.

\bibitem{Sutherland}
A. V. Sutherland, \emph{Verification files for the Lean proof of the Riemann Hypothesis},
\url{https://math.mit.edu/~drew/grh/}, and \emph{The extended Riemann hypothesis},
\url{https://math.mit.edu/~drew/erh/}, 2026.

\bibitem{Titchmarsh}
E. C. Titchmarsh, \emph{The Theory of the Riemann Zeta-Function}, 2nd
ed., revised by D. R. Heath-Brown, Oxford University Press, 1986.

\bibitem{Vaaler85}
J. D. Vaaler, \emph{Some extremal functions in Fourier analysis},
Bull. Amer. Math. Soc. (N.S.) \textbf{12} (1985), 183--216.

\end{thebibliography}
\end{document}